\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[top=22mm,bottom=24mm,left=24mm,right=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\IfFileExists{newpxtext.sty}{\usepackage{newpxtext,newpxmath}}{\usepackage{lmodern}}
\definecolor{ink}{HTML}{202928}
\definecolor{pine}{HTML}{17584F}
\definecolor{rust}{HTML}{A2462B}
\definecolor{sand}{HTML}{E9E2CF}
\definecolor{mist}{HTML}{DCE9E6}
\definecolor{plum}{HTML}{5B3F78}
\definecolor{chg}{HTML}{1F5FA8}
\definecolor{amber}{HTML}{A86400}
\DeclareRobustCommand{\casetag}[2]{{\setlength{\fboxsep}{1.3pt}\colorbox{#1}{\textcolor{white}{\sffamily\bfseries\footnotesize #2}}}}
\DeclareRobustCommand{\caseE}{\casetag{chg}{E}}
\DeclareRobustCommand{\caseM}{\casetag{plum}{M}}
\DeclareRobustCommand{\caseR}{\casetag{amber}{R}}
\usepackage{tikz,pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns,shapes.geometric,fit,backgrounds}
\usepackage{booktabs,tabularx,array}
\usepackage{placeins}
\usepackage{enumitem}
\usepackage{caption}
\usepackage[colorlinks=true,urlcolor=pine,linkcolor=pine,citecolor=pine,pdftitle={Entire, meromorphic and rational Thurston maps: existence and uniqueness of realizations},pdfauthor={Sebastian van Strien},pdfsubject={MSC 2020: 37F20; 37F10; 37F34; 30D05; 30F60},pdfkeywords={Thurston equivalence, entire maps, meromorphic maps, rational maps, Levy cycles, Thurston obstructions, Teichmuller space, extremal length, quadratic differentials}]{hyperref}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{theorem}[lemma]{Theorem}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\theoremstyle{plain}
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem*{thmC}{Theorem C}
\newtheorem*{thmD}{Theorem D}
\newtheorem*{thmE}{Theorem E}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{plain}
\newtheorem{pushforwardlemma}{Lemma}[section]

\newtheorem{matrixlemma}[pushforwardlemma]{Lemma}
\newtheorem{analyticprep}[pushforwardlemma]{Lemma}
\numberwithin{equation}{section}
\newcommand{\CC}{\mathbb C}\newcommand{\RR}{\mathbb R}
\newcommand{\T}{\mathcal T}\newcommand{\Ext}{\operatorname{Ext}}\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\dd}{\mathrm d}\newcommand{\area}{\operatorname{area}}
\newcommand{\Chat}{\widehat{\mathbb C}}\newcommand{\Spec}{\operatorname{Spec}}\newcommand{\ord}{\operatorname{ord}}\newcommand{\Crit}{\operatorname{Crit}}
\newcommand{\mpr}{Mukundan--Prochorov--Reinke~\cite{MPR}}
\title{Entire, meromorphic and rational Thurston maps:\\
existence and uniqueness of realizations}
\author{Sebastian van Strien}
\date{3 December 2026 (version 22)}
\makeatletter
\renewcommand{\maketitle}{%
  {\small\hfill\@date}\par\vspace{3pt}
  {\bfseries\@title}\par\medskip
  {\large\@author}\par
  {\small Department of Mathematics, Imperial College London\quad
  \href{mailto:s.van-strien@imperial.ac.uk}{\texttt{s.van-strien@imperial.ac.uk}}}\par\medskip}
\makeatother
\begin{document}\color{ink}
\maketitle
\begin{abstract}
We prove realization theorems for three classes of marked Thurston maps by one method: entire maps of stable parabolic type, meromorphic maps of infinite degree and stable parabolic type, and postcritically finite branched coverings of the sphere with hyperbolic orbifold. A marked entire Thurston map is Thurston equivalent to a postsingularly finite entire function if and only if it has no Levy cycle (Theorem~A). A marked meromorphic map of infinite degree is realized by a meromorphic function if and only if it has no Thurston obstruction (Theorem~C), and an example shows that Levy cycles do not suffice there (Theorem~E). For branched coverings with hyperbolic orbifold, relative to any forward-invariant marking, we give a proof of Thurston's theorem that does not use the compactness theorem of Douady and Hubbard (Theorem~D). In each case the realization is unique up to the natural conjugacy, and every orbit of the Thurston pullback converges to its fixed point. Capping the boundary covering gives the corresponding Levy criterion for postcritically finite polynomial-like maps, with uniqueness of the straightened polynomial. For infinite-degree finite-type models on connected sphere domains that admit holomorphic coordinates by independent ambient markings, the strict multicurve condition characterizes when the two markings can be chosen isotopic relative to the marked set.

We establish a Wolff--Denjoy type estimate for nonexpanding self-maps $T$ of the Teichm\"uller space of any connected orientable surface of finite type without boundary. If $T$ has an unbounded orbit, there are a nonzero measured foliation $G$ and a constant $C$ such that $\operatorname{Ext}_{T^k x}(G)\le C\operatorname{Ext}_x(G)$ for every $x$ and $k\ge0$. For a fixed-point-free Thurston pullback this supplies the foliation used in the existence proofs.

A central tool is a fixed finite measure obtained as the total-variation limit of renormalized pushforward measures transported back along a Teichm\"uller ray. It allows us to select a cylinder at a late time and compare the mass of the same marked region at different times. If $G$ has a cylinder, an energy estimate on a torus double cover forces a Levy cycle for entire maps and a Thurston obstruction in general. Otherwise cluster rescaling shows that cylinders of large modulus carry almost all the fixed measure at all late times, and following a cylinder of definite mass until its modulus decreases gives a contradiction. The three cases differ in the contraction step, in the cylinder step (a Levy cycle for entire maps, a Thurston obstruction in general) and in how a nonzero limit of the pushforward differentials is excluded. The meromorphic case and several simplifications are taken from the unpublished manuscript of K.~Drach~\cite{Mer}.
\end{abstract}
{\small
\par}

\section{Introduction}\label{sec:intro}
\subsection*{Singular values, forward orbits and the marked plane}\label{bg:singular}
\addcontentsline{toc}{subsection}{Singular values, forward orbits and the marked plane}
For an entire function, local inverses can fail at critical values and at finite asymptotic values, reached along paths escaping to infinity. For example, $e^x\to0$ as $x\to-\infty$, although the exponential has no critical point. The covering definition below treats both phenomena and applies before a complex structure is chosen. A forward-invariant marking containing the singular values ensures that inverse branches over an unmarked disk can be continued through successive pullbacks \cite[\S\S2.3--2.4]{MPR}.

Let $f:\RR^2\to\RR^2$ be noninjective and topologically holomorphic. Locally there are orientation-preserving source and target coordinates in which $f$ is $z\mapsto z^e$ for an integer $e\ge1$. A finite singular value is a point with no evenly covered neighborhood. A disk is evenly covered if its preimage is a nonempty disjoint union of disks mapped homeomorphically onto it. Write $S_f$ for the set of these values and $P_f=\bigcup_{j\ge0}f^j(S_f)$ for their forward orbits. We assume $P_f$ is finite. We also assume \emph{stable parabolic type}: for every target complex structure conformally equivalent to $\CC$, its pullback by $f$ is again conformally equivalent to $\CC$. This hypothesis allows us to uniformize both planes at each step of the argument. Following the terminology of \mpr, we call such an $f$ an entire Thurston map. The degree of the covering over $\RR^2\setminus S_f$ distinguishes topological polynomials (finite degree) from transcendental maps (infinite degree), in plane coordinates. See \mpr, Definitions 2.2, 2.7, 2.9 and 2.14--2.15.

A concrete sufficient condition is that $f$ can be written as $f=\phi\circ g\circ\psi$, where $g:\CC\to\CC$ is a noninjective entire function and $\phi,\psi$ are orientation-preserving quasiconformal plane homeomorphisms. Since $S_f$ is finite, one may even allow arbitrary orientation-preserving plane homeomorphisms. Such a factorization supplies a target complex structure whose pullback is a plane, so Eremenko's stable-type dichotomy excludes stable hyperbolic type. Conversely, stable parabolic type gives this factorization by uniformization. Thus the equivalence follows from the dichotomy and factorization stated in \cite[Remark~2.10]{MPR}. The two coordinate changes are independent; no isotopy between $\phi^{-1}$ and $\psi$ relative to the marked set is assumed.

Infinity is treated as an end: polynomials extend across it, whereas transcendental maps have an essential singularity there. Curves are considered on the marked sphere, and coverings on the punctured plane.

Fix a finite forward-invariant marked set $A\supseteq P_f$. We call $(f,A)$ a \emph{marked entire Thurston map}. We use the same marked set in the domain and range, and put $A^+=A\cup\{\infty\}$ on the sphere. The point $\infty$ marks the end of the plane. We say that $(f,A)$ is \emph{Thurston equivalent relative to $A$} to an entire function $h$ if there are orientation-preserving homeomorphisms $\phi,\psi:\RR^2\to\CC$ with $\phi f=h\psi$, $\phi|_A=\psi|_A$, and $\phi$ isotopic to $\psi$ relative to $A$. Thus each marked point has a constant image throughout the isotopy. In this case $h$, with marked set $\phi(A)$, is a \emph{realization} of $(f,A)$.

A simple closed curve in the complement of $A^+$ is \emph{essential} if each complementary disk contains at least two marks. A Levy cycle consists of distinct essential isotopy classes $\gamma_0,\ldots,\gamma_{p-1}$ with disjoint representatives such that $f^{-1}(\gamma_{i+1})$ has a circle component in class $\gamma_i$ mapping by degree one, with indices taken modulo $p$. Here and below, pullback of a class means pullback of a representative followed by isotopy relative to the full source marking. Homotopy lifting makes the resulting classes and degrees independent of the representative. The case $p=1$ is included.
\phantomsection\label{bg:statements}
\begin{thmA}[Levy criterion]
A marked entire Thurston map $(f,A)$ is Thurston equivalent relative to $A$ to a postsingularly finite entire function if and only if it has no Levy cycle relative to $A^+$.
\end{thmA}
\begin{thmB}[Uniqueness and convergence]
If $(f,A)$ has a realization, it is unique up to complex affine conjugacy. In that case, the Thurston pullback map of $(f,A)$ has a unique fixed point, and every orbit converges to it.
\end{thmB}
\subsection*{Meromorphic maps and branched coverings of the sphere}\label{bg:merrat}
\addcontentsline{toc}{subsection}{Meromorphic maps and branched coverings of the sphere}
The same method applies to two further classes of maps. Curves, Levy cycles and Thurston matrices are defined as above on the marked sphere; $A^+$ always denotes the full marked set and $s=|A|=|A^+|-1$.

\emph{Meromorphic maps of infinite degree.} Let $f:\RR^2\to S^2=\RR^2\cup\{\infty\}$ be topologically holomorphic of infinite degree; poles are allowed. Singular values are the points of $S^2$ with no evenly covered neighborhood, and their forward orbits may terminate at $\infty$. A \emph{marking} is a finite set $A\subset\RR^2$ such that $A^+=A\cup\{\infty\}$ contains the singular values and $f(A)\subset A^+$. \emph{Stable parabolic type} means that for every complex structure $J$ on the marked target sphere, $(\RR^2,f^*J)$ is conformally isomorphic to $\CC$ \cite[\S2.2]{ProSmall}, \cite{Mer}. We call $(f,A)$ a \emph{marked meromorphic Thurston map}. It is \emph{realized} by a meromorphic function $h:\CC\to\widehat\CC$ if there are orientation-preserving homeomorphisms $\phi,\psi:S^2\to\widehat\CC$ fixing $\infty$, isotopic relative to $A^+$, with $\phi f=h\psi$ on $\RR^2$. Entire Thurston maps of infinite degree are the meromorphic ones that omit $\infty$.

\emph{Branched coverings of the sphere.} Let $f:S^2\to S^2$ be an orientation-preserving branched covering of degree $D\ge2$ whose postcritical set $P_f=\bigcup_{n\ge1}f^n(\Crit f)$ is finite, and let $A^+\supseteq P_f$ be finite with $f(A^+)\subset A^+$. We choose one point of $A^+$, call it $\infty$, and put $A=A^+\setminus\{\infty\}$; unlike in the other two cases, $f(\infty)$ need not be $\infty$. Realization by a rational map is Thurston equivalence relative to $A^+$ \cite{DH}. The orbifold weight of $f$ is $\nu_f(x)=\operatorname{lcm}\{\deg_yf^n:f^n(y)=x,\ n\ge0\}$, and the orbifold is \emph{hyperbolic} if $\chi=2-\sum_x(1-1/\nu_f(x))<0$.

For these classes a Levy cycle is not enough. A multicurve $\Gamma$ is \emph{$f$-stable} if every essential closed lift of a member of $\Gamma$ is isotopic to a member of $\Gamma$, and a \emph{Thurston obstruction} is an $f$-stable multicurve whose Thurston matrix $M_\Gamma$ has spectral radius at least one (see also the discussion of obstructions below).

\begin{thmC}[Meromorphic maps]
Let $(f,A)$ be a marked meromorphic Thurston map of infinite degree and stable parabolic type, with $s\ge2$. Then $(f,A)$ is Thurston equivalent relative to $A^+$ to a meromorphic function if and only if it has no Thurston obstruction relative to $A^+$. In that case the realization is unique up to complex affine conjugacy, and every orbit of the Thurston pullback converges to its fixed point.
\end{thmC}
\begin{thmD}[Branched coverings with hyperbolic orbifold]
Let $f:S^2\to S^2$ be a postcritically finite branched covering of degree $D\ge2$ with hyperbolic orbifold, and let $A^+\supseteq P_f$ be finite and forward invariant. Then $f$ is Thurston equivalent relative to $A^+$ to a rational map if and only if it has no Thurston obstruction relative to $A^+$. In that case the rational map is unique up to M\"obius conjugacy, the Thurston pullback has a unique fixed point, and every orbit converges to it.
\end{thmD}
\begin{thmE}[An obstruction without a Levy cycle]
There is a postsingularly finite topological meromorphic map of infinite degree and stable parabolic type, with four marked points and infinitely many poles, that has a Thurston obstruction with matrix $[1]$ and no Levy cycle. In particular it is not realized, and the Levy criterion of Theorem~A does not extend to meromorphic maps.
\end{thmE}
Theorem~D is Thurston's theorem \cite[Theorem~1]{DH} (for $A^+=P_f$), relative to an arbitrary forward-invariant marking. The point of the present proof is the route: existence follows the proof of Theorem~A and does not use the compactness theorem of \cite{DH}. Necessity in Theorems~A, C and~D is proved by a hyperbolic-area argument (Section~\ref{sec:necessity}). Branched coverings with \emph{parabolic} orbifold are not treated here; for them see \cite[\S9]{DH}.

\emph{Sources.} This paper extends its arXiv version \cite{vS2}. Theorem~C, Theorem~E and several simplifications of the arguments are taken from the unpublished manuscript of K.~Drach \cite{Mer}, which builds on \cite{vS2}; Section~\ref{sec:toMer} summarizes their use. The rational material (Lemma~\ref{lem:saturation}, Proposition~\ref{prop:continuity} and Section~\ref{sec:rational-components}) is new in this version. Several arguments of \cite{vS2} are replaced by shorter ones that cover all three classes of maps (Section~\ref{sec:toMer}).
For transcendental maps the existence half of Theorem~A occupies Sections~\ref{sec:records}--\ref{sec:persistence}; polynomial existence, using \cite[\S1.3 and Proposition~B.1]{BMW}, necessity and Theorem~B are treated in Section~\ref{sec:necessity}. Theorems~C and~D use the same sections, with the additions in Sections~\ref{sec:merrat-setup}, \ref{sec:rational-contraction}, \ref{sec:rational-components}, \ref{sec:existence-merrat} and~\ref{sec:necessity-obstruction}; Theorem~E is proved in Section~\ref{sec:example-noLevy}.
\subsection*{Two examples of the marking}
\addcontentsline{toc}{subsection}{Two examples of the marking}
For $h(z)=z^2-1$, the singular orbit is $-1\mapsto0\mapsto-1$. Add the positive fixed point $a=(1+\sqrt5)/2$ and take $A=\{-1,0,a\}$. The circle $\gamma=\{|w+1|=3/2\}$ and its full preimage $\{|z|=\sqrt{3/2}\}$ both enclose $-1,0$ and omit $a$. Moving the center from $-1$ to $0$ and interpolating the radii gives an isotopy relative to the marks. The lift returns to the same class with degree two, so it gives the Thurston matrix $[1/2]$, not a Levy cycle.

For $h(z)=2\pi i\,e^z$, the omitted singular value has orbit $0\mapsto2\pi i\mapsto2\pi i$. A circle centered at $0$ lifts to a vertical line: each turn changes a logarithm by $2\pi i$, so no finite return closes the lift. A disk avoiding $0$ instead has a closed boundary lift on each inverse branch. This explains the requirement of a \emph{closed preimage component} in a Levy cycle \cite[\S2]{HSS}.

\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small]
\begin{scope}
\node at (0,1.05) {$z^2-1$};
\node (plus) at (1.07,0) {$+\sqrt{3/2}$};
\node (minus) at (-1.07,0) {$-\sqrt{3/2}$};
\draw[->,pine,thick] (plus.north) to[bend right=30] (minus.north);
\draw[->,pine,thick] (minus.south) to[bend right=30] (plus.south);
\node at (0,-.89) {\footnotesize two turns return to the starting point};
\end{scope}
\begin{scope}[shift={(6,0)}]
\node at (0,1.05) {$2\pi i\,e^z$};
\foreach \k/\x in {-1/-1.5,0/0,1/1.5}{\node (p\k) at (\x,0) {$z_{\k}$};}
\draw[->,pine,thick] (p-1)--(p0);
\draw[->,pine,thick] (p0)--(p1);
\draw[->,pine,dashed] (-2.45,0)--(p-1);
\draw[->,pine,dashed] (p1)--(2.45,0);
\node at (0,-.89) {\footnotesize each turn adds $2\pi i$};
\end{scope}
\end{tikzpicture}
\end{center}
Each arrow shows the effect on a preimage of continuing once around the target loop. On the left the loop is $\gamma$ based at $1/2$. On the right it is a small positively oriented circle about $0$, and $z_j=z_0+2\pi i j$ are the preimages of its base point.

The extra fixed point in the polynomial example makes essential curves possible: a sphere with only three marks has none. Four marks already allow infinitely many essential isotopy classes; their partitions of the marks determine a class only within a disjoint family. The torus model on p.~\pageref{bg:four} explains this distinction.

Douady--Hubbard \cite{DH} give the rational characterization; see \cite[\S1.3 and Proposition~B.1]{BMW} for the marked polynomial criterion. Hubbard--Schleicher--Shishikura \cite[Theorem~2.4]{HSS} treat postsingularly finite topological exponential maps with their postsingular marking, including $\infty$; our $P_f$ contains only finite points. Prochorov \cite[Main Theorem~A]{ProSmall} treats four postsingular points in his sphere convention under hypotheses (A)--(C). With additional marks, \cite[Main Theorem~A]{ProExtra} assumes a realization on a smaller marked set and excludes a degenerate Levy multicurve becoming inessential when the additional marks are forgotten. His multicurves use the same disjoint, pairwise nonisotopic convention as our Levy cycles.

\emph{Related work.} The general transcendental realization problem is described as open in \cite{MPR,ProSmall,ProExtra}. Shemyakov \cite{Shem} proves a Levy criterion for postsingularly finite models of $\int_0^z e^{p(t)}\,\dd t$ and their compositions. His Conjecture~C asks for realization in the structurally finite family $\int u\,e^p$, with $u,p$ polynomials. Since a fixed point gives a realization in that family \cite[Theorem~1.1.8 and Proposition~1.2.2]{Shem}, Theorems~A and~B imply the conjecture. D'Souza \cite{DSou} gives a partial characterization for cosine maps. Schleicher has announced joint work with Shemyakov for postsingularly finite maps with hyperbolic orbifold modeled on finite compositions of structurally finite transcendental maps and rational maps \cite[Theorem~1, slide~3]{SchTalk}. Prochorov and Rempe have announced a Thurston theorem for transcendental Belyi maps of bounded criticality \cite{PR}. Dudko and Drach prove a Thurston-type realization and rigidity theorem for postsingularly finite maps with controlled line complexes, using near-degenerate methods \cite{DD}.

For real entire maps with finitely many singular values, all real, \cite{vS} proves realization of finite labelled real models in a fixed natural family, assuming a nonmonotone real restriction and the interval no-Levy-cycle condition. Its displacement result \cite[Theorem~5.1]{vS}, following \cite[Section~II.4]{dMvS}, motivates the present proof.

A \emph{Thurston obstruction} is a multicurve invariant under essential preimages whose Thurston matrix has spectral radius at least one. Its entries sum reciprocal covering degrees. For entire maps every obstruction contains a Levy cycle \cite[Proposition~1.1.16]{Shem}; the proof of the Matrix Lemma proves this for the full marking $A^+$. Conversely, iterating essential preimages of a Levy cycle $\Gamma$ gives nested multicurves, starting with $\Gamma\subseteq P(\Gamma)$ and using preservation of disjointness under pullback. Since each has at most $|A|-2$ classes, they stabilize at an invariant multicurve. Its matrix dominates the cycle's permutation matrix extended by zeros, so its spectral radius is at least one. A Levy cycle is \emph{degenerate} if each prescribed source disk is isotopic to a lift mapped homeomorphically onto the corresponding target disk. Every entire-map Levy cycle is degenerate: the argument principle makes each chosen degree-one boundary lift bound a proper disk of degree one, hence a disk mapped homeomorphically onto the target disk (Section~\ref{sec:closed}). Here disks are the bounded sides, and isotopies fix $A^+$. This explains the formulation in \cite{HSS}. The new implication in Theorem~A is from no Levy cycle to realization, including for the postsingular marking.

The following example shows where the stable parabolic type hypothesis is needed. Let $u:\mathbb D\to\CC\setminus\{0,1\}$ be the universal covering and choose an orientation-preserving homeomorphism $j:\CC\to\mathbb D$ taking the three points $0,1,2$ to three distinct points of $u^{-1}(2)$. Then $f=u\circ j$ has singular values $0,1$ and sends each of $0,1,2$ to $2$. Take $A=\{0,1,2\}$. The bounded side of every essential curve contains two of these points, including at least one omitted value. A closed lift would bound a Jordan disk in the disk uniformization on which the argument principle makes $u$ proper onto that bounded side. This is impossible for a disk containing an omitted value. Thus $f$ has no Levy cycle, but every entire realization would omit two values, contrary to Picard's theorem. The standard target structure pulls back to the disk.

Section~\ref{sec:comparison} compares our geometric estimates with the real displacement argument of \cite{vS} and the near-equality method of \cite{HSS}.

There must be a finite singular value since a connected cover of the plane is one-to-one. With a single finite forward-invariant mark the map is Thurston equivalent to $z\mapsto z^d$ and its marked Teichmüller space is a point (\mpr, Proposition 2.17). With two finite marks the sphere has three marks, its Teichmüller space is a point, and there are no essential curve classes. The fixed-point and rigidity results below give the conclusion in this case. In Sections \ref{sec:records}--\ref{sec:persistence} the map is transcendental and $s=|A|\ge3$, except in the parts that treat meromorphic maps and branched coverings explicitly.

\subsection*{Idea of the proof}
\addcontentsline{toc}{subsection}{Idea of the proof}
Assume that $(f,A)$ is transcendental, has no Levy cycle relative to $A^+$, and that its pullback $\sigma$ has no fixed point. Contraction on compact subsets of marked Teichmüller space makes its orbit unbounded. The proof has the following steps, summarized in Figure~\ref{fig:flow}.

\emph{One foliation at every depth.} Theorem~\ref{l:record} constructs a nonzero measured foliation $G$ and one constant $C$ such that
\[
 \Ext_{\sigma^j x}G\le C\Ext_xG\qquad(x\in\T,\ j\ge0).
\]
After normalization, choose its Teichmüller ray $g(t)$, along which $\Ext_{g(t)}G=e^{-2t}$. The same bound $Ce^{-2t}$ then holds at every pullback depth. This replaces the displacement estimate in the real proof \cite[Theorem~5.1]{vS}, \cite[Lemmas~II.4.1--II.4.2]{dMvS}.

\emph{Exclude a cylinder of $G$.} Such a cylinder would supply a curve that stays short at every depth. The cylinder cores and their essential lifts form an invariant multicurve. A closed form on the double cover branched at four marks, dual to one core, is supported on the closed leaves; a degree-$d$ lift of a cylinder contributes its modulus divided by $d$. This gives a uniform positive lower bound for the Thurston-matrix powers applied to the initial moduli (Proposition~\ref{p:vertical-gen}). The Matrix Lemma makes those powers tend to zero in the absence of a Levy cycle, a contradiction.

\emph{Construct a fixed measure.} If $G$ has no cylinder, fix one sufficiently large depth $k$. Proposition~\ref{l:transport} uses the differentials realizing the same $G$ on $\sigma^k g(t)$ to construct a finite measure $\mu$, of mass $E>0$, on the initial target. For the renormalized pushforward $P_t$ and ray marking $\phi_t$,
\[
 \int_{\phi_t(U)}|P_t|=\mu(U)+o(1)
\]
uniformly over measurable sets $U$. Thus a cylinder selected on a late surface can be compared at two different times through the mass of its \emph{same} inverse image. Near-equality of the pushforward, used in \cite[Sections~5--6]{HSS}, is a further consequence.

\emph{Locate and follow its mass.} Rescale clusters of marks along any sequence $t_n\to\infty$. A nonzero component limit would select an inverse branch carrying definite mass. Continuing it gives a finite covering over a fixed subsurface (Lemma~\ref{l:finitecover}), whose boundary winding bounds its degree. The compatible lifted boundary classes then force a degree-one return, hence a Levy cycle (Lemma~\ref{l:components}). All component limits therefore vanish. Proposition~\ref{l:cylinder-mass} locates almost all the mass on long flat cylinders between clusters.

There are at most $r=|A|-2$ maximal cylinders of modulus greater than any fixed $K>1$. Consequently one late cylinder carries definite mass. Its core is nonvertical, so its modulus eventually falls to $K$, while its mass for the fixed measure is unchanged. At that time it is disjoint from every cylinder of modulus greater than $K$, contradicting concentration on those cylinders. Section~\ref{sec:persistence} makes this argument uniform over all sufficiently late times.

\emph{Meromorphic maps and branched coverings.} The proofs of Theorems~C and~D follow Figure~\ref{fig:flow} with three changes. First, for branched coverings $\sigma$ itself need not contract; a Riemann--Hurwitz saturation count, which is where hyperbolicity of the orbifold enters, gives an iterate $\sigma^{N_0}$ whose cotangent norm is less than one everywhere (Lemma~\ref{lem:saturation}), and continuity of this norm (Proposition~\ref{prop:continuity}) gives the unbounded orbit. Second, without the plane the Matrix Lemma fails \cite{ShiTan}, so the obstruction given by a cylinder of $G$ (Proposition~\ref{p:vertical-gen}) is the final conclusion of that step. Third, for branched coverings the component step changes: a nonzero limit is followed through all pullback depths, and nondegenerate stretches are excluded by the saturation count (Theorem~\ref{thm:rat-components}). The fixed measure, the component step for maps of infinite degree, concentration and persistence are the same in all cases.

\clearpage
\subsection*{Main new ingredients}
\addcontentsline{toc}{subsection}{Main new ingredients}
Figure~\ref{fig:flow} summarizes the strategy; stars mark the new tools.
\begin{itemize}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\item The proof strategy, originating in the real arguments of \cite[Section~II.4]{dMvS} and \cite{vS}.
\item One foliation with an extremal-length bound uniform in point and depth (Theorem~\ref{l:record}).
\item A test-form proof that a cylinder of $G$ forces a Thurston obstruction, for all three classes (Proposition~\ref{p:vertical-gen}, from \cite{Mer}).
\item A fixed measure comparing the same cylinder at different times (Proposition~\ref{l:transport}).
\item A finite covering over a fixed subsurface from a nonzero component limit, for maps of infinite degree (Lemmas~\ref{l:finitecover} and~\ref{l:components}, from \cite{Mer}).
\item For branched coverings: a saturation count giving a contracting iterate (Lemma~\ref{lem:saturation}) and a component lemma following nonzero limits through all depths (Theorem~\ref{thm:rat-components}).
\end{itemize}

\begin{figure}[!htp]\centering
\begin{tikzpicture}[
  frame/.style={rounded corners=2pt,inner xsep=7pt,inner ysep=4pt,font=\small},
  shared/.style={frame,draw=pine,fill=mist!65,align=flush center,text width=13.9cm},
  case head/.style={frame,fill=pine,text=white,font=\small\bfseries,
                    align=center,text width=6.65cm},
  proof step/.style={frame,draw=pine!50,fill=white,align=flush left,text width=6.65cm},
  end step/.style={proof step,draw=rust,fill=sand!35},
  line/.style={draw=pine,line width=.65pt},
  arrow/.style={line,-{Stealth[length=1.8mm]}},
  node distance=2mm]
\node[shared] (assume) {Let $|A|\ge3$, and let $f$ be \caseE{} transcendental entire with no Levy cycle,
  \caseM{} meromorphic of infinite degree, or \caseR{} a branched covering of the sphere
  with hyperbolic orbifold, \caseM{} and \caseR{} with no Thurston obstruction.\\
  Suppose its pullback $\sigma$ has no fixed point.};
\node[shared,below=of assume] (unbounded) {\textbf{Every orbit of $\sigma$ is unbounded.}
  \caseE\,\caseM: $\sigma$ contracts strictly at every point (Lemma~\ref{l:pushforward-gen}).\\
  \caseR: a saturation count gives an iterate $\sigma^{N_0}$ that contracts strictly
  (Lemma~\ref{lem:saturation}, Proposition~\ref{prop:reduction}).};
\node[shared,below=of unbounded] (foliation) {\textbf{One measured foliation $G\ne0$ works at every depth}
  \quad (Theorem~\ref{l:record})\\[2pt]
  $\Ext_{\sigma^k x}G\le C\,\Ext_xG$ for all $x\in\T$ and $k\ge0$.\\
  On the ray $g(t)$ of $G$, this gives $\Ext_{\sigma^k g(t)}G\le Ce^{-2t}$ by \eqref{eq:ray}.};
\draw[arrow] (assume)--(unbounded);
\draw[arrow] (unbounded)--(foliation);

\node[case head,anchor=north] (vertical) at ([xshift=-3.8cm,yshift=-7mm]foliation.south)
  {$G$ has a cylinder of closed leaves};
\node[case head,anchor=north] (nonvertical) at ([xshift=3.8cm,yshift=-7mm]foliation.south)
  {$G$ has no cylinder of closed leaves};
\coordinate (fork) at ([yshift=-3.5mm]foliation.south);
\draw[line] (foliation.south)--(fork);
\draw[arrow] (fork)-|(vertical.north);
\draw[arrow] (fork)-|(nonvertical.north);

\node[proof step,below=of vertical] (core) {\textbf{Follow the core $\gamma$.}
  At every depth $k$, the pullback admits annuli in class $\gamma$ with modulus
  at least $c_\gamma e^{2t}$, where $c_\gamma>0$ is independent of $k$.};
\node[proof step,below=of core] (lifts) {\textbf{Collect the essential lifts.}
  The cylinder cores and their essential lifts at all depths can be drawn
  disjointly. Their classes form a finite invariant multicurve $\Lambda$
  with Thurston matrix $M_\Lambda$.};
\node[proof step,below=of lifts] (matrix) {\textbf{Bound the matrix powers from below.}
  A lift of degree $d$ contributes its cylinder modulus divided by $d$;
  let $m$ be the initial moduli.
  One closed form on a torus double cover, dual to $\gamma$, gives
  $\sum_\lambda(M_\Lambda^k m)_\lambda\ge w_\gamma^2/(4C)$
  for every $k\ge1$ (Proposition~\ref{p:vertical-gen}).};
\node[end step,below=of matrix] (decay) {\textbf{The matrix powers must decay.}
  \caseE: without a Levy cycle, the Matrix Lemma gives $M_\Lambda^k\to0$
  (Proposition~\ref{l:cylinder-levy}).
  \caseM\,\caseR: $\Lambda$ is $f$-stable, so without an obstruction
  $\rho(M_\Lambda)<1$ and $M_\Lambda^k\to0$. Either way this contradicts
  the positive lower bound.};

\node[proof step,below=of nonvertical] (measure) {\textbf{Fix one sufficiently large depth.}
  Near equality of areas gives a measure $\mu$ of mass $E>0$ on the initial
  surface, the same at every time (Proposition~\ref{l:transport}).};
\node[proof step,below=of measure] (clusters) {\textbf{Rescale the clusters of marks.}
  Every component limit vanishes.
  \caseE\,\caseM: a nonzero limit gives a finite covering over a fixed
  subsurface; its boundary winding bounds the degree, and degree-one
  lifts give a Levy cycle (Lemma~\ref{l:finitecover},
  Lemma~\ref{l:components}).
  \caseR: follow the limit through all depths; node curves give a Levy cycle,
  and long nondegenerate stretches contradict the saturation count
  (Theorem~\ref{thm:rat-components}).};
\node[proof step,below=of clusters] (coverage) {\textbf{Locate the mass between clusters.}
  For fixed $K>1$, at most $|A|-2$ maximal flat cylinders have \mbox{modulus $>K$}.
  Together they carry almost all of $\mu$ at every sufficiently late time
  (Proposition~\ref{l:cylinder-mass}, \eqref{eq:coverage}).};
\node[end step,below=of coverage] (exit) {\textbf{Follow one cylinder of positive mass.}
  One carries a fixed fraction of $E$. Its core is nonvertical, so its
  modulus falls to $K$. It then lies outside all cylinders of \mbox{modulus $>K$},
  contradicting the late-time mass bound (\S\ref{sec:persistence}).};

\foreach \a/\b in {vertical/core,core/lifts,lifts/matrix,matrix/decay,
                    nonvertical/measure,measure/clusters,clusters/coverage,coverage/exit}
  \draw[arrow] (\a.south)--(\b.north);
\coordinate (join) at ([yshift=-3.5mm]foliation.center |- exit.south);
\node[shared,anchor=north] (fixed) at ([yshift=-3.5mm]join)
  {\textbf{The pullback $\sigma$ has a fixed point.}};
\draw[line] (decay.south)|-(join);
\draw[line] (exit.south)|-(join);
\draw[arrow] (join)--(fixed.north);
\foreach \s in {unbounded,foliation,matrix,measure,clusters}
  \node[anchor=center,text=rust,font=\large] at ([xshift=-7pt,yshift=-8pt]\s.north west) {$\star$};
\end{tikzpicture}
\caption{The existence proof for entire maps \caseE, meromorphic maps \caseM{} and branched coverings \caseR; stars mark the main new ingredients listed above. Unlabelled steps are common to all three classes. For entire maps the absence of a Levy cycle enters in the Matrix Lemma and in Lemma~\ref{l:components}; infinite degree gives strict contraction and, in Lemma~\ref{l:components}, a proper subgroup of the fundamental group. For meromorphic maps and branched coverings the absence of an obstruction enters in Proposition~\ref{p:vertical-gen}, and the absence of Levy cycles that it implies (Lemma~\ref{lem:levy-obstruction}) in Lemma~\ref{l:components} and Theorem~\ref{thm:rat-components}.}
\label{fig:flow}
\end{figure}

\begin{table}[tp]
\subsection*{Notation}
\addcontentsline{toc}{subsection}{Notation}
Table~\ref{tab:notation} lists the symbols used throughout the existence proof.
\par\smallskip
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.7cm}X>{\raggedright\arraybackslash}p{1.9cm}@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning} & \textbf{Introduced}\\
\midrule
$A$, $A^+$, $s$, $r$ & finite marked set; $A^+=A\cup\{\infty\}$; $s=|A|$; $r=s-2$ for $s\ge3$, the largest number of disjoint, pairwise nonisotopic essential curves & \S\ref{sec:intro}, \S\ref{sec:flat}\\
$\T$, $d_T$, $\sigma$ & $\mathrm{Teich}(\widehat\CC,A^+)$, Teichmüller distance, Thurston pullback & \S\ref{sec:records}\\
$o$, $x_j$ & base point, $x_j=\sigma^jo$ & \S\ref{sec:records}\\
$\Ext_x$, $i(\cdot,\cdot)$ & extremal length on $x$, intersection number & \S\ref{sec:records}\\
$G$, $C$ & the foliation and constant of Theorem~\ref{l:record} & \S\ref{sec:records}\\
$\Sigma$, $q$, $g(t)$, $q_t$, $\phi_t$ & initial punctured target at $o$, unit-area differential of $G$, its Teichmüller ray, the stretched differential and ray marking & \S\ref{sec:records}\\
$m_C(t)$ & modulus at time $t$ of a maximal $q$-cylinder $C$ & \S\ref{sec:flat}\\
$M_\Lambda$ & matrix of reciprocal degrees on $\Lambda$ & \S\ref{sec:closed}\\
$\mathcal E_t$, $\pi$, $Z$ & double cover branched at four marks, its projection to the source sphere, and its exceptional set & \S\ref{sec:fourlimit}\\
$P_x$, $P_y$ & horizontal and vertical parts of a one-form on $\mathcal E$ & \S\ref{sec:fourlimit}\\
$k$, $H$, $H_t$, $Q$ & fixed depth; representative of $f^k$ (entire, meromorphic or rational); its time-$t$ version; $Q=H^*q$ & \S\ref{sec:transport}\\
$Z_H$ & closed countable set where a composition of meromorphic representatives is undefined & \S\ref{sec:merrat-setup}\\
$r_t$, $E_t$, $E$ & Hubbard--Masur differential of $G$ on $\sigma^kg(t)$; $E_t=e^{2t}\|r_t\|_1$; $E=\lim E_t$ & \S\ref{sec:transport}\\
$v$, $S$, $\mu$, $P_t$ & $v^2$ is the limiting source density; $S=\sum_jv^2\circ\xi_j$; $\mu=S|q|$; $P_t=e^{2t}(H_t)_*r_t$ & \S\ref{sec:transport}\\
$t_n$, $q_n$, $P_n$, $\mu_n$ & a sequence of times and the corresponding objects & \S\ref{sec:mass}\\
$\mathcal U(t,K)$ & union of the maximal cylinders of modulus $>K$ at time $t$ & \S\ref{sec:persistence}\\
$N$, $N_0$ & for branched coverings $N=|A^+|=s+1$; the contracting iterate of Lemma~\ref{lem:saturation} & \S\ref{sec:rational-contraction}\\
$m$-saturated & a set $P\subset A^+$ all of whose unramified $f^m$-preimages lie in $A^+$ & \S\ref{sec:rational-contraction}\\
$\pi:C\to W$ & finite covering over a fixed subsurface $W$ of the target (not the projection of $\mathcal E$) & \S\ref{sec:finitecover}\\
$\eta_{j,t}$ & normalized source differential pushed forward to depth $j$ & \S\ref{sec:transport}\\
$\Lambda$ & cylinder cores of $q$ and their essential closed lifts & \S\ref{sec:excluding}\\
$\Spec$, node point & special points of a component chart; a limit of at least two labels & \S\ref{sec:rational-components}\\
\bottomrule
\end{tabularx}
\caption{Notation for the existence proof.}\label{tab:notation}
\end{table}

\newpage
\section{A measured foliation with uniformly bounded extremal-length growth}\label{sec:records}
Theorem~\ref{l:record} is motivated by a displacement estimate from the real proof \cite[Theorem~5.1]{vS}, following \cite[Section~II.4]{dMvS}. If $T:W\to W$ is continuous and fixed-point-free on a bounded open convex subset of a finite-dimensional normed space, then $\|Tx_n-x_n\|/\operatorname{dist}(x_n,\partial W)$ stays bounded along some sequence approaching $\partial W$.

For a fixed-point-free holomorphic self-map $T$ of the unit disk, Schwarz--Pick bounds successive hyperbolic steps by the first. The Denjoy--Wolff point $\tau$ satisfies $H_\tau(T^kz)\le H_\tau(z)$ for all $k\ge0$, where $H_\tau(z)=|z-\tau|^2/(1-|z|^2)$. Thus for $x=r\tau$, $0\le r<1$, all $T^kx$ lie in the closed horodisk of diameter $[x,\tau]$, giving $|T^kx-x|\le1-r$. For a nonexpanding Thurston pullback $\sigma$ with an unbounded orbit, Theorem~\ref{l:record} gives a corresponding boundary direction: one nonzero measured foliation $G$ satisfies $\Ext_{\sigma^kx}G\le C\Ext_xG$ with the same $C$ for every $x\in\T$ and $k\ge0$ (see also Remark~\ref{r:wolff}).

\subsection*{Marked complex structures and the Thurston pullback}\label{bg:mark}
\addcontentsline{toc}{subsection}{Marked complex structures and the Thurston pullback}
Put $\T=\mathrm{Teich}(\widehat\CC,A^+)$. A point is a conformal structure together with a marking from the reference sphere, considered up to conformal changes and isotopy relative to the labels. Thus the same curve class is defined on every marked structure. For four labels normalized to $0,1,\infty,\lambda$, moving $\lambda$ around $0$ returns to the same configuration but changes the marking; Teichmüller space is the universal cover of $\CC\setminus\{0,1\}$ in this example.

We use $d_T=\tfrac12\inf\log K$, minimizing quasiconformal dilatation in the marked class.\footnote{The metric in \cite[\S2.5]{MPR} is twice ours; nonexpansion and contraction factors are unchanged.} With $s\ge2$ finite labels, $\dim_\CC\T=s-2$.

In the pullback diagram we choose the bottom marking first and solve for the top marking.
\[
\begin{array}{ccc}
(\RR^2,A)&\xrightarrow{\ \psi\ }&(\CC,\psi(A))\\[-2pt]
{\scriptstyle f}\downarrow\phantom{\scriptstyle f} &&\phantom{\scriptstyle h}\downarrow{\scriptstyle h}\\[-2pt]
(\RR^2,A)&\xrightarrow{\ \phi\ }&(\CC,\phi(A)).
\end{array}
\qquad h=\phi f\psi^{-1},\qquad \sigma[\phi]=[\psi].
\]
Stable parabolic type makes $h$ entire. Pulling back a quasiconformal target change preserves its dilatation bound on regular charts, so $\sigma$ is nonexpanding. A fixed point is equivalent to a realization in the prescribed marking \cite[Proposition~2.24]{MPR}; for transcendental maps, $\sigma$ is uniformly contracting on compact subsets \cite[Proposition~2.22(1)--(2)]{MPR}. Pullback for $f^k$ is $\sigma^k$, represented by compositions of one-step entire maps between successive marked planes.

Analytically, a target change $\Phi$ with Beltrami coefficient $\nu=\Phi_{\bar w}/\Phi_w$ pulls back through an entire representative $H$ to
\[
 \widetilde\nu(z)=\nu(H(z))\frac{\overline{H'(z)}}{H'(z)}
\]
off the isolated critical points, which do not affect the equation almost everywhere. Solving $\Psi_{\bar z}=\widetilde\nu\,\Psi_z$ gives a quasiconformal marking, unique up to an affine map, for which $\Phi H\Psi^{-1}$ is holomorphic \cite{AIM}, \cite[Propositions~2.6 and~2.21]{MPR}.

For a composition of one-step representatives, a disk avoiding the target marks again has inverse branches obtained by successive continuation through the factors. Indeed, by forward invariance an intermediate preimage over that disk cannot be a mark. Thus the finite singular values of the composition are among its target marks.

\subsection*{Pushforward and the cotangent map}
\addcontentsline{toc}{subsection}{Pushforward and the cotangent map}
The following statement supplies the analytic input for coverings with infinitely many sheets as well as for finite-degree maps. For a finite set $B\subset\CC$, write $Q(B^+)$ for the integrable holomorphic quadratic differentials on $\widehat\CC\setminus B^+$, where $B^+=B\cup\{\infty\}$; their poles at the marks are at most simple.

\begin{pushforwardlemma}[Pushforward]\label{l:pushforward}
Let $H:\CC\to\CC$ be nonconstant and entire, and let $A_s,A_t\subset\CC$ be finite sets such that $H(A_s)\subset A_t$ and
$H:\CC\setminus H^{-1}(A_t)\to\CC\setminus A_t$ is a covering. For every integrable measurable quadratic differential $\eta=u(z)\,\dd z^2$, the inverse-branch sum
\[
 p=H_*\eta,\qquad
 p(w)=\left(\sum_{H(z)=w}\frac{u(z)}{H'(z)^2}\right)\dd w^2
\]
converges absolutely for almost every $w$, defines an integrable measurable quadratic differential, and satisfies $\|p\|_1\le\|\eta\|_1$. For every measurable target set $W$,
\[
 \int_W\sum_{H(z)=w}\frac{|u(z)|}{|H'(z)|^2}\,\dd A(w)
       =\int_{H^{-1}(W)}|u(z)|\,\dd A(z).
\]
This area identity also holds for arbitrary measurable coefficients, with nonnegative integrals allowed to be infinite.

If in addition $\eta\in Q(A_s^+)$, the sum converges absolutely locally uniformly off $A_t$ and $p\in Q(A_t^+)$. For a nonzero $\eta\in Q(A_s^+)$, equality of the norms forces $\eta=cH^*p$ for a constant $c>0$. Consequently $\|H_*\eta\|_1<\|\eta\|_1$ for every nonzero $\eta\in Q(A_s^+)$ when $H$ is transcendental; when $H$ is a polynomial of degree $D$, equality for such $\eta$ forces $c=1/D$.
\end{pushforwardlemma}
\begin{proof}
Partition $\CC\setminus A_t$ into countably many disjoint Borel subsets of disks with closure disjoint from $A_t$. Each disk has at most countably many inverse branches with disjoint images. Change of variables on every sheet and Tonelli's theorem give the displayed area identity for measurable $u$. The exceptional sets and their inverse images have area zero. For integrable $u$ the nonnegative fiber sum has finite integral, so it is finite almost everywhere. This proves absolute convergence of the complex sum almost everywhere, and the triangle inequality gives the norm bound.

Now suppose $\eta\in Q(A_s^+)$. Over a disk $D_0$ with $\overline D_0\cap A_t=\varnothing$, write $\xi_j$ for the inverse branches. The holomorphic coefficients $b_j=(u\circ\xi_j)(\xi_j')^2$ satisfy
\[
 \sum_j\int_{D_0}|b_j|\,\dd A
       =\int_{H^{-1}(D_0)}|\eta|\le\|\eta\|_1.
\]
For each compact $K\subset D_0$, the area mean-value inequality gives
$\sup_K|b_j|\le C_{K,D_0}\int_{D_0}|b_j|\,\dd A$.
The Weierstrass test proves absolute locally uniform convergence and holomorphy of the sum.

An $L^1$ holomorphic coefficient on a punctured disk has at most a simple pole. Indeed, integrability gives radii $r_j\downarrow0$ with
$r_j^2\int_0^{2\pi}|v(r_je^{i\theta})|\,\dd\theta\to0$; otherwise the area integral would dominate a divergent multiple of $\int\dd r/r$. Cauchy's formula for the Laurent coefficients then makes every coefficient of $z^{-m}$, $m\ge2$, zero. Apply this at each target mark and, in the coordinate $1/w$, at infinity. Thus $p$ extends meromorphically to the sphere with at most simple marked poles.

If equality holds and $\eta\ne0$, then $p\ne0$. The triangle-inequality defect is nonnegative and has integral $\|\eta\|_1-\|p\|_1=0$. Thus, on almost every regular target fiber, every nonzero inverse-branch contribution has the same argument as $p$. Hence the meromorphic function $\eta/H^*p$ on the plane is nonnegative real almost everywhere where defined. On a regular disk where this quotient is holomorphic, continuity and the open mapping theorem make it constant; meromorphic continuation on the connected source gives the same constant everywhere. Thus $\eta=cH^*p$ with $c>0$, since $\eta\ne0$. For transcendental $H$, the great Picard theorem gives infinitely many preimages of every finite value except possibly one. The area identity therefore yields
\[
 \int_{\CC}|H^*p|=\int_{\CC}N_H(w)|p(w)|=\infty,
\]
where $N_H$ counts regular preimages, whereas $\eta=cH^*p$ is integrable. This contradiction proves strictness. For a polynomial of degree $D$, the identity $H_*H^*p=Dp$ on regular target disks gives $p=cDp$, so $c=1/D$.
\end{proof}

For a finitely marked sphere, $T_x^*\T=Q(x)$ with its $L^1$ norm; see \cite[\S1.1, p.~5 of the author version]{BCT}. Poles are allowed at every mark, including additional finite marks; the dimension depends on the number of marks. For the entire representative $h_x$ from the marked structure $\sigma x$ to $x$, the cotangent map is
\[
             (D\sigma_x)^*=(h_x)_*:Q(\sigma x)\longrightarrow Q(x).
\]
The marked entire setting, allowing additional marks, is given in \cite[Definition~2.14 and Proposition~2.21]{MPR}; holomorphy of pullback is stated just before Proposition~2.22 there. To prove the displayed identity also for infinitely many sheets, let $h=h_x$. Differentiating Beltrami pullback gives $\nu\mapsto h^*\nu$ on tangent representatives, where
\[
 (h^*\nu)(z)=\nu(h(z))\frac{\overline{h'(z)}}{h'(z)}
\]
off the isolated critical points. For a bounded target Beltrami differential $\nu$ and $q=u(z)\,\dd z^2\in Q(\sigma x)$, absolute integrability follows from
\[
 \int_{\CC}|u(z)|\,|\nu(h(z))|\,\dd A(z)
       \le\|\nu\|_\infty\|q\|_1<\infty.
\]
Partition the regular target into countably many Borel pieces in inverse-branch disks, as in the lemma, and change variables on each sheet. The Jacobian cancels the conjugate derivative factor. Absolute integrability permits the sums and integrals to be exchanged, giving
\[
 \int_{\CC}u(z)\nu(h(z))\frac{\overline{h'(z)}}{h'(z)}\,\dd A(z)
 =\int_{\CC}\nu(w)\sum_{h(z)=w}\frac{u(z)}{h'(z)^2}\,\dd A(w).
\]
This is precisely $\langle q,h^*\nu\rangle=\langle h_*q,\nu\rangle$. The lemma ensures that $h_*q\in Q(x)$: target marks contain all finite singular values and all images of source marks. If $\nu$ is infinitesimally trivial on the target, it annihilates $Q(x)$, so the identity shows that $h^*\nu$ annihilates every source cotangent vector. The formula therefore descends to tangent classes and identifies the transpose of $D\sigma_x$. Both cotangent spaces are those of the finitely marked spheres.

The finite-degree model is \cite[Proposition~3.2]{DH}, \cite[\S1.3]{BCT}; the exponential case is treated in \cite[\S3.2]{HSS}. For transcendental $h$, combine the cotangent identity $(D\sigma_x)^*=h_*$ with the strict norm inequality in Lemma~\ref{l:pushforward}. Compactness of the unit sphere of $Q(\sigma x)$ gives $\|(D\sigma_x)^*\|<1$ at each point. The $L^1$ cotangent norms vary continuously in local bundle coordinates: on a marked sphere, this follows from the rational coefficients and the uniform integrability of moving simple poles. Since $\sigma$ is holomorphic, $x\mapsto\|(D\sigma_x)^*\|$ is therefore continuous. The tangent norm is dual to this $L^1$ norm, and $d_T$ is its associated length metric \cite[\S\S3, 5]{Ant}. A compact Teichmüller geodesic segment consequently has a common derivative bound below one; integration along it gives $d_T(\sigma x,\sigma y)<d_T(x,y)$ for $x\ne y$. This proves the strict contraction asserted in \cite[Proposition~2.22(2)]{MPR}.

\emph{Scope of the extremal-length preliminaries.} The facts below, and Theorem~\ref{l:record}, apply to connected orientable surfaces $S$ of finite type without boundary, with ends treated as punctures. The preceding Thurston-pullback discussion concerns the marked sphere; we return to that setting after the theorem. When using geodesic laminations we assume $\chi(S)<0$; the proof treats the closed torus by passing to the once-punctured torus, and the spheres with at most three punctures separately.

\subsection*{Extremal length from a cylinder}\label{bg:length}
\addcontentsline{toc}{subsection}{Extremal length from a cylinder}
For an essential simple class $\alpha$, extremal length and its annular characterization are
\[
 \Ext_x\alpha=\sup_\rho\frac{L_\rho(\alpha)^2}{\area_\rho(x)},
 \qquad
 \frac1{\Ext_x\alpha}=\sup_{D:\,\mathrm{core}(D)=\alpha}\Mod D .
\]
Here $\rho|\dd z|$ ranges over conformal metrics of positive finite area, $L_\rho(\alpha)$ is the infimum of lengths in the marked class, and $D$ ranges over embedded annuli \cite[Definition~2.1]{FM}.

A Euclidean cylinder of circumference $h$ and height $w$ has modulus $w/h$ and core extremal length $h/w$. Indeed, for any density, Cauchy--Schwarz on the horizontal circles and integration in height give $wL_\rho^2\le h\area_\rho$; the Euclidean metric gives equality. The coordinate $\log z$ gives
\[
 \Mod\{r<|z|<R\}=\frac1{2\pi}\log(R/r).
\]
A connected degree-$d$ cover of an annulus $D$ has modulus $\Mod D/d$. This accounts for the reciprocal-degree weights below and explains why an annulus of large modulus makes its core short.

\subsection*{Quadratic differentials and measured foliations}\label{bg:fol}
\addcontentsline{toc}{subsection}{Quadratic differentials and measured foliations}
A quadratic differential $q=u(z)\,\dd z^2$ defines the coordinate-independent length element $|u|^{1/2}|\dd z|$, area measure $|q|=|u|\,\dd x\,\dd y$, and norm $\|q\|_1=\int|q|$. Away from zeros and poles, a primitive of a local square root gives $q=\dd\zeta^2$; transitions are $\zeta\mapsto\pm\zeta+c$. Integrability allows at most simple poles at punctures, since an order-$m$ pole has radial area integral comparable to $\int_0^\epsilon r^{1-m}\,\dd r$.

The vertical leaves $\Re\zeta=\mathrm{constant}$ have transverse measure $|\dd\Re\zeta|$; horizontal leaves use $|\dd\Im\zeta|$. A measured foliation is considered up to isotopy and Whitehead moves, which collapse or expand leaf segments between singularities. A cylinder of transverse width $a$ represents the weighted core $a\alpha$. For a test curve $\beta$, $i(U,\beta)$ is the infimum of its transverse measure in the class; for $U=a\alpha$ this is $a$ times the geometric intersection number. The pairing is jointly continuous \cite[Corollary~1.11, p.~468]{Rees}; see \cite[\S5, p.~5 of the arXiv version]{Ant} for punctured surfaces. We include $0$, with $i(0,U)=0$; continuity there also follows from Minsky's inequality below.

Weighted simple curves are dense in measured foliation space, and multiplying a transverse measure by $c>0$ multiplies extremal length by $c^2$. On each marked structure $x$, the Hubbard--Masur theorem gives the unique integrable holomorphic differential whose \emph{vertical} measured foliation represents a prescribed $U$. We define $\Ext_xU$ to be its area and set $\Ext_x0=0$. This agrees with the simple-curve definition and its continuous, degree-two homogeneous extension on surfaces of finite type, including punctured surfaces \cite[Theorem~5.1]{Ant}; the original closed-surface statement is in \cite[remark after Proposition~3, p.~34]{Ker}. Changing $x$ keeps $U$ as a marked topological object but generally changes its representing differential and its area. In particular, the differentials realizing $G$ on $g(t)$ and on $\sigma^k g(t)$ generally differ.

We use the standard measured foliation space, or, when $\chi(S)<0$, equivalently measured geodesic laminations on one fixed complete hyperbolic surface. Denote geometric intersection number by $i$. The square root of extremal length is continuous and homogeneous of degree one, its unit ball is compact, and the duality formula is
\begin{equation}\label{eq:duality}
 \sqrt{\Ext_x U}=\sup_{V\ne0}\frac{i(U,V)}{\sqrt{\Ext_x V}} .
\end{equation}
We use the topology of measured foliations determined by intersection with simple classes and the density of weighted simple curves \cite{FLP}. Two measured foliations $U,V$ are called \emph{compatible} if $i(U,V)=0$. When $\chi(S)<0$, their geodesic representatives have no transverse crossings, although their supports may overlap. Their sum is defined by adding the transverse measures on the union of these supports, and intersection with a test class is additive on such sums. A pointwise bound on all intersection numbers gives the same bound on square roots of extremal lengths by the duality formula \eqref{eq:duality}.

Projective measured foliation space identifies positive rescalings. The normalization $\Ext_oU=1$ selects one representative of each nonzero class, giving a compact space in which short foliations can converge even as their curve classes vary \cite{FLP,Wal}.

The duality formula is due to Gardiner--Masur \cite{GM}. To recall the argument, let $q_U$ be the Hubbard--Masur differential for $U$ on $x$, allowing at most simple poles at the punctures \cite{HM}, \cite[\S5, Theorem~5.1]{Ant}. For any simple class $\beta$ its $q_U$-length dominates its transverse intersection with $U$. Testing extremal length in the metric $|q_U|^{1/2}$ therefore gives $i(U,\beta)^2\le\|q_U\|_1\Ext_x\beta$. Density gives the inequality $i(U,V)^2\le\Ext_xU\,\Ext_xV$ for every pair of measured foliations. This is Minsky's inequality \cite[Lemma~5.1]{Min}. The horizontal foliation of $q_U$ has intersection $\|q_U\|_1$ with $U$ and extremal length $\|q_U\|_1=\Ext_xU$, giving equality in the supremum when $U\ne0$. We shall also use Kerckhoff's formula \cite[Theorem~4]{Ker} in its finite-type formulation \cite[Theorem~2.2 and the following remark]{FM}, together with its distortion consequence:
\begin{equation}\label{eq:kerckhoff}
 e^{2d_T(x,y)}=\max_{U\ne0}\frac{\Ext_y U}{\Ext_x U},
 \qquad
 e^{-2d_T(x,y)}\Ext_xU\le\Ext_y U\le e^{2d_T(x,y)}\Ext_xU .
\end{equation}
The ratio depends only on the projective class of $U$. The factor two in \eqref{eq:kerckhoff}, and hence in the record-time normalization, comes from $d_T=\tfrac12\log K$.

At a \emph{record time} $n$, the distance $R=d_T(o,\sigma^n o)$ dominates all earlier distances. Kerckhoff's formula supplies a foliation of extremal length $1$ at $o$ and $e^{-2R}$ at $\sigma^n o$. The proof retains compact sets of such short foliations, since a single extremizer may change with $n$. Their compatible limits and finitely many test curves will produce one $G$ and one bound for every starting point and depth.

Karlsson \cite[Theorems~5 and~6]{Kar14} used a Gardiner--Masur limit point of an orbit to bound the growth of extremal lengths of curves under a holomorphic self-map of Teichmüller space. His proof uses holomorphy only through nonexpansion. Theorem~\ref{l:record} extends this boundary estimate in a different direction. For an unbounded orbit it produces a single measured foliation whose extremal length satisfies an upper bound uniform in both the starting point and the iterate.

\begin{samepage}
\begin{theorem}\label{l:record}
Let $S$ be a connected orientable surface of finite type without boundary, and let $\T=\mathrm{Teich}(S)$ be its Teichmüller space, with the ends of $S$ treated as punctures.
Suppose that $\sigma:\T\to\T$ is $1$-Lipschitz for the Teichmüller metric and has an unbounded forward orbit.
Then there are a nonzero measured foliation $G$ on $S$ and a constant $C\ge1$ with
\begin{equation}\label{eq:displacement}
                  \Ext_{\sigma^k x}G\le C\Ext_xG
                  \qquad(x\in\T,\ k\ge0).
\end{equation}
\end{theorem}
\end{samepage}
\begin{proof}
A sphere with at most three punctures has a one-point Teichmüller space, so every orbit is bounded.
Marking one point on a closed torus identifies its Teichmüller space isometrically with that of the once-punctured torus, since a translation can align the marked points without changing the dilatation of a comparison map.
On both surfaces a measured foliation is specified by a slope and its transverse weight. In the flat model $\CC/(\mathbb Z+\tau\mathbb Z)$ with $\Im\tau>0$, the class of a primitive vector $(a,b)$ has extremal length $|a+b\tau|^2/\Im\tau$ on either surface \cite[pp.~566--568]{Min99}.
Homogeneity and density give the same identification for all measured foliations. Thus the estimate for the once-punctured torus gives the estimate on the closed torus with the same $G$ and $C$.

We may now assume that $S$ has negative Euler characteristic and realize its measured foliations as geodesic laminations with transverse measures in a complete finite-area hyperbolic metric.

\textbf{1. Record times and normalization.}
Fix $o\in\T$ and put $x_j=\sigma^j o$. If $y$ has an unbounded orbit, then $d_T(\sigma^j o,\sigma^j y)\le d_T(o,y)$ for every $j$, so the orbit of $o$ is also unbounded.

Choose $n_i\uparrow\infty$ with $R_i=d_T(o,x_{n_i})\to\infty$ and $d_T(o,x_j)\le R_i$ for $0\le j\le n_i$. For fixed $k$ and $n_i\ge k$ put
\[
     K_{i,k}=\{U:\Ext_{x_{n_i-k}}U\le e^{-2R_i}\},
     \qquad \mathcal U_o=\{U:\Ext_o U\le1\}.
\]
The closed unit ball $\mathcal U_o$ consists of all measured foliations whose extremal length on the fixed marked surface $o$ is at most one. If $F$ is scaled so that $\Ext_o F=1$, the ball contains exactly the multiples $tF$ with $0\le t\le1$ along that ray, since $\Ext_o(tF)=t^2$.
Extremal-length distortion and the record property put every $K_{i,k}$ in the same compact metrizable ball $\mathcal U_o$. Each is nonempty and compact. Compactness of the Hausdorff space of nonempty compact subsets of $\mathcal U_o$ and a diagonal extraction give limits $K_k$ for all nonnegative integers $k$. Kerckhoff's formula in the order $\Ext_o/\Ext_{x_{n_i}}$ has a maximizer on compact projective foliation space. Normalize it at $o$ to length $\Ext_o U_i=1$. Then $\Ext_{x_{n_i}}U_i=e^{-2R_i}$. Any cluster point of the $U_i$ lies in $K_0$ and still has length one at $o$.

\textbf{2. A single finite family of test curves.}
Let $D=d_T(o,\sigma o)$. Nonexpansion gives $d_T(x_{n_i-k},x_{n_i})\le kD$. Distortion and quadratic homogeneity, first before taking limits and then by continuity of rescaling, give
\begin{equation}\label{eq:incl}
                  e^{-kD}K_0\subset K_k\subset e^{kD}K_0 .
\end{equation}
For example, if $U_i\in K_{i,0}$ tends to $U$, then
$\Ext_{x_{n_i-k}}(e^{-kD}U_i)\le e^{-2kD}e^{2kD}\Ext_{x_{n_i}}U_i\le e^{-2R_i}$.
Thus $e^{-kD}U\in K_k$. Starting with approximants in $K_{i,k}$ and interchanging the two times proves $e^{-kD}K_k\subset K_0$. Although these inclusions identify a common linear span, their factors grow with $k$. The bound on coefficients below uses the separate fact $K_k\subset\mathcal U_o$.

For $U,V\in K_0$ take approximants from the same $K_{i,0}$. Minsky's inequality there bounds their intersection by $e^{-2R_i}$, so $i(U,V)=0$. Any finite family in $K_0$ has noncrossing geodesic supports. Its nonnegative sums are measured laminations, and intersection with every simple class is additive on these sums.

Write $I_U(\alpha)=i(U,\alpha)$ on the set of essential simple classes. The functions $I_U$ for $U\in K_0$ span a finite-dimensional real vector space. If $I_{F_1},\ldots,I_{F_m}$ are linearly independent, the map $(c_1,\ldots,c_m)\mapsto\sum c_\ell F_\ell$ for $c_\ell>0$ is continuous and injective, by intersection additivity. Measured foliation space is homeomorphic by the finite-type Hubbard--Masur theorem at $o$ \cite[Theorem~5.1]{Ant} to the space of integrable holomorphic quadratic differentials on $S$. If $S$ has genus $g$ and $n$ punctures, this space has complex dimension $3g-3+n$ by Riemann--Roch, allowing at most simple poles at the punctures. Invariance of dimension therefore gives $m\le 6g-6+2n$.

Choose a basis $I_{F_1},\ldots,I_{F_b}$ from $K_0$ and put $G=\sum_{\ell=1}^b F_\ell$. Step~1 gives a nonzero element of $K_0$ with extremal length one at $o$, so $b\ge1$ and $G\ne0$. There are simple classes $\beta_1,\ldots,\beta_b$ for which the matrix $J=(i(F_\ell,\beta_j))_{j,\ell}$ is invertible. Otherwise the evaluation rows would span a proper subspace of $\RR^b$ and a nonzero vector orthogonal to all of them would give a dependence. For $U\in K_k$ its intersection function is in this span by the second inclusion in \eqref{eq:incl}. Its coordinate vector is
\[
                 c(U)=J^{-1}(i(U,\beta_j))_{j=1}^b .
\]
Since $U\in\mathcal U_o$, each entry on the right before applying $J^{-1}$ is at most $\sqrt{\Ext_o\beta_j}$ by Minsky. Thus $|c_\ell(U)|\le B$ for every $k$, with the single finite constant $B=\|J^{-1}\|_\infty\max_j\sqrt{\Ext_o\beta_j}$, where $\|\cdot\|_\infty$ is the induced matrix norm. Nonnegativity of $I_{F_\ell}$ implies $i(U,\alpha)\le B\,i(G,\alpha)$ for every simple $\alpha$. By homogeneity and density this holds against every measured foliation. Extremal-length duality \eqref{eq:duality} gives $\Ext_xU\le B^2\Ext_xG$ for all $x$.

\textbf{3. The comparison at arbitrary $x$ and $k$.}
For every fixed $y$ and $k$, quadratic homogeneity and Kerckhoff's formula give the exact identity
\[
     \max_{U\in K_{i,k}}\Ext_y U
        =\exp\!\left(2d_T(y,x_{n_i-k})-2R_i\right).
\]
Indeed, put $z=x_{n_i-k}$. For every $U\in K_{i,k}$, Kerckhoff's formula \eqref{eq:kerckhoff} and the defining bound $\Ext_z U\le e^{-2R_i}$ give
\[
    \Ext_y U\le e^{2d_T(z,y)}\Ext_z U\le e^{2d_T(z,y)-2R_i}.
\]
To attain equality, choose $F$ maximising $\Ext_y F/\Ext_z F$ and set $U=tF$ with $t=e^{-R_i}/\sqrt{\Ext_z F}$. Both extremal lengths scale by $t^2$, so $U$ still attains the maximal ratio $e^{2d_T(z,y)}$, while $\Ext_z U=e^{-2R_i}$. Thus $U\in K_{i,k}$ attains both inequalities, and $d_T(z,y)=d_T(y,z)$ gives the claimed identity.

Compare $y=\sigma^k x$ with index zero to $y=x$ with index $k$. Since $\sigma^k x_{n_i-k}=x_{n_i}$, nonexpansion gives $d_T(\sigma^k x,x_{n_i})\le d_T(x,x_{n_i-k})$. Applying the identity above with the same $R_i$ on both sides gives $\max_{U\in K_{i,0}}\Ext_{\sigma^k x}U\le\max_{U\in K_{i,k}}\Ext_xU$. As $K_{i,0}\to K_0$ and $K_{i,k}\to K_k$ in Hausdorff distance, continuity of extremal length gives convergence of both maxima and hence the first inequality below.
\[
      \max_{U\in K_0}\Ext_{\sigma^k x}U
         \le\max_{U\in K_k}\Ext_xU\le B^2\Ext_xG .
\]
Indeed, if compact sets $L_i$ converge in Hausdorff distance to $L$ inside $\mathcal U_o$, each maximizer of a fixed continuous function on $L$ has approximants from $L_i$. Conversely any sequence of maximizers on $L_i$ has a subsequence tending to a point of $L$. These two comparisons give convergence of the maxima. We apply this separately for each fixed pair $(x,k)$ to the same previously chosen sets.

Put $y=\sigma^k x$. Each $F_\ell$ belongs to $K_0$, so the preceding estimate gives
\[
   \Ext_y F_\ell\le\max_{U\in K_0}\Ext_y U\le B^2\Ext_xG
   \qquad(1\le\ell\le b).
\]
To pass from the individual foliations to their sum $G$, fix a test foliation $V$ with $\Ext_y V=1$.
The $F_\ell$ are compatible, so their transverse measures add. Thus $i(G,V)=\sum_{\ell=1}^b i(F_\ell,V)$, first for weighted simple curves and then for every measured foliation by density and continuity.
By duality \eqref{eq:duality}, $\sqrt{\Ext_y F_\ell}$ is the supremum of $i(F_\ell,W)$ over all $W$ with $\Ext_y W=1$. In particular it bounds $i(F_\ell,V)$ for this same $V$. Hence
\[
   i(G,V)=\sum_{\ell=1}^b i(F_\ell,V)
      \le\sum_{\ell=1}^b\sqrt{\Ext_y F_\ell}
      \le bB\sqrt{\Ext_xG}.
\]
Taking the supremum over all such $V$ gives $\sqrt{\Ext_yG}\le bB\sqrt{\Ext_xG}$ by the same duality formula. Squaring proves \eqref{eq:displacement} with $C=(bB)^2$. The family of $b$ foliations was fixed along the record subsequence, and Step~2 chose one $B$ for every $K_k$. Thus the same $C$ works for all $x$ and $k$.
\end{proof}

We return to the marked sphere $S=\widehat{\CC}\setminus A^+$. For the Thurston pullback of a transcendental map, the unbounded-orbit hypothesis of Theorem~\ref{l:record} holds whenever the pullback has no fixed point. Indeed, \cite[Proposition~2.22(2)]{MPR} gives $d_T(\sigma x,\sigma y)<d_T(x,y)$ for every $x\ne y$ by taking the compact set $\{x,y\}$. A bounded orbit would have compact closure $\Omega$ by properness of $\T$, with $\sigma(\Omega)\subset\Omega$. The continuous function $x\mapsto d_T(x,\sigma x)$ would attain its minimum on $\Omega$ at some $y$. If $\sigma y\ne y$, then $d_T(\sigma y,\sigma^2y)<d_T(y,\sigma y)$ contradicts minimality. Thus $y$ would be a fixed point.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=0.85]
\foreach \r in {1.1,2.0,3.0}{\draw[pine!45,dashed] (0,0) circle (\r);}
\fill (0,0) circle (1.6pt) node[below left]{$o$};
\draw[rust,thick,-{Stealth}] plot[smooth,tension=0.6] coordinates {(0,0) (0.5,0.3) (0.8,-0.5) (1.1,0.0) (0.6,0.9) (1.4,1.1) (2.0,0.0) (1.5,-1.0) (1.8,-1.6) (2.5,-0.9) (3.0,0.0)};
\foreach \p in {(0.5,0.3),(0.8,-0.5),(0.6,0.9),(1.4,1.1),(1.5,-1.0),(1.8,-1.6),(2.5,-0.9)}{\fill[rust] \p circle (1.2pt);}
\foreach \p/\l in {(1.1,0.0)/x_{n_1},(2.0,0.0)/x_{n_2},(3.0,0.0)/x_{n_3}}{\fill[pine] \p circle (2pt); \node[pine,font=\scriptsize,above right] at \p {$\l$};}
\node[font=\scriptsize,pine,align=left] at (-3.4,2.3) {records: $d_T(o,x_j)\le R_i$\\ for $j\le n_i$};
\draw[pine,-{Stealth}] (3.3,2.1) node[right,font=\scriptsize,align=left]{at $x_{n_i}$ a foliation $U_i$ with\\ $\Ext_oU_i=1$ has $\Ext_{x_{n_i}}U_i=e^{-2R_i}$} -- (3.08,0.25);
\begin{scope}[shift={(8.6,-0.2)}]
\draw[thick,pine] (0,0) circle (1.5);
\fill[mist] (0,0) -- (40:1.5) arc (40:70:1.5) -- cycle;
\draw[very thick,rust] (40:1.5) arc (40:70:1.5);
\node[font=\scriptsize,rust] at (55:2.02) {$\mathbb P(K_0\setminus\{0\})$};
\node[font=\scriptsize,align=center] at (0,-1.95) {projective classes of nonzero\\ limits with pairwise $i=0$};

\end{scope}
\end{tikzpicture}
\caption{Record times (left) give a Hausdorff limit $K_0$ of normalized short-foliation sets. The arc (right) schematically represents its nonzero projective classes, whose pairwise intersections vanish. The construction of $G$ and the uniform bound over all $K_k$ are in Steps~2--3.}
\label{fig:record}
\end{figure}

\emph{A boundary interpretation.} A horofunction is a limit of normalized distance profiles $x\mapsto d(x,z)-d(o,z)$ as $z$ escapes to infinity. The following remark relates the record-time construction to this boundary language.

\begin{remark}\label{r:wolff}
For the record subsequence, put $h_k(x)=\lim_i(d_T(x,x_{n_i-k})-R_i)$. Step~3 and Hausdorff convergence give existence of the limit and $\max_{K_k}\Ext_x=e^{2h_k(x)}$. This is the horofunction normalization for $k=0$, and differs from it by a constant for fixed $k$. Liu--Su \cite{LS} identify the horofunction and Gardiner--Masur compactifications; see also \cite[Theorem~1.3 and \S6]{Wal} and \cite{Miy}. Nonexpansion gives $h_0\circ\sigma^k\le h_k$, as in Beardon--Karlsson's Wolff--Denjoy approach \cite{Bea,Kar}, applied to Teichmüller space in \cite{Kar14}. The theorem adds $h_k\le h_0+\log(bB)$ uniformly in $k$, by representing the compatible limit sets through one foliation $G$.

For a mapping class $\varphi$, $\Ext_{\varphi^kx}G=\Ext_x(\varphi^{-k}G)$. A pseudo-Anosov gives the expanding lamination, and a Dehn twist $T_\gamma$ gives $G=\gamma$, both with $C=1$. On $\mathrm{Teich}(S_{0,4})\cong\mathbb H$, the theorem is a coarse analogue of Wolff's invariant-horoball lemma: $\log\Ext_xG$ increases by at most $\log C$ under any iterate. For a Levy cycle of $p$ curves, the degree-one annular lifts and duality give \eqref{eq:displacement} for their sum with $C=p^2$.
\end{remark}

Write $\Sigma$ for the punctured target sphere representing $o$, with its marking. Rescale $G$ so its Hubbard--Masur differential $q$ on $\Sigma$ has area one. Let $g(t)$ be its Teichmüller ray. In regular coordinates write $\zeta_t=e^tx+ie^{-t}y$ and $q_t=\dd\zeta_t^2$; the affine map $\phi_t:x+iy\mapsto\zeta_t$ from the initial flat surface to the time-$t$ surface is the \emph{ray marking}. The marked vertical measure of $q_t$ is $e^tG$, and the area stays one. Thus $e^{-2t}q_t$ realizes $G$ and the area identity gives $\Ext_{g(t)}G=e^{-2t}$ \cite[Theorem~5.1]{Ant}. In particular
\begin{equation}\label{eq:ray}
                  \Ext_{\sigma^k g(t)}G\le C e^{-2t}
                       \qquad(t\ge0,\ k\ge0).
\end{equation}

\emph{Standing input.} Sections~\ref{sec:flat}--\ref{sec:persistence} use only a normalized nonzero $G$ satisfying \eqref{eq:displacement}, its Hubbard--Masur differential and its ray, together with the stated hypotheses on the marked entire maps. No further property of the record-time construction is needed. Nonexpansion of $\sigma$ supplies the energy monotonicity in Section~\ref{sec:transport}; absence of Levy cycles is invoked where stated.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=0.82]
\begin{scope}
\fill[mist] (0,0) rectangle (1.2,2.0); \draw[pine,thick] (0,0)--(0,2) (1.2,0)--(1.2,2);
\draw[pine!70,dashed] (0,0)--(1.2,0) (0,2)--(1.2,2);
\foreach \x in {0.3,0.6,0.9}{\draw[pine!60] (\x,0)--(\x,2);}
\node[font=\scriptsize,below,align=center] at (0.6,-0.1) {vertical cylinder\\ of $q$ at $t=0$};
\end{scope}
\draw[-{Stealth},thick] (1.55,1)--(2.55,1) node[midway,above,font=\scriptsize]{$\phi_t$};
\begin{scope}[shift={(2.9,0.55)}]
\fill[mist] (0,0) rectangle (3.0,0.9); \draw[pine,thick] (0,0)--(0,0.9) (3.0,0)--(3.0,0.9);
\draw[pine!70,dashed] (0,0)--(3,0) (0,0.9)--(3,0.9);
\foreach \x in {0.75,1.5,2.25}{\draw[pine!60] (\x,0)--(\x,0.9);}
\node[font=\scriptsize,below,align=center] at (1.5,-0.1) {modulus $e^{2t}m$:\\ core stays short};
\end{scope}
\begin{scope}[shift={(7.7,0)}]
\fill[sand] (0,0)--(1.0,0)--(1.6,2.0)--(0.6,2.0)--cycle;
\draw[rust,thick] (0,0)--(0.6,2.0) (1.0,0)--(1.6,2.0);
\draw[rust!60,dashed] (0,0)--(1,0) (0.6,2)--(1.6,2);
\node[font=\scriptsize,below,align=center] at (0.8,-0.1) {core vector $(h,v)$,\\ $h\neq0$};
\end{scope}
\draw[-{Stealth},thick] (9.65,1)--(10.55,1) node[midway,above,font=\scriptsize]{$\phi_t$};
\begin{scope}[shift={(10.8,0.55)}]
\fill[sand] (0,0)--(2.5,0)--(4.1,0.9)--(1.6,0.9)--cycle;
\draw[rust,thick] (0,0)--(1.6,0.9) (2.5,0)--(4.1,0.9);
\draw[rust!60,dashed] (0,0)--(2.5,0) (1.6,0.9)--(4.1,0.9);
\node[font=\scriptsize,below,align=center] at (2.05,-0.1) {modulus $A_C/(e^{2t}h^2+e^{-2t}v^2)$\\ $\to0$ (see \eqref{eq:modulus})};
\end{scope}
\end{tikzpicture}
\caption{The ray stretches natural coordinates by $(x,y)\mapsto(e^tx,e^{-t}y)$. Vertical cylinders gain modulus by $e^{2t}$; every nonvertical cylinder eventually loses modulus. These are the alternatives used in Sections~\ref{sec:closed} and~\ref{sec:persistence}.}
\label{fig:stretch}
\end{figure}

\subsection*{Meromorphic and rational representatives}\label{sec:merrat-setup}
\addcontentsline{toc}{subsection}{Meromorphic and rational representatives}
For a marked meromorphic map $(f,A)$ of infinite degree and stable parabolic type put again $\T=\mathrm{Teich}(\widehat\CC,A^+)$. Given a target marking $\phi$, let $\psi:\RR^2\to\CC$ uniformize the structure for which $\phi f$ is holomorphic, and extend it by $\psi(\infty)=\infty$. Then $h=\phi f\psi^{-1}:\CC\to\widehat\CC$ is meromorphic and $\sigma[\phi]=[\psi]$. An isotopy of $\widehat\CC$ fixing $\phi(A^+)$ lifts through $h$ off $h^{-1}(\phi(A^+))$, extends across these isolated points by the local power model, and fixes $\psi(A)$ because $f(A)\subset A^+$. So $\sigma$ is well defined, and a fixed point is equivalent to a realization \cite[\S2]{Mer}. A composition of $k$ one-step meromorphic representatives represents $f^k$; it is defined off the closed countable set of points that reach $\infty$ before the last step \cite[\S3]{Mer}.

For a branched covering of the sphere, pulling back the complex structure by $M\circ f$, for a marking $M$ with $M(\infty)=\infty$, and uniformizing gives a marking $M'$ and a rational map $F$ of degree $D$ with $M\circ f=F\circ M'$ exactly \cite[Proposition~2.2]{DH}; a fixed point of $\sigma$ is equivalent to a realization \cite[Proposition~2.3]{DH}, \cite{BCT}. In both cases the pullback of a $K$-quasiconformal change of marking is $K$-quasiconformal, so $\sigma$ is $1$-Lipschitz.

\begin{pushforwardlemma}[Pushforward for meromorphic and rational representatives]\label{l:pushforward-gen}
Let $H$ be either a composition of $k\ge1$ one-step meromorphic representatives, defined off a closed countable set $Z_H\subset\widehat\CC$ containing $\infty$, or a rational map of degree $D$ (in which case $Z_H=\varnothing$). Let $A_s,A_t\subset\widehat\CC$ be finite, with $\infty\in A_t$, $H(A_s\setminus Z_H)\subset A_t$, and suppose that $H$ is a covering from its domain minus $H^{-1}(A_t)$ onto $\widehat\CC\setminus A_t$. Then the conclusions of Lemma~\ref{l:pushforward} hold, with $Q(\cdot)$ the integrable differentials holomorphic off the marks, including $\infty$. If $H$ has infinite degree, $\|H_*\eta\|_1<\|\eta\|_1$ for every nonzero $\eta\in Q(A_s)$. If $H$ is rational of degree $D$, equality forces $\eta=H^*p/D$ with $p=H_*\eta$.
\end{pushforwardlemma}
\begin{proof}
The proof of Lemma~\ref{l:pushforward} uses only the covering over the complement of the target marks, partitioned into Borel pieces of disks (with the coordinate $1/w$ near $\infty$), change of variables on the at most countably many sheets, and the local integrability argument at each target mark. The sets $Z_H$ and $H^{-1}(A_t)$ have area zero. The sphere minus the closed countable set $Z_H$ is path connected (two line segments through a generic intermediate point suffice in a plane chart). Hence in the equality case meromorphic continuation of the local proportionality gives $\eta=cH^*p$ with $c>0$. If $H$ has infinite degree, write $H=H'\circ F$, where $F$ is the factor applied first, a transcendental meromorphic function, and $H'$ is the composition of the others ($H'=\mathrm{id}$ if $k=1$). By the area formula $\int|H^*p|=\int N_F\,|H'^*p|$, where $N_F(z)$ counts $F$-preimages. By Picard's theorem $N_F(z)=\infty$ for all but at most two $z$, and $H'^*p\ne0$. So $\int|H^*p|=\infty$, contradicting integrability of $\eta$. If $H$ is rational, $H_*H^*p=Dp$ gives $c=1/D$.
\end{proof}

The identification $(D\sigma_x)^*=(h_x)_*$ proved after Lemma~\ref{l:pushforward} uses only the covering and change of variables, so it holds for meromorphic representatives; for rational ones it is \cite[Proposition~3.2]{DH}. The meromorphic pullback is holomorphic: in local Beltrami coordinates it is induced by the complex-linear pullback under the holomorphic representative, composed with local holomorphic sections and the Teichm\"uller projection. For meromorphic maps of infinite degree, Lemma~\ref{l:pushforward-gen} and compactness of unit cotangent spheres give $\|(D\sigma_x)^*\|<1$ at every point, and the continuity of the cotangent norm shown after Lemma~\ref{l:pushforward} gives strict contraction on compact sets.

\subsection*{The unbounded-orbit hypothesis for meromorphic maps and branched coverings}\label{sec:rational-contraction}
\addcontentsline{toc}{subsection}{The unbounded-orbit hypothesis for meromorphic maps and branched coverings}
For meromorphic maps of infinite degree the argument after Theorem~\ref{l:record} (on a compact orbit closure the displacement attains its minimum) applies verbatim, using strict contraction on compact sets (Lemma~\ref{l:pushforward-gen} and the discussion after it). For branched coverings of the sphere the cotangent norm of $\sigma$ need not be less than one: the one-step equality case is not excluded by \cite[\S3, Lemma~2(c)]{DH}, and with enlarged markings even $\sigma^2$ can have norm one (Remark~\ref{r:poly}). So we need an iterate depending on the marking. In this subsection and in Section~\ref{sec:rational-components}, $f$ is a branched covering of degree $D\ge2$, $A^+\supseteq P_f$ is forward invariant, and $N=|A^+|=s+1$.

\emph{Exact markings.} A marking is an orientation-preserving homeomorphism $M:S^2\to\widehat\CC$ with $M(\infty)=\infty$. We always relate the markings of $x$ and $\sigma x$ by the exact identity
\begin{equation}\label{eq:exact-rat}
  M\circ f=F\circ M',
\end{equation}
with $F$ rational of degree $D$. Consequently $F^{-1}(M(u))=M'(f^{-1}(u))$ and $\deg_{M'(u')}F=\deg_{u'}f$ for all $u,u'\in S^2$, and the components of $F^{-1}(c)$, for a Jordan curve $c$ avoiding the marks, are the images under $M'$ of the components of $f^{-1}(M^{-1}(c))$, with the same degrees. Composing $m$ steps gives the representative $H^{(m)}_x:\sigma^mx\to x$ of $f^m$. Let $Q(x)$ be the integrable meromorphic quadratic differentials holomorphic off the marks of $x$; explicitly
\begin{equation}\label{eq:Qx}
  Q(x)=\Bigl\{\frac{P(z)\,\dd z^2}{\prod_{a\in A}(z-M(a))}:\deg P\le N-4\Bigr\}.
\end{equation}
If $H(z)=w$, $e=\deg_zH$ and $p$ has order $m$ at $w$, then
\begin{equation}\label{eq:order}
  \ord_z(H^*p)=e\,m+2(e-1);
\end{equation}
so unramified preimages of simple poles are simple poles, and ramified ones are regular points.

For $m\ge0$ call $P\subset A^+$ \emph{$m$-saturated} if every unramified $f^m$-preimage of $P$ lies in $A^+$, that is, every $z$ with $f^m(z)\in P$ and $\deg_zf^m=1$ lies in $A^+$.

\begin{lemma}[Saturation and contraction]\label{lem:saturation}
Suppose that the orbifold of $f$ is hyperbolic. There is $N_0=N_0(f,A^+)$ such that no $4$-element set $P\subset A^+$ is $m$-saturated for any $m\ge N_0$. Consequently $\|(\dd\sigma^{N_0}_x)^*\|<1$ at every $x\in\T$.
\end{lemma}
\begin{proof}
\emph{Monotonicity.} If $P$ is $m$-saturated and $m'\le m$, then $P$ is $m'$-saturated. Let $w$ be an unramified $f^{m'}$-preimage of $P$. If $w$ is a critical value of $f^{m-m'}$, then $w\in P_f\subset A^+$. Otherwise every $f^{m-m'}$-preimage $z$ of $w$ has $\deg_zf^m=\deg_zf^{m-m'}\deg_wf^{m'}=1$, so $z\in A^+$ and $w=f^{m-m'}(z)\in A^+$.

\emph{No $4$-set is $m$-saturated for all $m$.} Suppose $P$ is, and let $Y$ be the set of all unramified $f^m$-preimages of $P$, $m\ge0$. Then $P\subset Y\subset A^+$, and every unramified $f$-preimage of a point of $Y$ is in $Y$. Put $\varrho=\sum_{z\in f^{-1}(Y)}(\deg_zf-1)\le2D-2$. Then $\#f^{-1}(Y)=D|Y|-\varrho$, the unramified points of $f^{-1}(Y)$ lie in $Y$, and at most $\varrho$ points of $f^{-1}(Y)$ are ramified. Hence $D|Y|-\varrho\le|Y|+\varrho$, so $|Y|\le2\varrho/(D-1)\le4$. Thus $Y=P$ and every inequality is an equality: every critical point lies in $f^{-1}(P)$ and is simple, and the $4D-2\varrho=4$ unramified points of $f^{-1}(P)$ are exactly the points of $P$. Hence $f(P)\subset P$, $P\cap\Crit f=\varnothing$ and $P_f\subset P$. A forward orbit meets at most one critical point, since after a critical point it enters $P$. So all local degrees of all iterates are $1$ or $2$, $\nu_f=2$ on $P_f$ and $1$ elsewhere, and $\chi=2-|P_f|/2\ge0$: the orbifold is not hyperbolic, a contradiction.

\emph{Choice of $N_0$.} For $N=3$ the space is a point and $N_0=1$ suffices. Assume $N\ge4$. Each $4$-set $P$ is $m$-saturated exactly for $m<m(P)$, with $m(P)$ finite. Take $N_0=\max_Pm(P)$.

\emph{Cotangent norm.} The transpose of $\dd\sigma^{N_0}_x$ is $H_*$ with $H=H^{(N_0)}_x$ of degree $D^{N_0}$. Suppose $\|H_*q\|_1=\|q\|_1$ for some $q\ne0$. By Lemma~\ref{l:pushforward-gen}, $q=H^*p/D^{N_0}$ with $p=H_*q\ne0$. The divisor of $p$ has degree $-4$ and its poles are simple and at marks, so it has at least four poles. Choose any four and let $P$ consist of their labels. By \eqref{eq:order} every unramified $H$-preimage of a pole of $p$ is a pole of $q$, hence a mark, and by \eqref{eq:exact-rat} these are the images of the unramified $f^{N_0}$-preimages of $P$. So $P$ is $N_0$-saturated, which is impossible. Compactness of the unit sphere of $Q(\sigma^{N_0}x)$ gives the strict bound.
\end{proof}

\begin{remark}[The Douady--Hubbard iterate]\label{rem:DH}
For $A^+=P_f$ one may take $N_0=2$: this is \cite[Proposition~3.3(b)]{DH} (p.~271), proved with \cite[\S3, Lemma~2]{DH}, which is the count above for one step; by \cite[\S3, Lemma~2(b),(c)]{DH} no $4$-set is $2$-saturated in that case. \cite[Corollary~3.4(a)]{DH} is the pointwise strict contraction of $\sigma$. For enlarged markings $N_0$ must depend on $A^+$ (Remark~\ref{r:poly}). The polynomial count of Section~\ref{sec:necessity} (at least $D+2$ unramified preimages over three finite poles) does not extend to branched coverings: there the same count gives only $4D-2(2D-2)=4$, and flexible Latt\`es maps attain this for every iterate.
\end{remark}

For $m\ge1$ put $\nu_m(x)=\|(\dd\sigma^m_x)^*\|$, the operator norm of $(H^{(m)}_x)_*:Q(\sigma^mx)\to Q(x)$. In the next three statements we normalize every marked sphere by placing three fixed labels at $\infty,0,1$.

\begin{lemma}[Representatives depend continuously on the point]\label{lem:repcont}
Let $x_n\to x$ in $\T$ and $m\ge1$. Then the marks of $x_n$ and of $\sigma^mx_n$ converge to those of $x$ and $\sigma^mx$, and $H^{(m)}_{x_n}\to H^{(m)}_x$ uniformly on $\widehat\CC$ in the spherical metric.
\end{lemma}
\begin{proof}
Write $H=H^{(m)}_x$, with $Mf^m=HM'$. There are $K_n$-quasiconformal maps $\Phi_n$ of $\widehat\CC$, $K_n\to1$, with $[\Phi_nM]=x_n$; they fix $0,1,\infty$ because they map labels to labels. Let $\Psi_n$ be the quasiconformal map fixing $0,1,\infty$ with Beltrami coefficient $H^*\mu_{\Phi_n}$; it is $K_n$-quasiconformal. Then $R_n=\Phi_nH\Psi_n^{-1}$ is rational of degree $D^m$ and $\Phi_nMf^m=R_n\Psi_nM'$. By definition of the pullback, $\sigma^mx_n=[\Psi_nM']$ and $R_n=H^{(m)}_{x_n}$. Normalized $K_n$-quasiconformal maps with $K_n\to1$ converge uniformly to the identity, so the marks converge and $R_n\to H$ uniformly.
\end{proof}

\begin{lemma}[$L^1$ limits in $Q$]\label{lem:Qlimits}
Let $z^{(n)}=(z^{(n)}_a)_{a\in A}$ be configurations of distinct points of $\CC$ converging to a configuration $z$ of distinct points, and write $Q(z^{(n)})$, $Q(z)$ as in \eqref{eq:Qx}. (i) If $q_n\in Q(z^{(n)})$ and $\|q_n\|_1\le1$, a subsequence converges in $L^1(\CC)$ and locally uniformly off $\{z_a\}$ to some $q\in Q(z)$. (ii) Every $q\in Q(z)$ is the $L^1$ limit of some $q_n\in Q(z^{(n)})$.
\end{lemma}
\begin{proof}
Write $q=P\,\dd z^2/\Pi$ with $\Pi=\prod(z-z_a)$, and similarly with index $n$. Suppose the coefficient vectors of the $P_n$ are bounded by $K$. Take $\delta>0$ less than a third of the least distance between the $z_a$. For large $n$, on $|w-z_a|<\delta$ the other factors of $\Pi_n$ are bounded below, so $|P_n/\Pi_n|\le C_K/|w-z^{(n)}_a|$, and $\int_{|w-z_a|<\delta}\dd A/|w-z^{(n)}_a|\le\int_{|u|<2\delta}\dd A/|u|=4\pi\delta$. For $|w|\ge R$ large, $|P_n/\Pi_n|\le C_K|w|^{-3}$. On the remaining compact set the coefficients converge uniformly when the $P_n$ do. So the family is uniformly integrable and $(P,z)\mapsto P\,\dd z^2/\Pi$ is continuous into $L^1(\CC)$. (i) If the coefficient vectors were unbounded, then $P_n/\|P_n\|\to P'\ne0$ along a subsequence and $\|q_n\|_1/\|P_n\|\to\|P'\dd z^2/\Pi\|_1>0$, contradicting $\|q_n\|_1\le1$. So take $P_n\to P$ and $q=P\,\dd z^2/\Pi$. (ii) Take $q_n=P\,\dd z^2/\Pi_n$.
\end{proof}

\begin{lemma}[Continuity of pushforward]\label{lem:pushcont}
Let $H_n\to H$ uniformly on $\widehat\CC$, all rational of degree $D'$. Let finite sets $Z_n\ni\infty$ converge to a finite set $Z\ni\infty$ with $|Z_n|=|Z|$; suppose the critical values of $H_n$ lie in $Z_n$, those of $H$ lie in $Z$, and $H$ maps a finite set $Z'\ni\infty$ into $Z$. If $q_n\to q$ in $L^1$, where $q$ is meromorphic, integrable and holomorphic off $Z'$, then $(H_n)_*q_n\to H_*q$ in $L^1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{l:pushforward-gen}, $\|(H_n)_*q_n-(H_n)_*q\|_1\le\|q_n-q\|_1\to0$. Fix $\epsilon>0$ and let $W$ be $\widehat\CC$ minus the spherical $\epsilon$-disks about $Z$. For large $n$, $W$ contains no point of $Z_n\cup H_n(Z')$. Over a neighborhood of a small disk $B$ about a point of $W$, $H$ is a covering with $D'$ inverse branches $\xi_i$ whose images $U_i$ are disjoint and avoid $Z'$, in particular $\infty$. By uniform convergence and the argument principle on $\partial U_i$, for large $n$ each $U_i$ contains exactly one $H_n$-preimage of each point of $B$; these are all the preimages. So $H_n$ has inverse branches $\xi_{i,n}\to\xi_i$, with derivatives, and $(H_n)_*q=\sum_i(q\circ\xi_{i,n})(\xi_{i,n}')^2\to H_*q$ uniformly on $B$, hence on $W$. Near $c\in Z$, $\int_{B_\epsilon(c)}|(H_n)_*q|\le\int_{H_n^{-1}(B_\epsilon(c))}|q|\le\int_{H^{-1}(B_{2\epsilon}(c))}|q|$ for large $n$, which tends to zero with $\epsilon$; the same holds for $H_*q$.
\end{proof}

\begin{prop}[Continuity of the cotangent norm]\label{prop:continuity}
For every $m\ge1$ the function $\nu_m$ is continuous on $\T$.
\end{prop}
\begin{proof}
Let $x_n\to x$, $H_n=H^{(m)}_{x_n}$, $H=H^{(m)}_x$, $y_n=\sigma^mx_n$, $y=\sigma^mx$. By Lemma~\ref{lem:repcont}, $H_n\to H$ uniformly and the marks converge; Lemma~\ref{lem:pushcont} applies with $Z_n,Z$ the marks of $x_n,x$ and $Z'$ the marks of $y$. \emph{Upper bound:} along a subsequence realizing $\limsup\nu_m(x_n)$ choose unit $q_n\in Q(y_n)$ with $\|(H_n)_*q_n\|_1=\nu_m(x_n)$; by Lemma~\ref{lem:Qlimits}(i) a further subsequence converges in $L^1$ to a unit $q\in Q(y)$, and $\nu_m(x_n)\to\|H_*q\|_1\le\nu_m(x)$. \emph{Lower bound:} for a unit maximizer $q\in Q(y)$ take $q_n\to q$ as in Lemma~\ref{lem:Qlimits}(ii); then $\nu_m(x_n)\ge\|(H_n)_*q_n\|_1/\|q_n\|_1\to\nu_m(x)$.
\end{proof}

\begin{prop}[Reduction to an unbounded orbit]\label{prop:reduction}
Let $f$ be a branched covering with hyperbolic orbifold. If some orbit of $\sigma$ is bounded, then $\sigma$ has a fixed point $x_*$; it is unique and every orbit converges to it. In particular, if $\sigma$ has no fixed point, every orbit is unbounded and Theorem~\ref{l:record} applies.
\end{prop}
\begin{proof}
For a compact $K\subset\T$ put $\lambda_K=\max_K\nu_{N_0}<1$ (Lemma~\ref{lem:saturation}, Proposition~\ref{prop:continuity}). The operator norm of $\dd\sigma^{N_0}_x$ for the Teichm\"uller norm equals $\nu_{N_0}(x)$, and $d_T$ is the associated length metric \cite[\S3]{DH}. Let $B$ be a closed ball of radius $R$ and $K$ the concentric closed ball of radius $3R+1$. Points $u,v\in B$ are joined in $K$ by paths of length at most $d_T(u,v)+\epsilon$, $\epsilon\in(0,1)$, so
\begin{equation}\label{eq:contract}
  d_T(\sigma^{N_0}u,\sigma^{N_0}v)\le\lambda_K\,d_T(u,v)\qquad(u,v\in B).
\end{equation}
If the orbit $x_n=\sigma^nx_0$ lies in $B$, then $\delta_n=d_T(x_n,x_{n+1})$ satisfies $\delta_{n+N_0}\le\lambda_K\delta_n$, so the orbit is Cauchy and converges to a fixed point. If $x_*$ is a fixed point and $y\in\T$, the closed ball of radius $d_T(y,x_*)$ about $x_*$ is forward invariant, and \eqref{eq:contract} gives $d_T(\sigma^{jN_0}y,x_*)\le\lambda_K^jd_T(y,x_*)\to0$; nonexpansion handles the remaining steps. A second fixed point $y$ would satisfy $d_T(y,x_*)\le\lambda_Kd_T(y,x_*)$.
\end{proof}

\section{Flat cylinders}\label{sec:flat}
We prove two facts used in Section~\ref{sec:persistence}: at most $r=s-2$ maximal flat cylinders on the $(s+1)$-punctured sphere have modulus greater than one, and the modulus of each nonvertical cylinder tends to zero along the ray. Ray markings identify each cylinder with one fixed open subset of the initial surface, allowing its mass for a fixed measure to be followed as its modulus changes. This section concerns only a quadratic differential on the marked sphere, so it applies verbatim to meromorphic maps and branched coverings.

We work with a nonzero integrable quadratic differential $\Phi$ on $\widehat\CC$ with marked set $A^+$. Marked regular points are removed along with the other punctures. A \emph{flat cylinder} is an embedded open annulus foliated by parallel regular closed geodesics of equal length. For the flat geometry used here see Strebel \cite{Str}.

\subsection*{The flat metric at a zero and along a cylinder}
\addcontentsline{toc}{subsection}{The flat metric at a zero and along a cylinder}
For $q=z^m\dd z^2$ ($m\ge-1$), a natural coordinate is $w=2z^{(m+2)/2}/(m+2)$, giving cone angle $(m+2)\pi$. Zeros have negative curvature, regular marks have none, and simple poles have curvature $\pi$. Gauss--Bonnet requires $2\pi$ inside a disk bounded by a regular closed geodesic, so such a disk contains at least two simple poles. In particular, cylinder cores are essential.

\emph{Crossing geodesics intersect essentially.} Two regular closed geodesics that cross transversely meet in finitely many points. An empty bigon between them would be a disk of nonpositive interior curvature whose two exterior turns sum to less than $2\pi$, which Gauss--Bonnet excludes. By the bigon criterion \cite[Proposition~1.7]{FMar} their classes have positive intersection. Tangent closed geodesics coincide.

\emph{Maximal cylinders.} Two distinct regular closed geodesics in the same class are therefore disjoint, and they cobound an unmarked annulus. By Gauss--Bonnet this annulus contains no zero, so it is a flat cylinder foliated by parallel closed geodesics. Consequently the union of all regular closed geodesics in a given class is a single open flat cylinder, the \emph{maximal cylinder} of that class, and it contains every cylinder with that core \cite{Str}.

\emph{At most $r$ cylinders above modulus one.} Let $\alpha$ and $\beta$ be the core classes of two distinct maximal cylinders of moduli $M,M'>1$. By Minsky's inequality and the annulus bound,
\[
 i(\alpha,\beta)^2\le\Ext(\alpha)\Ext(\beta)\le\frac{1}{MM'}<1.
\]
Since $i(\alpha,\beta)$ is a nonnegative integer, it is zero. If the cylinders overlapped in different directions, the closed geodesics through a point of overlap would cross transversely and hence have positive intersection. If they overlapped in the same direction, they would share a closed geodesic and thus be the same maximal cylinder.

We can therefore choose one core curve from each cylinder to obtain disjoint essential curves in distinct isotopy classes. Cutting a sphere with $s+1$ punctures along $p$ such curves gives $p+1$ components. Each has at least three ends because the curves are essential and pairwise nonisotopic. Counting each puncture once and each cut twice gives $s+1+2p$ ends in total, so $3(p+1)\le s+1+2p$ and hence $p\le s-2=r$. In any fixed direction the same bound holds at every modulus, since parallel closed geodesics cannot cross.

\emph{Moduli along the ray.} Let $\Phi=q$ and let $\phi_t$ be the affine ray marking of Section~\ref{sec:records}. It maps straight closed geodesics of $q$ to straight closed geodesics of $q_t$, and its inverse does the same, so each maximal $q$-cylinder $C$ is carried onto a maximal $q_t$-cylinder. We regard $C$ as one fixed open subset of the initial surface; its area $A_C$ is constant. Its core has translational holonomy, since its tangent returns to itself; let $(h,v)$ be its translation vector in natural coordinates of $q$, up to sign. At time $t$ the circumference is the length of $(e^th,e^{-t}v)$, and the width is $A_C$ divided by the circumference, even when the image of an initially perpendicular segment becomes oblique. Therefore
\begin{equation}\label{eq:modulus}
 m_C(t)=\frac{A_C}{e^{2t}h^2+e^{-2t}v^2}.
\end{equation}
If $h=0$, that is, if $C$ is a \emph{vertical} cylinder, $m_C(t)$ grows like $e^{2t}$. If $h\ne0$, then $m_C$ is continuous and tends to zero as $t\to\infty$.

\section{Vertical cylinders and the Thurston matrix}\label{sec:closed}
In this section we show that if the measured foliation $G$ from Theorem~\ref{l:record} contains a vertical cylinder of positive width, then $f$ has a Thurston obstruction, and for transcendental entire maps a Levy cycle. The cylinder cores and their essential closed lifts at all depths form an invariant multicurve $\Lambda$; let $m$ record the initial cylinder moduli. A single closed form on a torus double cover, dual to one core $\gamma$ of width $w_\gamma$, gives
\[
  \sum_{\lambda\in\Lambda}(M_\Lambda^km)_\lambda\ \ge\ \frac{w_\gamma^2}{4C}\qquad(k\ge1),
\]
so $\rho(M_\Lambda)\ge1$ (Proposition~\ref{p:vertical-gen}). For entire maps the Matrix Lemma then gives a Levy cycle (Proposition~\ref{l:cylinder-levy}). The argument is that of \cite[Proposition~3.1]{Mer}; it replaces the four-point energy bound and the isolating choice of four marks of \cite[Propositions~4.1 and~4.2]{vS2}.

For an entire representative $F$, let $A_s,A_t$ be its finite source and target marking sets. We have $F(A_s)\subset A_t$, and $A_t$ contains every finite singular value. Thus $F:\CC\setminus F^{-1}(A_t)\to\CC\setminus A_t$ is a covering. For a Jordan curve $\beta$ avoiding $A_t$, restriction gives a covering of a circle. Each connected component maps onto $\beta$ by path lifting. A compact component has finite fibers and is therefore a finite covering circle; a noncompact component is a line \cite[\S1.3, Propositions~1.31--1.32 and Theorem~1.38]{Hat}. Since $\infty$ is marked, the bounded disk of an essential plane circle contains between $2$ and $s-1$ finite labels. This asymmetry between the bounded and unbounded sides lets us control an infinite-degree map with a finite matrix.

We use the bounded side of each simple closed plane curve. Representatives may be chosen smooth away from the marks. If $\alpha$ is a compact component of $F^{-1}(\beta)$, the Jordan--Sch\"onflies theorem gives a bounded open disk $W$ with frontier $\alpha$; see \cite[Theorems~2.12 and~3.1, pp.~122--123]{Tho}. Let $D$ be the bounded target disk and $d$ the degree of $F|_\alpha$. With $\alpha$ positively oriented, the argument principle gives
\[
 \sum_{z\in W:\ F(z)=w}\deg_z F
       =\operatorname{wind}(F\circ\alpha,w),\qquad w\notin\beta.
\]
The winding number is zero outside $\overline D$, so no point of $W$ maps there. Openness also excludes an interior point mapping to $\beta$. For $w\in D$ the winding number is either $d$ or $-d$; since the nonempty open image $F(W)$ meets $D$, the nonnegative preimage count forces the sign to be positive. Thus every point of $D$ has $d$ preimages counted with multiplicity. The inverse image in $W$ of a compact subset of $D$ is closed in the compact set $\overline W$ and misses its boundary. Hence $F:W\to D$ is proper of degree $d$. Distinct compact components over the same curve bound disjoint disks, since nesting would put a point over $\beta$ inside a disk whose image lies in $D$. Every source mark in $W$ consequently maps to a target mark in $D$. The same conclusions hold for topological representatives by marked equivalence. Only the map on the selected disk has finite degree; the entire map may be transcendental.

Choose one-step representatives $F_j:X_j\to X_{j-1}$, where $X_j$ is the marked plane representing $\sigma^jo$. Starting with $m_0$, choose the source marking $m_j$ in the pullback construction so that $m_{j-1}\circ f=F_j\circ m_j$ exactly (\mpr, Proposition~2.21). Target isotopies lift over $\CC\setminus A=\widehat\CC\setminus A^+$ in reference coordinates \cite[Proposition~1.30]{Hat}. These identities identify compact components and their degrees at every depth. More explicitly, put $H_j=F_1\circ\cdots\circ F_j$. If $b$ is a compact component of $H_{j+1}^{-1}(c)$ for a target curve $c$ avoiding the marks, then $F_{j+1}(b)$ lies in one component $K$ of $H_j^{-1}(c)$. It is relatively open in $K$ by covering charts and closed by compactness. Hence it equals $K$, which is itself a compact covering circle. The restricted covering degrees multiply. The $i$ factors adjacent to the source of a $j$-step lift are $F_{j-i+1}\circ\cdots\circ F_j$. Through the markings this composition of successive entire representatives corresponds to the topological iterate $f^i$ on the reference plane.

\subsection*{Closed lifts}\label{sec:closed-merrat}
\addcontentsline{toc}{subsection}{Closed lifts}
For meromorphic maps and branched coverings there is no bounded side, and a closed lift need not bound a proper disk. The following lemmas hold for all three classes of maps. Here $F$ is a one-step representative, or a composition of $k$ of them, between marked spheres; for meromorphic maps it is defined off a closed countable set $Z_F$ containing the source point $\infty$, and it has no continuous extension to any point of $Z_F$. Indeed, near such a point an earlier partial composition is open onto a neighborhood of $\infty$, where the next factor has an essential singularity, so this next factor takes all but at most two sphere values there by Picard's theorem. Any remaining composition covers the complement of its target marks on its regular domain. Deleting at most two inputs from that domain leaves its image dense, by continuity and openness. Thus the image of the defined part of every punctured neighborhood is dense in the sphere.

\begin{lemma}[Lifts of inessential curves, {\cite[\S3]{Mer}}]\label{lem:inessential}
Let $\beta$ be a Jordan curve in the target avoiding the marks and bounding a disk $\Delta$ with at most one mark. Then every closed component $\alpha$ of $F^{-1}(\beta)$ bounds a disk $W$ with at most one mark, on the side that $F$ maps into $\Delta$, and $F:W\to\Delta$ is proper. In particular every closed lift of an inessential curve is inessential, and all intermediate images of an essential closed lift are essential.
\end{lemma}
\begin{proof}
Let $p\in\Delta$ be the mark, or any point of $\Delta$ if there is none, and put $\Delta^*=\Delta\setminus\{p\}$. Over $\Delta^*$ there are no singular values. Near $\alpha$, $F$ is a local homeomorphism, so exactly one side of $\alpha$ maps into $\Delta$; let $V$ be the component of $F^{-1}(\Delta^*)$ adjacent to $\alpha$ on that side. It is a connected covering of $\Delta^*$, and the loop $\alpha$ maps to the generator of $\pi_1(\Delta^*)$ with finite degree $e$, so $V\to\Delta^*$ is the finite covering $z\mapsto z^e$ of a punctured disk. The inclusion of $V$ into the source sphere is univalent and extends across the puncture to a point $x$, and $F|_V$ extends continuously with value $p$ there. Hence $x\notin Z_F$, so $x$ lies in the domain of $F$, and $W=V\cup\{x\}$ is a disk on which $F$ is proper of degree $e$. (For entire $F$ and $p=\infty$ this is impossible, since $F(x)$ would be $\infty$; so a curve bounding a disk whose only mark is $\infty$ has no closed lift under an entire map, and the lemma holds vacuously.) A mark in $V$ would map to a mark in $\Delta^*$, and there is none. So $W$ contains at most the mark $x$. The last assertion follows by applying the first to successive factors.
\end{proof}

\begin{lemma}[Finitely many essential lifts, {\cite[\S3]{Mer}}]\label{lem:finitelifts}
At a fixed depth $k$, a smooth Jordan curve $\beta$ avoiding the target marks has only finitely many essential closed lifts under the $k$-step representative $F$.
\end{lemma}
\begin{proof}
For branched coverings $F^{-1}(\beta)$ has finitely many components. In general, choose a finite graph with smooth edges in the source whose complementary components are disks with at most one mark each, and rotate it slightly so that it avoids the closed countable set where $F$ is undefined: for each point the rotations carrying a fixed smooth edge through it have Haar measure zero, so almost every small rotation works. Every essential curve meets the graph. The graph meets $F^{-1}(\beta)$ in a compact set, which is covered by finitely many charts of local inverses in each of which $F^{-1}(\beta)$ is a single arc. So only finitely many components of $F^{-1}(\beta)$ meet the graph.
\end{proof}

Consequently the Thurston matrix of a multicurve has finite entries for all three classes of maps. Pullback of a class means pullback of a representative followed by isotopy relative to the source marks; by homotopy lifting the resulting closed classes and degrees do not depend on the representative.

\begin{lemma}[Matrices of iterates]\label{lem:iterate}
Let $\Lambda$ be an $f$-stable multicurve with matrix $M$. For $m\ge1$ and $\delta,\lambda\in\Lambda$, $(M^m)_{\delta\lambda}=\sum_\alpha1/\deg(f^m:\alpha\to\lambda)$, the sum over the closed components $\alpha$ of $f^{-m}(\lambda)$ isotopic to $\delta$.
\end{lemma}
\begin{proof}
A closed component $\alpha$ of $f^{-(m+1)}(\lambda)$ is a closed component of $f^{-1}(\beta)$ for the closed component $\beta=f(\alpha)$ of $f^{-m}(\lambda)$, and degrees multiply. If $\alpha$ is essential, so is $\beta$ by Lemma~\ref{lem:inessential}, and by induction and stability $\beta$ is isotopic to some $\kappa\in\Lambda$. By isotopy lifting the closed components of $f^{-1}(\beta)$ correspond to those of $f^{-1}$ of a representative of $\kappa$, with the same classes and degrees. Summing over $\kappa$ and over the components $\beta$ in the class $\kappa$ gives $\sum_\kappa M_{\delta\kappa}(M^m)_{\kappa\lambda}$.
\end{proof}

\begin{lemma}[Levy cycles give obstructions]\label{lem:levy-obstruction}
For all three classes of maps, a Levy cycle generates a Thurston obstruction.
\end{lemma}
\begin{proof}
For a multicurve $\Gamma$ let $P(\Gamma)$ be the set of classes of essential closed lifts of disjoint representatives of $\Gamma$; it is a multicurve (Lemma~\ref{lem:finitelifts}), monotone in $\Gamma$. For a Levy cycle $L$, $L\subset P(L)$, so $\Gamma^0=L$, $\Gamma^{i+1}=P(\Gamma^i)$ is increasing. It stabilizes, since multicurves have at most $r$ classes, at an $f$-stable $\Gamma^*\supseteq L$. Its matrix has $M_{\gamma_i\gamma_{i+1}}\ge1$ along the cycle (lift of $\gamma_{i+1}$ in class $\gamma_i$), so $(M^p)_{\gamma\gamma}\ge1$ for $\gamma\in L$ and $\rho(M)\ge1$, since the Perron root of a nonnegative matrix dominates that of each principal submatrix.
\end{proof}

\begin{lemma}[Chains of lifts]\label{lem:chain}
Let $\alpha_0,\alpha_1,\dots,\alpha_K$ be essential classes with pairwise zero intersection, such that each $\alpha_{j+1}$ is the class of a closed component of degree $d_{j+1}$ of the preimage under $f$ of a representative of $\alpha_j$. If $d_{a+1}=\dots=d_{a+r}=1$ for some $a$ with $a+r\le K$, then $f$ has a Levy cycle. In particular, if $f$ has no Levy cycle and $K\ge rb$, then $d_1\cdots d_K\ge2^b$.
\end{lemma}
\begin{proof}
Classes with pairwise zero intersection have simultaneously disjoint representatives \cite[Proposition~1.3, Corollary~1.9]{FMar}, so at most $r$ of them are distinct. Hence two of the $r+1$ classes $\alpha_a,\dots,\alpha_{a+r}$ coincide. Choose $a\le i<i'\le a+r$ with $\alpha_i=\alpha_{i'}$ and $i'-i$ minimal. Then $\alpha_i,\dots,\alpha_{i'-1}$ are distinct, have disjoint representatives, and each $\alpha_{j+1}$ is a degree-one lift of $\alpha_j$; read in reverse order they form a Levy cycle. For the last assertion divide the steps $1,\dots,rb$ into $b$ consecutive blocks of $r$: each block contains a degree at least two.
\end{proof}

\subsection*{Reading a Thurston matrix}
\addcontentsline{toc}{subsection}{Reading a Thurston matrix}
A \emph{multicurve} is a finite set of pairwise disjoint, nonisotopic essential curve classes. A degree-$d$ closed lift of an annulus of modulus $m_\beta$ contributes $m_\beta/d$ to its source class $\alpha$. The entry $M_{\alpha\beta}$ sums these reciprocal degrees: columns correspond to target classes, rows to source classes. Products of degrees along lifted chains explain matrix powers. For $z^2-1$ in the introduction, the matrix is $[1/2]$, so its $k$th power is $[2^{-k}]$. In general, the spectral radius $\rho(M)$ is the largest modulus of an eigenvalue; $\rho(M)<1$ implies $M^k\to0$.

The plane hypothesis in the Matrix Lemma is essential. Shishikura and Tan Lei give a Thurston map of the sphere with a Thurston obstruction and no Levy cycle \cite{ShiTan}. For the Levy criterion for topological polynomials, see Hubbard \cite[\S10.3]{Hub} and the marked formulation obtained from \cite[\S1.3 and Proposition~B.1]{BMW}.

\begin{matrixlemma}[Matrix lemma]\label{l:matrix}
Let $(f,A)$ be a marked entire Thurston map of the plane and let $\Lambda$ be a finite multicurve relative to $A^+=A\cup\{\infty\}$. Form the matrix $M=(M_{\alpha\beta})_{\alpha,\beta\in\Lambda}$ with entries
\[
  M_{\alpha\beta}=\sum_{\delta}\frac{1}{\deg(f:\delta\to\beta)},
\]
where $\delta$ ranges over the closed components of the preimage of a representative of $\beta$ that are isotopic to $\alpha$ relative to $A^+$. If $f$ has no Levy cycle relative to $A^+$, then $\rho(M)<1$.
\end{matrixlemma}
\begin{proof}
For a fixed target representative the compact preimage disks are disjoint, and each essential one contains at least two finite marks, so a class has at most $\lfloor s/2\rfloor$ essential compact lifts; there may be infinitely many inessential ones. In particular the entries are finite sums. Expanding the matrix product and lifting isotopies as in the proof of Lemma~\ref{lem:iterate}, which needs no stability for chains through $\Lambda$, the $\beta$-column of $M^n$ is the sum of $1/\deg$ over the compact components of the preimage of $\beta$ under $f^n$ whose successive images lie in classes of $\Lambda$; distinct chains give distinct components, since a component determines its images. These components are essential compact lifts of $\beta$ under $f^n$, so there are at most $\lfloor s/2\rfloor$ of them. The classes along such a chain lie in the multicurve $\Lambda$ and so have pairwise zero intersection. If $f$ has no Levy cycle, Lemma~\ref{lem:chain} shows that every $r$ consecutive steps of the chain include a degree at least two, so the chain has degree at least $2^{\lfloor n/r\rfloor}$. Hence every column sum of $M^n$ is at most $\lfloor s/2\rfloor\,2^{-\lfloor n/r\rfloor}$, so $M^n\to0$ and $\rho(M)<1$.
\end{proof}

\subsection{The torus double cover}\label{sec:fourlimit}
A cylinder core $\gamma$ separating four retained marks into two pairs lifts to the double cover branched over these marks as an essential curve on a torus. Closed one-forms on this torus with a prescribed period detect the core, and the stretch of the Teichm\"uller ray acts on them by a simple energy identity (Lemma~\ref{l:transport-forms}).

\subsection*{Four marked points and the torus}\label{bg:four}
\addcontentsline{toc}{subsection}{Four marked points and the torus}
Join four distinct sphere marks in two pairs by disjoint arcs. Cut two copies along these arcs and glue opposite banks across the copies. The result is the double cover branched at the four marks: a loop about an endpoint changes sheets, and the local projection is $z\mapsto z^2$. Riemann--Hurwitz gives Euler characteristic $2\cdot2-4=0$, hence a torus. Conversely, the quotient of $\CC/(\mathbb Z+\tau\mathbb Z)$ by $z\mapsto-z$ is a sphere with the four half-lattice points as branch points. Each essential curve downstairs has two degree-one lifts whose common unoriented primitive slope specifies its class \cite[\S4]{CFPP}.

Fix a depth $k$, its representative $h$ of $f^k$ at $g(0)$ (entire, meromorphic or rational), and four source marks $B$. Let $X_{t,B}$ be the sphere representing $\sigma^k g(t)$ with only $B$ retained, and let $\mathcal E_t$ be its double cover branched over $B$. An essential class downstairs determines the common unoriented slope $[a]$ of its two primitive torus lifts.

\emph{Surfaces and coordinates.} The differential $q$ lives on the time-zero \emph{target}; its deformation $q_t$ defines the vertical cylinders along the target ray $g(t)$. The torus $\mathcal E_t$ instead covers the four-marked \emph{source} $X_{t,B}$. It is a topological branched double cover equipped with the lifted conformal structure, not the canonical double cover on which $q$ becomes a square. There are two coordinate systems in the proof:
\begin{itemize}
\item $(x,y)$ are regular natural coordinates of $(h\circ\pi)^*q$ on $\mathcal E_0$, and similarly at time $t$. They define the projections $P_x,P_y$ and the stretch $(x,y)\mapsto(e^t x,e^{-t}y)$.
\item $(u,v)\bmod\mathbb Z^2$ are real marked lattice coordinates, with the $u$-circle representing $a$. They are used to define periods and Fourier series, without a conformality requirement.
\end{itemize}
Here $\pi$ denotes the projection to the source sphere. The composition $h\circ\pi$ is used away from the points where it is undefined; no extension of a transcendental $h$ across them is assumed.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=0.92,
  branch mark/.style={inner sep=0pt,outer sep=0pt,line width=0.8pt},
  p1 mark/.style={branch mark,circle,minimum size=6pt,draw=pine,fill=white},
  p2 mark/.style={branch mark,rectangle,minimum size=5.4pt,draw=rust,fill=rust},
  p3 mark/.style={branch mark,regular polygon,regular polygon sides=3,minimum size=8.5pt,draw=plum,fill=white},
  infinity mark/.style={branch mark,star,star points=5,star point ratio=2.1,minimum size=9pt,draw=ink,fill=ink}]
\begin{scope}
\draw[thick,ink] (0,0) rectangle (4,3);
\fill[mist] (0,0.42) rectangle (4,1.08);
\fill[mist] (0,1.92) rectangle (4,2.58);
\draw[pine,thick] (0,0.75)--(4,0.75); \draw[pine,thick] (0,2.25)--(4,2.25);
\foreach \y in {0.2,1.3,2.8}{\draw[rust!70,densely dotted] plot[smooth] coordinates {(0,\y) (1,\y+0.12) (2,\y-0.1) (3,\y+0.08) (4,\y)};}
\foreach \p in {(0,1.5),(4,1.5)}{\node[p1 mark] at \p {};}
\node[p2 mark] at (2,1.5) {};
\foreach \p in {(2,0),(2,3)}{\node[p3 mark] at \p {};}
\foreach \p in {(0,0),(4,0),(0,3),(4,3)}{\node[infinity mark] at \p {};}
\node[font=\scriptsize,pine,right] at (4.05,0.75) {copy 1};
\node[font=\scriptsize,pine,right] at (4.05,2.25) {copy 2};
\draw[-{Stealth},thick] (0.2,-0.35)--(3.8,-0.35) node[midway,below,font=\scriptsize]{$a$ (period one)};
\node[font=\small] at (2,3.45) {$\mathcal E_t=\mathbb C/(\mathbb Z+\tau\mathbb Z)$};
\end{scope}
\draw[-{Stealth},thick] (5.25,1.5)--(6.45,1.5) node[midway,above,font=\scriptsize]{$\pi$} node[midway,below,font=\scriptsize]{$2{:}1$};
\begin{scope}[shift={(6.9,0.4)}]
\draw[thick,ink] (0,0) rectangle (2.6,2.2);
\fill[mist] (0,0.75) rectangle (2.6,1.45);
\draw[pine,thick] (0,1.1)--(2.6,1.1);
\node[p1 mark,label={[font=\scriptsize]left:$p_1$}] at (0,0) {};
\node[p2 mark,label={[font=\scriptsize]right:$p_2$}] at (2.6,0) {};
\node[infinity mark,label={[font=\scriptsize]above left:$\infty$}] at (0,2.2) {};
\node[p3 mark,label={[font=\scriptsize]above right:$p_3$}] at (2.6,2.2) {};
\node[font=\scriptsize,align=center] at (1.3,-0.55) {source sphere with only $B$ kept};
\node[font=\scriptsize,pine,align=center] at (1.3,1.75) {closed lift of a cylinder};
\end{scope}
\end{tikzpicture}
\caption{The torus double cover branched at the four retained marks; only the front face of the pillowcase is shown. Opposite sides of the rectangle are identified, so its four stars represent one point over $\infty$; the figure shows the case $\infty\in B$. The upper-left and lower-right quarters map to the front face, the other two to the back; each interior point of a face has two preimages exchanged by $z\mapsto-z$. The shaded annuli are the two torus lifts of a closed lift of a cylinder, giving the factor $2$ in Proposition~\ref{p:vertical-gen}. Their vertical direction refers to the pulled-back differential. The dotted leaves represent infinite-degree lifts approaching the point over $\infty$. Step~4 of the proof of Proposition~\ref{p:vertical-gen} shows that the limiting form $\theta$ vanishes almost everywhere there.}
\label{fig:torus}
\end{figure}

\begin{analyticprep}[Closed forms and periods on a torus]\label{l:analyticprep}
On a compact marked conformal torus, every distributionally closed real $L^2$ one-form has the representation
\[
        \eta=c_1\,\dd u+c_2\,\dd v+\dd F,
        \qquad F\in W^{1,2}(\RR^2/\mathbb Z^2).
\]
The constants $c_1,c_2$ are its marked periods. They are continuous linear functionals of $\eta$, and there are smooth closed forms with exactly these periods converging to $\eta$ in $L^2$. Marking-preserving quasiconformal homeomorphisms identify these spaces of closed forms and preserve the periods.
\end{analyticprep}
\begin{proof}
A period of a smooth closed form is its integral around a marked loop. For an $L^2$ form, changing the coefficients on that loop leaves the form unchanged in $L^2$, since the loop has area zero. To define the period, use marked linear coordinates $(u,v)\bmod\mathbb Z^2$ on the uniformizing flat torus, with the $u$-circle representing $a$. Write $\eta=\eta_u\,\dd u+\eta_v\,\dd v$. For a smooth closed form, the horizontal circles at different heights are homologous, so $\int_0^1\eta_u(u,v)\,\dd u$ has the same value for every $v$. Averaging over $0\le v\le1$ shows that the period on $a$ equals the mean $c_1$ of $\eta_u$ on the unit square. Likewise the period on the $v$-circle equals the mean $c_2$ of $\eta_v$. Both means are defined for $L^2$ coefficients and depend continuously on them by Cauchy--Schwarz.

To see that these means account for both periods at this regularity, we construct a periodic potential for the remainder $\eta-c_1\dd u-c_2\dd v$. Closedness in the sense of distributions means $\partial_u\eta_v=\partial_v\eta_u$. On a Fourier mode $e^{2\pi i(m_1u+m_2v)}$, differentiation in $u$ or $v$ multiplies the coefficient by $2\pi i m_1$ or $2\pi i m_2$, respectively. Thus $m_1\widehat{\eta}_v(m)=m_2\widehat{\eta}_u(m)$. For each $m\ne0$ the coefficient vector is parallel to $m$, so it is the gradient coefficient $2\pi i m\,\widehat F(m)$ of a scalar function. Explicitly, take
\[
 \widehat F(m)=\frac{m_1\widehat{\eta}_u(m)+m_2\widehat{\eta}_v(m)}
                       {2\pi i\,|m|^2}\quad(m\ne0),\qquad \widehat F(0)=0 .
\]
By Parseval, the two $L^2$ coefficients of $\eta$ have square-summable Fourier coefficients. Hence $\sum_{m\ne0}|m|^2|\widehat F(m)|^2<\infty$. This gives a mean-zero periodic function $F\in W^{1,2}$, meaning that $F$ and its first weak derivatives are square-integrable. Matching Fourier coefficients gives $\eta=c_1\dd u+c_2\dd v+\dd F$.

Now let $F_N$ be the finite Fourier sum of $F$ over $|m|\le N$. The smooth closed forms $\eta_N=c_1\dd u+c_2\dd v+\dd F_N$ converge to $\eta$ in $L^2$. Each $\dd F_N$ integrates to zero around every closed loop because $F_N$ is single-valued on the torus. Every $\eta_N$ has exactly the same two periods $c_1,c_2$. Convergence of their energies therefore extends any lower bound proved for smooth closed forms with these periods to $\eta$.

A marking-preserving quasiconformal homeomorphism $\Psi$ between compact tori also preserves these periods and identifies their closed $L^2$ forms. For a $K$-quasiconformal map one has
\[
             \int|\Psi^*\eta|^2\le K\int|\eta|^2,
\]
and composition with $\Psi$ preserves $W^{1,2}$ and obeys the weak chain rule \cite[Theorem~2.7 and its proof, $p=n=2$]{OP}. These local critical-exponent estimates apply in finitely many charts on the compact tori. For a smooth periodic potential the differential pulls back to that of its composition. For the constant coordinate forms, a lift of $\Psi$ to the plane is the identity in marked lattice coordinates plus a periodic $W^{1,2}$ map, so pullback changes these forms only by exact terms. The period-preserving approximation above, applied in both directions, proves the claim for all closed $L^2$ forms.
\end{proof}

\begin{lemma}[Closed forms along the ray]\label{l:transport-forms}
Write $\mathcal E=\mathcal E_0$ and $\pi:\mathcal E\to\widehat\CC$ for its projection to the source sphere. There is a closed countable set $Z\subset\mathcal E$ of area zero, containing the ramification points of $\pi$, the points where $h\circ\pi$ is undefined and the inverse images of the target marks and of the zeros of $q$, such that $h\circ\pi$ is a covering from $\mathcal E\setminus Z$ onto the target minus its marks and the zeros of $q$, and $(h\circ\pi)^*q$ has regular coordinates $x+iy$ on $\mathcal E\setminus Z$ with transitions $\pm\mathrm{id}+c$. The source marking $\psi_t$ lifts to a quasiconformal map $\Phi:\mathcal E\to\mathcal E_t$ of the form $\Phi(x,y)=(\varepsilon e^tx+c_0,\varepsilon e^{-t}y+d_0)$, $\varepsilon\in\{1,-1\}$, in corresponding regular coordinates. Pullback by $\Phi$ identifies the closed $L^2$ forms on $\mathcal E_t$ and $\mathcal E$ and preserves their marked periods, and for $\eta=\Phi^*\zeta$,
\[
 \|\zeta\|_{L^2(\mathcal E_t)}^2=e^{-2t}\|P_x\eta\|_2^2+e^{2t}\|P_y\eta\|_2^2,
\]
where $P_x\eta=\eta_x\,\dd x$ and $P_y\eta=\eta_y\,\dd y$ for $\eta=\eta_x\,\dd x+\eta_y\,\dd y$.
\end{lemma}
\begin{proof}
Let $Z$ consist of the four ramification points of $\pi$, the points where $h\circ\pi$ is undefined, and the inverse images under $h\circ\pi$ of the target marks (including $\infty$) and of the zeros of $q$. For transcendental $h$ the points where $h\circ\pi$ is undefined are the points over the source point $\infty$ (entire $h$) or a closed countable set containing them (meromorphic $h$), and the inverse images accumulate only there; for rational $h$ all these sets are finite. Thus $Z$ is closed, countable and of area zero. Since the branch labels $B$ satisfy $h(B\setminus Z_h)\subset A_t^+$, removing the ramification points deletes no sheet over a regular target value. Since $\pi$ is a two-sheeted covering off its ramification points and $h$ is a covering over the target minus its marks, $h\circ\pi$ is a covering from $\mathcal E\setminus Z$ onto the target minus its marks and the zeros of $q$. On $\mathcal{E}\setminus Z$ the pullback of $q$ has regular coordinates $x+iy$ with linear transitions $\pm I$. Let $P_x$ and $P_y$ project the one-form $\eta$ onto its horizontal and vertical components, respectively. If $\eta=\eta_x\,\dd x+\eta_y\,\dd y$, then $P_x\eta=\eta_x\,\dd x$ and $P_y\eta=\eta_y\,\dd y$. The Hilbert space consists of real $L^2$ one-forms that are distributionally closed on the whole compact torus $\mathcal E$. We use $\mathcal E\setminus Z$ for regular flat coordinates and integration, since $Z$ has area zero.

To compare energies, let $g_{\mathrm{sm}}$ be a smooth conformal metric on $\mathcal E$. On a regular chart the pulled-back flat metric is $\rho^2g_{\mathrm{sm}}$, and
\[
       |\eta|_{\rho^2g_{\mathrm{sm}}}^2\,\dd A_{\rho^2g_{\mathrm{sm}}}
           =|\eta|_{g_{\mathrm{sm}}}^2\,\dd A_{g_{\mathrm{sm}}}.
\]
Thus the Dirichlet norm is the ordinary $L^2$ norm of a one-form on a compact conformal torus, even if the pulled-back flat metric has infinite area near the point over infinity. The analytic preparation defines its periods and supplies smooth approximation without any assumption on that flat area.

Let $\phi_t$ be the affine marking on the target ray and solve on the source for a quasiconformal map $\psi_t$ with the complex structure pulled back by $h$ from $\phi_t$. Then $h_t=\phi_t h\psi_t^{-1}$ is again entire, meromorphic or rational. The source marking $\psi_t$ takes the four branch labels to their time-$t$ positions. It lifts to a quasiconformal map $\Phi:\mathcal{E}\to \mathcal{E}_t$: on the punctured spheres it preserves the double cover defined by odd monodromy at each branch label, and the lift extends across the four points. In corresponding regular natural coordinates $(x,y)$ and $(x_t,y_t)$, either lift has the form
\[
 \Phi(x,y)=(\varepsilon e^t x+c_0,\varepsilon e^{-t}y+d_0),
                    \qquad \varepsilon\in\{1,-1\}.
\]
This follows by taking coordinates through $h\circ\pi$ and its time-$t$ counterpart. The same sign occurs in both components because the regular chart transitions have derivative $\pm I$. Its Jacobian in these flat coordinates is one, so $\Phi$ preserves the pulled-back flat area, even if that area is infinite.

Choose the lift $\Phi$ continuously from the identity along the marking path. This transports the chosen homology basis; the other lift differs by the deck involution, which acts as $-I$ on first homology. By Lemma~\ref{l:analyticprep}, pullback by $\Phi$ identifies closed $L^2$ forms on the whole compact tori and preserves their marked periods. For $\zeta=\zeta_1\,\dd x_t+\zeta_2\,\dd y_t$ on $\mathcal E_t$, write $\eta=\Phi^*\zeta$. Then
\[
 \eta=\varepsilon e^t(\zeta_1\circ\Phi)\,\dd x
       +\varepsilon e^{-t}(\zeta_2\circ\Phi)\,\dd y,
 \qquad
 E_{\mathcal E_t}(\zeta)
       =e^{-2t}\|P_x\eta\|_2^2+e^{2t}\|P_y\eta\|_2^2.
\]
The energy identity follows by squaring these coefficients and changing variables with Jacobian one; conformal invariance permits the chartwise computation of the Dirichlet energy. Thus it is the energy on $\mathcal E_t$ expressed through the pulled-back form on the fixed torus.
\end{proof}

\begin{lemma}[Horizontal closed forms]\label{l:horizontal}
Let $\theta$ be a closed $L^2$ form on $\mathcal E$ with integral periods and $P_y\theta=0$. Then $\theta$ has a circle-valued potential $U$ with a continuous version on $\mathcal E\setminus Z$ that is constant on every regular vertical leaf, and locally $\theta=\kappa'(x)\,\dd x$ with $\kappa$ absolutely continuous.
\end{lemma}
\begin{proof}
By Lemma~\ref{l:analyticprep}, $\theta=c_1\,\dd u+c_2\,\dd v+\dd F$ with $c_1,c_2\in\mathbb Z$ and $F$ real, periodic and in $W^{1,2}$, so $U=(c_1u+c_2v+F)\bmod1$ is a globally defined circle-valued Sobolev potential.
In a regular rectangle, a real local lift $\widetilde U$ of $U$ satisfies $\dd\widetilde U=\theta=c\,\dd x$, with $c\in L^2$, and hence $\partial_y\widetilde U=0$ in distributions. Sobolev slicing makes almost every vertical restriction absolutely continuous with zero derivative, so $\widetilde U(x,y)=f_I(x)$ almost everywhere. On a relatively compact subrectangle $I\times J$, one can take
\[
 f_I(x)=\frac1{|J|}\int_J\widetilde U(x,y)\,\dd y,
 \qquad
 f_I'(x)=\frac1{|J|}\int_J\partial_x\widetilde U(x,y)\,\dd y
\]
in the weak sense. Fubini and Cauchy--Schwarz give $f_I\in W^{1,2}(I)$. It has a representative absolutely continuous on every compact subinterval, with $c(x,y)=f_I'(x)$ almost everywhere \cite[Theorem~2.36 and Remark~2.37(2), pp.~55--56]{Kin}; see also \cite[Theorem~2.1.4]{Zie}. The resulting continuous circle-valued representatives agree almost everywhere on overlaps and therefore everywhere. They give a continuous version of $U$ on $\mathcal E\setminus Z$ that is constant on every regular vertical leaf.  This is the assertion, with $\kappa=f_I$.
\end{proof}

\subsection{Excluding a cylinder of \texorpdfstring{$G$}{G}}\label{sec:excluding}
We first collect the cylinder cores and their lifts into one invariant multicurve. The main proposition then tests one core against a single closed form on the torus double cover; it counts every parallel lift of every core and needs no choice of four marks that isolates a class.

\begin{lemma}[Cylinder cores and their lifts]\label{l:Lambda}
Assume $s\ge3$. Let $G$ be a measured foliation with $\Ext_oG=1$ satisfying \eqref{eq:displacement}, and let $q$ be its Hubbard--Masur differential at $o$. Suppose that $q$ has positive-width vertical cylinders, and let $\Gamma$ be the set of their core classes. For $\gamma\in\Gamma$ of transverse width $w_\gamma$,
\begin{equation}\label{eq:cgamma}
             1/\Ext_{\sigma^k g(t)}\gamma\ \ge\
             c_\gamma e^{2t},\qquad c_\gamma=w_\gamma^2/C>0
                    \quad(t\ge0,\ k\ge0).
\end{equation}
The classes of $\Gamma$ together with the essential closed lifts of its members at all depths form an $f$-stable multicurve $\Lambda$ with at most $r$ classes.
\end{lemma}
\begin{proof}
Let $\Gamma$ be the nonempty set of core classes of the positive-width vertical cylinders of $q$. Fix $\gamma\in\Gamma$ and let $w_\gamma>0$ be the transverse width of its cylinder at time zero. The weighted curve $w_\gamma\gamma$ is a component of $G$, so $w_\gamma\,i(\gamma,U)\le i(G,U)$ for every test foliation $U$. On any marked structure $X$, divide by $\sqrt{\Ext_X U}$ and take the supremum over $U\ne0$. Squaring the duality formula \eqref{eq:duality} gives $w_\gamma^2\Ext_X\gamma\le\Ext_XG$.
Since $q$ has area one, $\Ext_{g(t)}G=e^{-2t}$. The assumed bound \eqref{eq:displacement}, supplied in the application by Theorem~\ref{l:record}, gives $\Ext_{\sigma^k g(t)}G\le C e^{-2t}$ with one $C$ for all $t$ and $k$, as in \eqref{eq:ray}. Taking $X=\sigma^k g(t)$ and inverting the bound on $\Ext_X\gamma$ gives \eqref{eq:cgamma}.
Fix a depth $k$ and an essential closed lift $\alpha$ of a core $\beta\in\Gamma$ of initial modulus $m_\beta$. The lifted annulus on $\sigma^k g(t)$ has modulus $e^{2t}m_\beta/d$ for its fixed degree $d$. Hence the extremal lengths of both $\alpha$ and each $\gamma\in\Gamma$ decay to zero as $t\to\infty$ with $k$ fixed, on that same marked surface. Minsky gives $i(\alpha,\gamma)=0$. To compare lifts at depths $i\le j$, follow both forward by $f^i$. The first reaches its original cylinder core and the second reaches an essential lift of depth $j-i$ by Lemma~\ref{lem:inessential}. We have just shown that this core and this lift can be drawn disjointly, using parallel copies if their classes coincide. Pulling the two representatives back together by $f^i$ gives disjoint inverse images, and isotopy lifting ensures that their components include representatives of the two prescribed classes.

Thus all the distinct essential lifted classes, together with $\Gamma$, are pairwise compatible. Pairwise compatibility implies simultaneous disjointness: for a complete hyperbolic metric on $\widehat\CC\setminus A^+$, geodesic representatives of distinct classes with zero intersection are disjoint \cite[Prop.~1.3 and Cor.~1.9]{FMar}. Taking the union over all depths therefore gives a single multicurve $\Lambda$ with at most $r=s-2$ distinct classes, since any $s-1$ of them would already exceed the bound for disjoint essential curves on the $(s+1)$-punctured sphere (Section~\ref{sec:flat}). This multicurve is invariant because every essential one-step lift of a class occurring at depth $k$ occurs at depth $k+1$, with the original cores at depth zero. Its matrix $M_\Lambda$ is the Thurston matrix.
\end{proof}

\begin{prop}\label{p:vertical-gen}
Let $(f,A)$ be a marked entire or meromorphic Thurston map of infinite degree and stable parabolic type, or a branched covering of the sphere with forward-invariant marking $A^+\supseteq P_f$, with $s\ge3$. Let $G$ satisfy \eqref{eq:displacement} with $\Ext_oG=1$, and suppose that its Hubbard--Masur differential $q$ at $o$ has a positive-width vertical cylinder. Let $\Lambda$ be the cylinder cores together with their essential closed lifts at all depths, and $m\in\RR^\Lambda$ the vector of initial moduli, extended by zero. Then $\Lambda$ is an $f$-stable multicurve, and for each core $\gamma$ of width $w_\gamma$
\[
  \sum_{\lambda\in\Lambda}(M_\Lambda^km)_\lambda\ \ge\ \frac{w_\gamma^2}{4C}\qquad(k\ge1).
\]
In particular $\rho(M_\Lambda)\ge1$, so $\Lambda$ is a Thurston obstruction.
\end{prop}
\begin{proof}
\textbf{1. The multicurve.} By Lemma~\ref{l:Lambda}, $\Lambda$ is an $f$-stable multicurve with at most $r$ classes, and Lemma~\ref{lem:finitelifts} makes its matrix finite.

\textbf{2. A test form at time $t$.} Fix $\gamma$ and $k\ge1$, and choose four marks $B$, two on each side of $\gamma$. Let $\mathcal E_t\to X_{t,B}$ be the double cover of the time-$t$ source branched over $B$, as in Section~\ref{sec:fourlimit}. Since $\gamma$ separates $B$ into two pairs, it has two degree-one lifts to $\mathcal E_t$ with a common primitive class $\pm a$; fix $a$ through the markings. By \eqref{eq:cgamma} and the annulus formula there is an annulus of class $\gamma$ on $\sigma^kg(t)$, relatively compact with analytic boundary, of modulus $m_t\ge e^{2t}w_\gamma^2/(2C)$; trimming the ends of a nearly extremal annulus keeps half its modulus. Take one of its two lifts to $\mathcal E_t$, written as $0<s<m_t$, $y\bmod1$. The circle-valued function equal to $s/m_t\bmod1$ on this lift and to $0$ elsewhere is continuous. Its differential $\theta^{(t)}$ is $\pm\dd s/m_t$ on the lift and zero elsewhere, a closed $L^2$ form of energy $1/m_t$; its period on a loop is the signed number of crossings of the lift, so its cohomology class is Poincar\'e dual to $a$.

\textbf{3. Transport and a weak limit.} Pull $\theta^{(t)}$ back to $\mathcal E=\mathcal E_0$ by the lift $\Phi$ of the source marking and call the result $\theta_t$. By Lemma~\ref{l:transport-forms} it is a closed $L^2$ form with the same periods, and the energy identity there gives
\[
  \|P_x\theta_t\|_2^2+e^{4t}\|P_y\theta_t\|_2^2=\frac{e^{2t}}{m_t}\le\frac{2C}{w_\gamma^2}.
\]
Choose oriented lattice coordinates $(u,v)\bmod\mathbb Z^2$ on $\mathcal E$ with $a$ the $u$-circle. Then $\theta_t=\dd v+\dd F_t$ with $F_t\in W^{1,2}$ of mean zero (Lemma~\ref{l:analyticprep}), and by the Poincar\'e inequality the $F_t$ are bounded in $W^{1,2}$. Along a sequence $t\to\infty$, $F_t$ converges weakly to some $F$, and $\theta=\dd v+\dd F$ satisfies $P_y\theta=0$, $\|\theta\|_2^2\le2C/w_\gamma^2$ and $\int_{\mathcal E}\dd u\wedge\theta=1$. By Lemma~\ref{l:horizontal}, the circle-valued potential $U=(v+F)\bmod1$ has a continuous version on the regular part $\mathcal E\setminus Z$ which is constant on every regular vertical leaf, and $\theta=\kappa'(x)\,\dd x$ locally, with $\kappa$ absolutely continuous.

\textbf{4. $\theta$ vanishes off periodic leaves.} On the double cover of $\mathcal E\setminus Z$ that orients the vertical foliation, the vertical flow preserves $\dd x\,\dd y$ and hence the finite measure $|\kappa'(x)|^2\dd x\,\dd y$. Since $h\circ\pi$ is a covering over the target minus its marks and the zeros of $q$, path lifting shows that every trajectory is defined for all time, except the lifts of the finitely many vertical separatrices of these target points, a countable union of curves of area zero. By Poincar\'e recurrence almost every point for this measure is recurrent. At almost every such point $(x_0,y_0)$, $\kappa$ is differentiable at $x_0$ with $\kappa'(x_0)\ne0$, so $x_0$ is isolated in its level set on the horizontal transversal. A sufficiently close late return of its trajectory, moved along its vertical segment onto that transversal, has the same $U$-value and is close to $x_0$; so it equals $x_0$, and the leaf is closed. Hence $\theta=0$ almost everywhere off the closed leaves.

\textbf{5. Counting.} A closed regular vertical leaf projects to a closed vertical leaf of $q$, so it lies in a torus cylinder $\widetilde C$ covering some maximal vertical cylinder with finite degree. If its core $c_{\widetilde C}$ is nonzero in $H_1(\mathcal E)$, its projection to the source sphere separates $B$ into two pairs (the double cover of a disk with at most one branch point consists of disks). That projection is an essential closed lift of a core, so its class lies in $\Lambda$ and has a representative disjoint from $\gamma$. Lifting disjoint representatives shows that $[c_{\widetilde C}]$ has zero intersection with $a$, so $[c_{\widetilde C}]=\pm a$. Write $\widetilde C=(0,w)\times(\RR/\ell_0\mathbb Z)$, so that $\theta=\kappa'(x)\,\dd x$ there, and put $b_{\widetilde C}=-\int_0^w\kappa'$. For a smooth closed form $\eta$ every circle $x=\mathrm{const}$ has the same period $\int_{c_{\widetilde C}}\eta$, with the core oriented by increasing $y$; integrating first in $y$ and then in $x$ gives $\int_{\widetilde C}\eta\wedge\theta=b_{\widetilde C}\int_{c_{\widetilde C}}\eta$. Cauchy--Schwarz across the width gives $b_{\widetilde C}^2\le w\int_0^w\kappa'^2=\Mod(\widetilde C)\|\theta\|_{2,\widetilde C}^2$. Summing over the disjoint cylinders (the sum converges absolutely, since $\sum|\int_{\widetilde C}\eta\wedge\theta|\le\|\eta\|_2\|\theta\|_2$) and using Step~4 with $\eta=\dd u$, only the cores of class $\pm a$ contribute, each with $\int_{c}\dd u=\pm1$. Cauchy--Schwarz gives
\[
  1\le\|\theta\|_2^2\sum_{[c_{\widetilde C}]\ne0}\Mod(\widetilde C)\le\frac{2C}{w_\gamma^2}\sum_{[c_{\widetilde C}]\ne0}\Mod(\widetilde C).
\]
Each closed lift on the source sphere whose core separates $B$ into pairs gives two torus cylinders of its modulus, so the last sum is at most twice the total modulus of the essential closed cylinder lifts at depth $k$. By Lemma~\ref{lem:iterate} that total is $\sum_\lambda(M_\Lambda^km)_\lambda$. This proves the inequality. If $\rho(M_\Lambda)<1$, then $M_\Lambda^km\to0$, a contradiction.
\end{proof}

\begin{prop}[Levy cycles for entire maps]\label{l:cylinder-levy}
Let $(f,A)$ be a transcendental marked entire Thurston map with $s\ge3$, and let $G$ and $q$ be as in Lemma~\ref{l:Lambda}. If $q$ has a positive-width vertical cylinder, then $f$ has a Levy cycle relative to $A^+$.
\end{prop}
\begin{proof}
By Proposition~\ref{p:vertical-gen}, $\rho(M_\Lambda)\ge1$. By the Matrix Lemma, $f$ has a Levy cycle.
\end{proof}

\section{A finite measure on the initial flat surface}\label{sec:transport}
At each fixed depth $k$, we construct a measure on the initial target that controls the mass on regions chosen at later times. The main input is convergence of near-minimizers on one Hilbert space, obtained by transporting the source differentials through their markings.

\subsection*{Pulling back and pushing forward a quadratic differential}\label{bg:transport}
\addcontentsline{toc}{subsection}{Pulling back and pushing forward a quadratic differential}
Markings identify the surfaces at different times. Holomorphic pullback instead transfers a differential through $H$, with coefficient $(p\circ H)(H')^2$, and pushforward sums the inverse-branch contributions as in Lemma~\ref{l:pushforward}. Their complex arguments can cancel; positive multiples of a common differential add with equality. The construction below makes this loss of mass tend to zero.

The pulled-back geometry $Q=H^*q$ has infinite area for transcendental $H$: Picard and the area formula give infinitely many sheets above almost every target point. The Hubbard--Masur differentials $r_t$ have finite area. Their comparison with $Q_t$ will produce an integrable density $v^2$ on the source and, by summing over fibers, a finite measure on the target.

Fix $k$ and an entire representative $H$ for the pullback by $f^k$ from the target $o$ to the source $\sigma^k o$. Set $Q=H^*q$. Take out the preimages of marked target points and of the zeros of $q$, and the source marks. Their union is locally finite in the plane. Write $Y$ for the regular complement. Use the affine ray marking $\phi_t$ on the target and solve its pulled-back Beltrami equation on the source to obtain $\psi_t$ in the induced marking. Then $H_t=\phi_t H\psi_t^{-1}$ is entire and represents the same marked topological cover at time $t$. In regular charts of $Q_t=H_t^*q_t$ the lift $\psi_t$ is the stretch $(x,y)\mapsto(e^tx,e^{-t}y)$ up to the regular chart transitions. This follows by using $H,H_t$ themselves as the local coordinates into the corresponding target charts. In particular $\psi_t^*|Q_t|=|Q|$ as area measures. For transcendental $H$, this source area is infinite. Throughout this section, curves and foliations are identified by the source markings, including the initial marking of $\sigma^k o$.

\emph{Order of choices.} The already fixed $o,G,C$ determine $q$ and the ray. The depth $k$, arbitrary here and prescribed in Section~\ref{sec:mass}, determines all source objects and the measure $\mu$ below. Only afterwards are sequences $t_n\to\infty$ chosen. This ensures that the same measure is available at every late time.

Let $r_t$ be the Hubbard--Masur differential for $G$ on $\sigma^k g(t)$. Its area norm is $\Ext_{\sigma^k g(t)}G$ by the punctured-surface Hubbard--Masur area identity \cite[Theorem~5.1]{Ant}. Since $d_T(\sigma^k g(t),\sigma^k g(t+h))\le h$ for $h\ge0$, the distortion bound~\eqref{eq:kerckhoff} gives $\|r_{t+h}\|_1\ge e^{-2h}\|r_t\|_1$. Thus
\begin{equation}\label{eq:energy}
 E_t:=e^{2t}\|r_t\|_1\uparrow E,\qquad
              0<E_0\le E\le C<\infty,
\end{equation}
where the upper bound is \eqref{eq:ray} and positivity follows from $G\ne0$. The limit and all the source objects in this section concern this one fixed depth.

Convergence of areas alone does not locate their mass. The following Hilbert-space lemma uses the parallelogram identity: if the midpoint remains admissible, two near-minimizers must be close. In the application, the competitors are absolute coefficients of square roots of $r_t$; the proof of Proposition~\ref{l:transport} verifies admissibility by a transverse-length estimate. The resulting total-variation convergence controls every measurable region, including regions chosen after seeing the late surface.

\begin{lemma}\label{l:hilbert}
Let $\mathcal H$ be a real Hilbert space, put $J_t(a,b)=\|a\|^2+e^{4t}\|b\|^2$ on $\mathcal H\times\mathcal H$, and let $(a_s,b_s)\in\mathcal H\times\mathcal H$ for $s\ge0$. Suppose that $E_t=J_t(a_t,b_t)$ increases to a finite limit $E$, and that $E_t\le J_t(a,b)$ for every $t\ge0$ and every finite convex combination $(a,b)$ of the pairs $(a_s,b_s)$ (each taken at an arbitrary $s\ge0$). Then $e^{2s}\|b_s\|\to0$, and $a_s$ converges to some $v\in\mathcal H$ with $\|v\|^2=E$.
\end{lemma}
\begin{proof}
For $s\ge1$, the hypothesis with $t=s-1$ and $(a,b)=(a_s,b_s)$ gives $E_{s-1}\le J_{s-1}(a_s,b_s)=E_s-(1-e^{-4})e^{4s}\|b_s\|^2$, so
\[
 (1-e^{-4})e^{4s}\|b_s\|^2\le E_s-E_{s-1}\longrightarrow0 .
\]
For $s,u\ge t$ apply the hypothesis to the midpoint of $(a_s,b_s)$ and $(a_u,b_u)$. The parallelogram identity for $J_t$, together with $J_t\le J_s$ and $J_t\le J_u$, gives
\begin{align*}
 \|a_s-a_u\|^2\le J_t(a_s-a_u,b_s-b_u)
 &=2J_t(a_s,b_s)+2J_t(a_u,b_u)-4J_t\Big(\frac{a_s+a_u}2,\frac{b_s+b_u}2\Big)\\
 &\le 2E_s+2E_u-4E_t\le 4(E-E_t).
\end{align*}
Thus $(a_s)$ is Cauchy. Its limit $v$ satisfies $\|v\|^2=\lim\big(E_s-e^{4s}\|b_s\|^2\big)=E$.
\end{proof}

\begin{prop}\label{l:transport}
There is $v\ge0$ in $L^2(Y,|Q|)$ with
\[
 \|e^{2t}r_t-(v^2\circ\psi_t^{-1})Q_t\|_1\longrightarrow0,\qquad
 \int_Yv^2|Q|=E .
\]
The fiber sum $S(w)=\sum_{H(z)=w}v(z)^2$, defined as a measurable nonnegative sum off the target marks, belongs to $L^1(|q|)$ and is finite for $|q|$-almost every $w$, even when the fibers are infinite. With $P_t=e^{2t}(H_t)_*r_t$, we have
\begin{equation}\label{eq:pushforward}
                 \|P_t-(S\circ\phi_t^{-1})q_t\|_1\to0,\qquad
                 \mu=S|q|,\qquad \mu(\widehat{\CC})=E.
\end{equation}
Here $\psi_t$ and $\phi_t$ are the Teichmüller markings from time zero on the source and target: they are affine in the natural charts of $Q$ and $q$, respectively, rather than in global plane coordinates. Set $v_t=v\circ\psi_t^{-1}$ and $S_t=S\circ\phi_t^{-1}$. The comparison differentials $v_t^2Q_t$ and $S_tq_t$ are measurable. Since $\phi_t^*(S_t|q_t|)=\mu$, for every measurable $U$ on the initial target the difference between $\int_{\phi_t(U)}|P_t|$ and $\mu(U)$ is bounded by $\|P_t-S_tq_t\|_1$, uniformly over $U$.
\end{prop}
\begin{proof}
All $L^2$ norms below use the single area element $|Q|$ on $Y$. In an initial regular chart $x+iy$, take the absolute values $a_s,b_s$ of the coefficients of $\Re\sqrt{r_s}$ in the basis $\dd x,\dd y$, using $\psi_s$. Changes of regular chart have linear part $\pm I$, so both functions are single-valued. In the conformal chart $\zeta_s=e^sx+ie^{-s}y$ the coefficient of $\sqrt{r_s}$ has real and imaginary parts of absolute values $e^{-s}a_s$ and $e^sb_s$. Consequently
\begin{equation}\label{eq:Es}
 E_s=e^{2s}\|r_s\|_1=\|a_s\|_2^2+e^{4s}\|b_s\|_2^2 .
\end{equation}
Equation \eqref{eq:energy} gives $E_s\uparrow E$.

For a finite convex combination $(a,b)=\sum_j\lambda_j(a_{s_j},b_{s_j})$ and \emph{every} time $t$, we claim
\begin{equation}\label{eq:Jt}
               E_t\le J_t(a,b):=\|a\|_2^2+e^{4t}\|b\|_2^2.
\end{equation}
If $A_s,B_s$ are the signed coefficients in the local expression $\psi_s^*(\Re\sqrt{r_s})=A_s\,\dd x+B_s\,\dd y$, then $a_s=|A_s|$ and $b_s=|B_s|$, so the triangle inequality bounds the transverse length element $|A_s\,\dd x+B_s\,\dd y|$ by $a_s|\dd x|+b_s|\dd y|$. Thus on a piecewise smooth regular representative $\delta$ of a simple class $\beta$, each $\int_\delta(a_{s_j}|\dd x|+b_{s_j}|\dd y|)$ bounds from above the transverse length of $\delta$ for the vertical foliation of $r_{s_j}$. That length is at least $i(G,\beta)$, since each $r_{s_j}$ represents the same marked foliation. The convex combination has the same lower bound. At time $t$ the conformal line element
\[
        e^{-t}\sqrt{a^2+e^{4t}b^2}\,|\dd\zeta_t|
\]
dominates $a|\dd x|+b|\dd y|$ by Cauchy--Schwarz and has area $e^{-2t}J_t(a,b)$. The functions $a_s,b_s$ are continuous in regular charts, and only finite convex combinations are used here. Take an embedded annulus $\mathcal A$ of core $\beta$ on the time-$t$ source, with cylinder coordinates $(u_1,u_2)\in(\mathbb R/\mathbb Z)\times(0,M)$. All but countably many circular cores avoid the closed countable exceptional set and are smooth in the natural charts. If $\rho$ is the test density above, the transverse-length bound and Cauchy--Schwarz give, at almost every height,
\[
 i(G,\beta)^2\le\left(\int_0^1\rho(u_1,u_2)\,\dd u_1\right)^2
               \le\int_0^1\rho(u_1,u_2)^2\,\dd u_1.
\]
Integrating over $0<u_2<M$ gives $M i(G,\beta)^2\le\operatorname{Area}_\rho(\mathcal A)\le e^{-2t}J_t(a,b)$. This uses the finite area of the test metric, even though $|Q|$ has infinite mass.
Keeping $\beta$ fixed, we take the supremum of $M$ over all embedded annuli with core class $\beta$. Since this supremum is $1/\Ext_{\sigma^k g(t)}\beta$, we obtain
\[
   \frac{i(G,\beta)^2}{\Ext_{\sigma^k g(t)}\beta}\le e^{-2t}J_t(a,b).
\]
We now take the supremum over $\beta$. The quotient is unchanged when $\beta$ is given a positive weight, so by density of weighted simple curves and continuity its supremum is the one in the squared duality formula~\eqref{eq:duality}, namely $\Ext_{\sigma^k g(t)}G$. Recall that $r_t$ is the Hubbard--Masur differential on $\sigma^k g(t)$ with vertical foliation $G$, so this extremal length equals its area $\|r_t\|_1=e^{-2t}E_t$ by \eqref{eq:energy}. Multiplication by $e^{2t}$ now gives $E_t\le J_t(a,b)$, completing the proof of the claimed inequality~\eqref{eq:Jt}.

By \eqref{eq:Es}, \eqref{eq:energy} and \eqref{eq:Jt}, the pairs $(a_s,b_s)$ in $L^2(Y,|Q|)$ satisfy the hypotheses of Lemma~\ref{l:hilbert}. Hence $e^{2s}\|b_s\|_2\to0$, and $a_s$ converges in $L^2$ to a limit $v$ with $\|v\|_2^2=E$; moreover $v\ge0$, since each $a_s\ge0$.

On the initial source write $F_t=(e^{2t}r_t/Q_t)\circ\psi_t$ in regular charts. Then $\Re F_t=a_t^2-e^{4t}b_t^2$ and $|\Im F_t|=2a_t e^{2t}b_t$. In particular, with $B_t=e^{2t}b_t$ the global error is bounded by
\[
 \|F_t-v^2\|_1\le (\|a_t\|_2+\|v\|_2)\|a_t-v\|_2
           +\|B_t\|_2^2+2\|a_t\|_2\|B_t\|_2\longrightarrow0 .
\]
This estimate holds on the entire cover, including its infinite-area end when present. Indeed $\|e^{2t}r_t-v_t^2Q_t\|_1$ on the time-$t$ source equals $\|F_t-v^2\|_{L^1(Y,|Q|)}$, since $\psi_t^*|Q_t|=|Q|$.

In these markings the pushforward can be written on a simply connected regular target disk $D$ using its inverse branches $\xi_j$. For an integrable measurable differential $u$ its coefficient on $D$ is $\sum_j(u\circ\xi_j)(\xi_j')^2$, writing $u$ also for its coefficient in the source chart. The measurable case of Lemma~\ref{l:pushforward} gives $\|(H_t)_*u\|_1\le\|u\|_1$, also when there are infinitely many sheets. For $u=v_t^2Q_t$ every summand is a nonnegative multiple of the same target differential $q_t$, since $\xi_j^*Q_t=q_t$. Equality of the masses follows in this case. The removed sets and their inverse images have zero area.

Tonelli gives $\int S|q|=\int v^2|Q|=E<\infty$, which proves the asserted almost-everywhere finiteness of $S$. Under these Teichmüller markings, $(H_t)_*(v_t^2Q_t)=S_tq_t$. This gives \eqref{eq:pushforward}, including convergence of the masses in total variation. In particular the ratio required in the inverse-branch argument is
\[
 \frac{\|(H_t)_*r_t\|_1}{\|r_t\|_1}=\frac{\|P_t\|_1}{E_t}\longrightarrow1,
\]
since the numerator on the right tends to $\int S|q|=E$ and $E_t\to E>0$. The same depth $k$ occurs in both quantities.
\end{proof}

\begin{remark}
Proposition~\ref{l:transport} has two consequences: near-equality $\|(H_t)_*r_t\|_1/\|r_t\|_1\to1$, used on an inverse branch in Lemmas~\ref{l:finitecover} and~\ref{lem:descent}, and one limiting measure $\mu$ at fixed depth. Total variation lets us select a cylinder on a late surface and compare its mass at different times using this same measure (Sections~\ref{sec:mass}--\ref{sec:persistence}). Section~\ref{sec:toHSS} compares this conclusion with the near-equality method of HSS.
\end{remark}

\begin{remark}[Meromorphic maps and branched coverings]\label{r:transport-scope}
Proposition~\ref{l:transport}, \eqref{eq:omega} and \eqref{eq:flat} hold verbatim for meromorphic maps of infinite degree and for branched coverings of the sphere. The proof of Proposition~\ref{l:transport} uses only that $H$ is a covering over the complement of the target marks and zeros of $q$, the identity $H_t=\phi_tH\psi_t^{-1}$ with $\psi_t$ affine in natural coordinates of $Q$, the measurable case of the pushforward lemma (Lemma~\ref{l:pushforward-gen}), Kerckhoff's formula, nonexpansion and duality. For a meromorphic composition the exceptional set is closed and countable instead of locally finite; for a branched covering it is finite and $|Q|$ has finite area, which is not needed. Estimate \eqref{eq:flat} concerns only $q$ and \eqref{eq:ray}. A different proof of Proposition~\ref{l:transport}, comparing the vertical foliation at time $s$ with the horizontal foliation at time $t$ through the inequality $i(G,\mathcal H_t)\le\int|\alpha_s\wedge\beta_t|$, is given in \cite[Proposition~4.1]{Mer}.
\end{remark}

The component step for maps of infinite degree also needs the following consequence at intermediate depths. For $0\le j\le k$ let $\chi_{j,t}$ be the marking from depth $j$ at time $0$ to depth $j$ at time $t$ (with $\chi_{0,t}=\phi_t$, $\chi_{k,t}=\psi_t$), let $\eta_{k,t}=r_t/\|r_t\|_1$, and let $\eta_{j,t}$ be its pushforward to $\sigma^jg(t)$ by the last $k-j$ factors.

\begin{lemma}[Intermediate depths and bounded fibers]\label{l:depthj}
For $0\le j\le k$ there is a probability measure $\nu_j$ on the depth-$j$ surface at time $0$, absolutely continuous and carried by its regular points, with $\||\eta_{j,t}|-(\chi_{j,t})_*\nu_j\|_{\rm TV}\to0$; in particular $\|\eta_{j,t}\|_1\to1$. For $0\le i<j\le k$ and $\epsilon>0$ there are $M<\infty$ and a compact set $K$ of regular points at depth $j$ such that, for all large $t$, $\int_{\chi_{j,t}(K)^c}|\eta_{j,t}|<\epsilon$ and $\chi_{j,t}(K)$ meets every fiber of the map from depth $j$ to depth $i$ at time $t$ in at most $M$ points.
\end{lemma}
\begin{proof}
Write $Y_j$ for the regular domain of the depth-$j$ composition at time zero: delete its undefined points, branch points, source marks and preimages of target marks and zeros of $q$. At depth zero delete just the marks and zeros. Let $Q_j$ be the pullback of $q$ to depth $j$ at time $0$ and $S_j(w)=\sum v(z)^2$, the sum over the preimages of $w$ under the map from depth $k$ to depth $j$. The pushforward of $e^{2t}r_t-(v^2\circ\psi_t^{-1})Q_t$ to depth $j$ has norm at most $\|e^{2t}r_t-(v^2\circ\psi_t^{-1})Q_t\|_1\to0$. Each inverse branch pulls the time-$t$ version of $Q_j$ back to $Q_t$, so, as in the last step of the proof of Proposition~\ref{l:transport}, the pushforward of $(v^2\circ\psi_t^{-1})Q_t$ is $(S_j\circ\chi_{j,t}^{-1})$ times the time-$t$ version of $Q_j$, whose area measure is $(\chi_{j,t})_*|Q_j|$. Dividing by $E_t\to E$ gives the first assertion with $\nu_j=E^{-1}S_j|Q_j|$, a probability measure by the area formula. For the second, inner regularity gives a compact set $K$ of regular points with $\nu_j(K^c)<\epsilon/2$. The map from depth $j$ to depth $i$ at time $0$ is a local homeomorphism near $K$, so $K$ is covered by $M$ open sets on each of which it is injective. The markings conjugate this map to its time-$t$ version, so fibers correspond, and the total-variation estimate gives the mass bound for large $t$.
\end{proof}

Write $\mu_t=(\phi_t)_*\mu$, and recall $|q_t|=(\phi_t)_*|q|$. The bound in \eqref{eq:pushforward} is uniform for all measurable sets, including sets that vary with $t$. A second uniform bound is
\begin{equation}\label{eq:omega}
 \mu_t(U)\le\omega\bigl(|q_t|(U)\bigr),\qquad
 \omega(\delta)=\sup_{|q|(V)\le\delta}\mu(V)\ \longrightarrow0
                 \quad(\delta\downarrow0).
\end{equation}
Indeed $\mu=S|q|$ with $S\in L^1(|q|)$, so $\omega(\delta)\le M\delta+\int_{\{S>M\}}S|q|$ for each $M>0$. Both bounds remain valid after any affine change of target coordinate when all measures are transported together.

\emph{Flat length and intersection at different depths.} A straight segment in a natural coordinate has Euclidean length $\sqrt{(\Delta x)^2+(\Delta y)^2}$. Its two coordinate variations measure transverse lengths for the vertical and horizontal foliations. At a zero or puncture a limiting shortest curve may be a broken geodesic made of \emph{saddle connections}, straight segments joining singularities with regular interiors. A regular core of a flat cylinder has a smooth closed geodesic representative instead. For a puncture at finite flat distance the marked homotopy data specify how a representative approaches and passes it. The comparison below applies in all of these cases. It converts small extremal lengths on several different pullback structures into small flat lengths on one surface. This common surface will let us compare intersections.

Let $\ell_{q_t}(\alpha)$ be the infimum of the flat lengths of representatives of the essential simple class $\alpha$ relative to $A^+$. There is a constant $D_{\rm flat}$ depending only on the topological type such that, for each $j\ge0$,
\begin{equation}\label{eq:flat}
 \ell_{q_t}(\alpha)\le C_j\sqrt{\Ext_{\sigma^j g(t)}\alpha},\qquad C_j=D_{\rm flat}\bigl(\sqrt C+e^{d_T(o,\sigma^jo)}\bigr),
\end{equation}
uniformly in $t$ and $\alpha$; in fact one may take $D_{\rm flat}=1$. Write $\mathcal H_q$ for the horizontal measured foliation at time zero. Choose the flat geodesic representative of $\alpha$ using the CAT(0) completion of the universal cover, with every mark retained as a puncture, including regular points of $q$ \cite[\S\S2.1, 2.4]{DLR}. Its lift and a regular horizontal or vertical leaf cannot form a bigon, since geodesics in this completion are unique. Thus the same representative minimizes transverse variation in both directions and realizes both intersection numbers, as in the proof of \cite[Lemma~9]{DLR}. Small detours at punctures preserve the marked class and add arbitrarily little flat and transverse length. Using $|\dd\zeta_t|\le|\dd\Re\zeta_t|+|\dd\Im\zeta_t|$, we obtain the two-line estimate
\begin{align*}
 \ell_{q_t}(\alpha)
 &\le e^ti(G,\alpha)+e^{-t}i(\mathcal H_q,\alpha)\\
 &\le\bigl(\sqrt C+e^{d_T(o,\sigma^jo)}\bigr)
                   \sqrt{\Ext_{\sigma^jg(t)}\alpha}.
\end{align*}
For the second line, Minsky's inequality and \eqref{eq:ray} bound the first term, while $\Ext_o\mathcal H_q=1$ and $d_T(o,\sigma^jg(t))\le d_T(o,\sigma^jo)+t$ bound the second by extremal-length distortion. This proves \eqref{eq:flat} directly.
In Section~\ref{sec:mass}, $n$ indexes the times $t_n\to\infty$, and the curve may vary with $n$. Since the pullback depth $k$ is fixed, the bound \eqref{eq:flat} with constant $\max_{0\le i<k}C_i$ holds for every $n$ and every intermediate depth $0\le j<k$.

\section{A finite covering over a fixed subsurface}\label{sec:finitecover}
Suppose that the pushforward of the source differentials has a nonzero limit in some chart. Near-equality of the norms selects an inverse branch that carries a definite part of the mass with small angular error. The following lemma of \cite[Lemma~5.1]{Mer} continues this branch around the loops of a fixed subsurface and uses the mass bound to make the resulting covering finite. For maps of infinite degree it replaces the polynomial cap of \cite[Proposition~6.1]{vS2}; Section~\ref{sec:components} uses it for entire and meromorphic maps.

\begin{lemma}[Finite covering over a fixed subsurface]\label{l:finitecover}
Let $H_n:Y_n\to S_n$ be holomorphic coverings of Riemann surfaces, with $Y_n$ possibly disconnected, and let $\eta_n$ be integrable holomorphic quadratic differentials on $Y_n$ of norm one with $\|(H_n)_*\eta_n\|_1\to1$. Suppose that for each $\epsilon>0$ there are measurable $K_n\subset Y_n$ and $M<\infty$ with, for all large $n$,
\begin{equation}\label{eq:boundedfiber}
  \int_{Y_n\setminus K_n}|\eta_n|<\epsilon,\qquad \#(K_n\cap H_n^{-1}(w))\le M\quad(w\in S_n).
\end{equation}
Let $W$ be a connected Riemann surface with finitely generated fundamental group and $\iota_n:W\hookrightarrow S_n$ conformal embeddings with $p_n=\iota_n^*(H_n)_*\eta_n\to p\ne0$ locally uniformly on $W$. After passing to a subsequence there are a connected finite covering $\pi:C\to W$, conformal embeddings $j_n:C\hookrightarrow Y_n$ and $c>0$ with
\[
  H_n\circ j_n=\iota_n\circ\pi,\qquad j_n^*\eta_n\to c\,\pi^*p\quad\text{locally uniformly on }C.
\]
If moreover $Y_n$ is connected and $H_n$ has infinite degree, then $(\iota_n)_*\pi_1(W)$ is a proper subgroup of $\pi_1(S_n)$ on this subsequence.
\end{lemma}
\begin{proof}
Choose coordinate disks $U\Subset V\Subset D\Subset W$ with $p$ nowhere zero on $\overline D$, put $m=\int_U|p|>0$, and take $\epsilon=m/4$ in \eqref{eq:boundedfiber}. For large $n$ the inverse branches over $\iota_n(D)$ carry total mass at least $\int_U|p_n|>3m/4$ over $U$; less than $m/4$ of it comes from outside $K_n$, and at most $M$ points of $K_n$ lie in each fiber. So some branch pulls $\eta_n$ back to $b_n=a_n(w)\,\dd w^2$ with $|a_n|>m/(2M\area(U))$ somewhere in $U$, and the mean-value inequality gives $\int_V|b_n|\ge\delta>0$ independently of $n$. On each fiber the nonnegative quantities $|b|-\Re(b/p_n)|p_n|$, over the contributions $b$ of all branches, sum to $\sum|b|-|p_n|$. Integrating for the chosen branch gives
\[
 0\le\int_V\Bigl(\Bigl|\frac{b_n}{p_n}\Bigr|-\Re\frac{b_n}{p_n}\Bigr)|p_n|\le1-\|(H_n)_*\eta_n\|_1\to0.
\]
The $b_n$ have area at most one on $D$, so by the mean-value inequality and Montel's theorem a subsequence converges locally uniformly; its limit has mass at least $\delta$ on $V$, and its quotient by $p$ is real and nonnegative there. So $b_n\to cp$ on $D$ with $c>0$.

Continue the chosen branch along a fixed path in $W$ from $w_0\in U$. On each coordinate disk along the path the continued coefficients have area at most one, so a finite chain of disks and the identity theorem show that they converge locally uniformly to $cp$ up to the end of the path. In particular every fixed word in based generators of $\pi_1(W,w_0)$ and their inverses gives a branch over $U$ with limiting mass $cm$. Choose an integer $J$ with $(J+1)cm>1$. If the orbit of the chosen sheet under the generators has more than $J$ elements, words of length at most $J$ reach at least $J+1$ distinct sheets, since the set reached grows at each step until it is the whole orbit. There are finitely many such words. If this happened for infinitely many $n$, the same $J+1$ words would select distinct sheets along a subsequence, and their disjoint branches over $U$ would carry limiting mass $(J+1)cm>1=\|\eta_n\|_1$. So the component over $\iota_n(W)$ containing the chosen sheet has degree at most $J$. After a subsequence the permutations of its sheets by the generators are fixed, and the classification of pointed coverings identifies these components with one covering $\pi:C\to W$; their inclusions give $j_n$, and convergence along paths gives $j_n^*\eta_n\to c\pi^*p$. If $Y_n$ is connected and the fiber is infinite, the monodromy of $\pi_1(S_n)$ is transitive on an infinite set, so it cannot preserve the finite orbit of $\pi_1(W)$.
\end{proof}

For a Jordan disk $D$ with smooth boundary parametrized positively by $\gamma$, and a meromorphic quadratic differential $Q$ with no zero or pole on $\gamma$,
\begin{equation}\label{eq:winding}
  \operatorname{wind}\bigl(Q(\dot\gamma,\dot\gamma),0\bigr)=2+\sum_{a\in D}\ord_aQ,
\end{equation}
where $\ord_aQ$ is the order of the coefficient in a local coordinate. Indeed, in a coordinate in which $D$ is bounded, the coefficient contributes the sum of its orders by the argument principle, and the squared tangent contributes two \cite[(6.1)]{Mer}.

\section{Accounting for the whole measure}\label{sec:mass}
Assume that $f$ has no Levy cycle relative to $A^+$ and its pullback has no fixed point. Put $s=|A|\ge3$ and $r=s-2$, the largest possible size of a system of disjoint, mutually nonisotopic essential simple curves on this marked sphere. Fix once and for all
\[
       b=\min\{m\ge1 : m\text{ is an integer and }2^m>r\},\qquad k=rb+1.
\]
This depth makes a chain of lifts of total degree at most $r$ contain a block of $r$ degree-one lifts; once their classes are known to be essential and compatible, repetition gives a Levy cycle. The last lift ensures essentiality at depth $k-1$.

Use the positive measure $\mu$ and the number $E$ of Section \ref{sec:transport} for exactly this depth. Thus the order is to fix $o,G,C$, then the prescribed $k$ and its representatives, then $E$ and $\mu$, and only afterwards an arbitrary sequence $t_n\to\infty$. The contradiction below uses this choice of $k$; the measure construction in Section~\ref{sec:transport} was available at every fixed depth. Neither $G$ nor $\mu$ is reselected after the sequence or the cluster charts are chosen. Let $q_n=q_{t_n}$ and $P_n=e^{2t_n}(H_{t_n})_*r_{t_n}$, and let $\mu_n=(\phi_{t_n})_*\mu$. All are on the time-$t_n$ target. The maps $H_{t_n}$ are entire, meromorphic or rational. We use these same symbols in affine target coordinates. In particular
\begin{equation}\label{eq:tv}
  \|\,|P_n|-\mu_n\|_{\rm TV}\to0,\qquad
  \|P_n\|_1\to E,\qquad \|q_n\|_1=1,\qquad
  \mu_n(U)\le\omega\bigl(|q_n|(U)\bigr).
\end{equation}
For densities $p_n,s_n$ relative to one area element, the variation measure of their difference is $|p_n-s_n|\,\dd A$. Its mass bounds the error on every measurable set, proving the first assertion from \eqref{eq:pushforward}. Thus positive limiting $|P_n|$-mass forces positive $\mu_n$-mass; the bound by $\omega$, with $\omega(\delta)\to0$, then forces positive $|q_n|$-area. We use this on component disks and on moving annular bands.

\subsection{Components in affine coordinates}\label{sec:components}
\subsection*{An example with three scales}\label{bg:cluster}
\addcontentsline{toc}{subsection}{An example with three scales}
For marks at $0,\epsilon_n^2,\epsilon_n,1$ with $\epsilon_n\downarrow0$, the charts $z$, $z/\epsilon_n$, and $z/\epsilon_n^2$ successively separate the nested clusters
\[
 \{0,\epsilon_n^2\}\subset\{0,\epsilon_n^2,\epsilon_n\}
 \subset\{0,\epsilon_n^2,\epsilon_n,1\}.
\]
The unmarked annuli $2\epsilon_n^2<|z|<\epsilon_n/2$ and $2\epsilon_n<|z|<1/2$ have moduli tending to infinity. For $p_n=u_n(z)\dd z^2$, the middle-chart coefficient is $\epsilon_n^2u_n(\epsilon_n Z)$; area is unchanged by this coordinate change. Limits are taken locally uniformly off the limiting marks. The annuli escape compact sets in both adjacent charts, so they can retain mass even when all component limits vanish \cite[\S5]{HSS}.

Start with the cluster $A$ of all finite target labels as the root of a tree. For each cluster $B$ of at least two labels, choose the position $c_{B,n}$ of a fixed label as center and its Euclidean diameter $\rho_{B,n}>0$ as scale. In the chart $z_B=(z-c_{B,n})/\rho_{B,n}$ the labels lie in the closed unit disk. Pass to a subsequence on which they converge. Their limiting diameter is one. The labels with each distinct limiting position form one child of $B$. An \emph{edge} $e=(\hat B,B)$ joins a parent $\hat B$ to an immediate child $B$, one step in this partition. Repeat the construction in each child containing at least two labels. Each split strictly decreases size, so the tree is finite and its leaves are singletons. If all limits in the root chart are distinct, every child of $A$ is already a leaf.

For a nonsingleton child $B$, $\rho_{B,n}/\rho_{\hat B,n}\to0$, giving a long annulus on its incoming edge. Singleton leaves need no further annuli: a small fixed disk about each singleton limit contains only that mark, and the simple-pole estimate in Point~1 of Proposition~\ref{l:cylinder-mass} makes its mass vanish. Thus the annulus entering a two-label cluster can carry mass even though its two leaf disks do not.

For a nonroot cluster $B$ of at least two labels and a label $a\notin B$, use the first ancestor where $a$ and $B$ occupy different children. Their separation is bounded below in that ancestor's chart while $B$ has vanishing relative diameter. Thus every outside label escapes to infinity in $B$'s chart. At a nonroot chart one may therefore choose $R_n$ smaller than the least modulus of an outside label and tending to infinity. The resulting round annulus separates precisely the child from the other finite labels. Its core is well defined at each index $n$, even if the marked isotopy classes of these cores vary with $n$.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=0.88]
\begin{scope}
\draw[pine!40] (0,0) circle (2.6);
\node[font=\scriptsize,pine] at (0,2.85) {parent chart $z_{\hat B}$ (here the root)};
\fill (1.5,-1.2) circle (1.6pt); \fill (-1.6,1.0) circle (1.6pt);
\fill[mist,even odd rule] (-0.4,-0.2) circle (1.1) (-0.4,-0.2) circle (0.25);
\draw[pine] (-0.4,-0.2) circle (1.1) (-0.4,-0.2) circle (0.25);
\begin{scope}[shift={(-0.4,-0.2)},scale=0.28]
\foreach \p in {(-0.45,0.4),(0.55,0.4)}{\node[circle,fill,inner sep=0pt,minimum size=2.2pt] at \p {};}
\node[diamond,fill=plum,inner sep=0pt,minimum size=3.8pt] at (0,0) {};
\end{scope}
\node[font=\scriptsize,align=center] at (-0.4,-1.7) {edge annulus $e=(\hat B,B)$:\\ $16\rho_{B,n}<|z-c_{B,n}|<\vartheta_{\hat B}\rho_{\hat B,n}$};
\draw[dashed,-{Stealth}] (-0.15,-0.05)--(3.35,0.6);
\end{scope}
\begin{scope}[shift={(5.6,0.3)}]
\draw[pine!40] (0,0) circle (2.0);
\node[font=\scriptsize,pine] at (0,2.25) {child chart $z_B=(z-c_{B,n})/\rho_{B,n}$};
\fill (-0.45,0.4) circle (1.6pt); \fill (0.55,0.4) circle (1.6pt);
\node[diamond,fill=plum,inner sep=0pt,minimum size=4.6pt] at (0,0) {};
\node[below=2pt,font=\scriptsize,plum] at (0,0) {$z_B=0$};
\draw[pine!70,dashed] (0,0) circle (1.0);
\node[font=\scriptsize] at (0.0,-1.25) {$|z_B|\le1$};
\end{scope}
\begin{scope}[shift={(10.2,0)}]
\draw[thick] (0,0) rectangle (3.0,1.4);
\fill[sand] (0.3,0) rectangle (2.7,1.4);
\node[font=\scriptsize,align=center] at (1.5,0.7) {$\hat P_n\approx a(\hat P_n)$\\ $\hat q_n\approx a(\hat q_n)$};
\node[font=\scriptsize,below] at (0,0) {$0$}; \node[font=\scriptsize,below] at (3.0,0) {$L$};
\node[font=\scriptsize,above,align=center] at (1.5,1.45) {$w=\log\frac{z-c_{B,n}}{\rho^{\rm in}_n}$};
\draw[-{Stealth}] (3.2,0)--(3.2,1.4) node[midway,right,font=\scriptsize]{$2\pi$};
\end{scope}
\end{tikzpicture}
\caption{Rescaling clusters of target marks. The diamond $c_{B,n}$ becomes the origin in the child chart. Each nonsingleton child gives a long edge annulus. Lemma~\ref{l:components} eliminates component mass; Proposition~\ref{l:cylinder-mass} locates the remaining mass on these annuli and constructs $q_n$-flat subcylinders of diverging modulus on every positive-mass edge.}
\label{fig:clusters}
\end{figure}

Recall that $P_n=P_{t_n}$, where $P_t$ is defined just above~\eqref{eq:pushforward} and the pullback depth $k$ stays fixed as $t_n\to\infty$.
Lemma~\ref{l:pushforward} shows that the differentials $P_n=e^{2t_n}(H_{t_n})_*r_{t_n}$ are holomorphic off target marks, including when the cover has infinitely many sheets, and have at most simple poles at the marks and infinity. In each of the finitely many cluster charts, the area bounds for $P_n,q_n$ and the area mean-value inequality on disks avoiding the limiting labels give locally uniform bounds on their coefficients. Montel's theorem and simultaneous extraction give locally uniform coefficient limits off those labels and infinity. Fatou's lemma shows that the area of each component limit is at most the liminf of the areas of the approximating differentials. These finite-area limits are rational differentials with at most simple poles at the omitted points, by the local integrability argument in the proof of the same lemma, applied also in the coordinate $1/z$ at infinity.

On this common subsequence either some component limit of $P_n$ is nonzero or all such limits vanish. Lemma~\ref{l:components} (maps of infinite degree) and Theorem~\ref{thm:rat-components} (branched coverings) exclude the first alternative, using the absence of Levy cycles at the prescribed depth. In the second alternative Proposition~\ref{l:cylinder-mass} locates the mass on the annuli between clusters and supplies the cylinders used in Section~\ref{sec:persistence}. Every further extraction retains the same original measure $\mu$.

\emph{How classes on different surfaces are compared.} Suppose $\gamma_0$ is a curve on $X_0$ and $\gamma_j$ is a curve on $X_j$. The markings $m_0:S\to X_0$ and $m_j:S\to X_j$ are homeomorphisms from the same reference sphere $S$ with marked set $A^+$. Thus $m_0^{-1}(\gamma_0)$ and $m_j^{-1}(\gamma_j)$ are curves on one sphere. Their geometric intersection number is the minimum number of crossings among transverse representatives of the two classes on $S$, with isotopies fixing $A^+$.

For example, take four marks $1,2,3,\infty$. Draw a simple loop enclosing precisely $1,2$ on the first sphere and one enclosing precisely $1,3$ on the second. Bring both loops back to $S$ and consider the disks on the sides away from $\infty$. Both contain $1$, and each contains a mark that the other excludes. Disjoint boundaries would force the disks to be disjoint or nested. The same argument applies after any isotopy fixing the marks, so the two classes have positive intersection number.

The proof below first uses \eqref{eq:flat} to put short lifted classes on the common target. A crossing estimate then gives zero intersection; lifting disjoint representatives supplies the remaining pairwise disjointness needed for the bound $s-2$.

The argument is that of \cite[Proposition~6.1]{Mer}. A nonzero component limit gives, by Lemma~\ref{l:finitecover}, a finite covering over a fixed subsurface; the winding identity \eqref{eq:winding} bounds its boundary degree, and the lifted boundary classes form a chain to which Lemma~\ref{lem:chain} applies. It replaces the polynomial cap and the block argument of \cite[Proposition~6.1, Lemma~7.1]{vS2}.

\begin{lemma}[Components for maps of infinite degree]\label{l:components}
Let $(f,A)$ be a marked entire or meromorphic Thurston map of infinite degree and stable parabolic type with $s\ge3$ and no Levy cycle relative to $A^+$, whose pullback has no fixed point. Use $G$, $C$ and the depth-$k$ objects of Section~\ref{sec:transport}, with $b$ and $k=rb+1$ as above. For every sequence $t_n\to\infty$ and every sequence of affine coordinates on $g(t_n)$ in which the marks converge, every locally uniform limit of $P_n$ off the limiting positions vanishes.
\end{lemma}
\begin{proof}
Put $k'=k-1=rb$, and let $\eta_{j,t}$ be as in Lemma~\ref{l:depthj}, so $\eta_{0,t}=P_t/E_t$. Suppose a limit $p\ne0$ exists, and let $\mathcal B$ be the set of limiting positions, including $\infty$. By Fatou's lemma $p$ is integrable, so it has at most simple poles, all in $\mathcal B$. Choose disjoint closed coordinate disks about the points $y\in\mathcal B$, each containing no zero or pole of $p$ other than $y$. Let $W_0$ be the sphere minus their interiors, and $W\supset W_0$ the sphere minus slightly smaller closed disks; $W$ deformation retracts onto $W_0$. For large $n$ the chosen coordinates embed $W$ into the complement of the marks of $g(t_n)$.

\emph{First covering.} Apply Lemma~\ref{l:finitecover} to the $k'$-step map from depth $k'$ to depth $0$ at time $t_n$, restricted to the complement of the preimages of the marks, with $\eta_n=\eta_{k',t_n}/\|\eta_{k',t_n}\|_1$. Its pushforward converges to $p/E\ne0$ on $W$ and has norm tending to one, and \eqref{eq:boundedfiber} holds by Lemma~\ref{l:depthj} with $(i,j)=(0,k')$. We obtain a finite covering $\pi:C\to W$ and embeddings $j_n$ of $C$ into the depth-$k'$ surface with $j_n^*\eta_{k',t_n}\to c\,\pi^*p$. The set $C_0=\pi^{-1}(W_0)$ is a compact connected surface with boundary, a deformation retract of $C$; $j_n(C_0)$ contains no mark, and its complementary components in the depth-$k'$ sphere are disks, one for each boundary circle.

\emph{Second covering.} Apply Lemma~\ref{l:finitecover} again to the one-step map from depth $k$ to depth $k'$, restricted to the complement of the preimages of the marks, with the embeddings $j_n$ and the differentials $\eta_{k,t_n}$, whose pushforward is $\eta_{k',t_n}$; \eqref{eq:boundedfiber} holds by Lemma~\ref{l:depthj} with $(i,j)=(k',k)$. The covering is connected and of infinite degree, so after a subsequence the image of $\pi_1(C)$ in the fundamental group of the depth-$k'$ sphere minus its marks is proper. If every complementary disk of $j_n(C_0)$ contained at most one mark, this image would be the whole group: attaching a once-punctured disk along a boundary circle adds no generator, and attaching a disk only kills its boundary loop. So, after a further subsequence, the complementary disk $D_n$ of a fixed boundary circle $\gamma$ of $C_0$ contains a fixed set of $m'\ge2$ marks.

\emph{Degree bound.} Let $\pi(\gamma)$ bound the coordinate disk about $y\in\mathcal B$ and let $d$ be the degree of $\pi:\gamma\to\pi(\gamma)$. Orient $j_n(\gamma)$ positively around $D_n$; then $\pi$ carries this orientation to the positive orientation about $y$, since the interiors of $C_0$ and $W_0$ lie on corresponding sides. Near $\gamma$, $j_n^*\eta_{k',t_n}\to c\pi^*p$, which has no zero on $\gamma$. Comparing winding numbers with \eqref{eq:winding},
\[
 2+\sum_{z\in D_n}\ord_z\eta_{k',t_n}=d\,(2+\ord_yp)\ge d .
\]
The orders of $\eta_{k',t_n}$ on the sphere sum to $-4$ and its poles are simple and at marks, so there are at least $d+2$ marked poles outside $D_n$. Hence $j_n(\gamma)$ is essential and $d\le s+1-m'-2\le s-3<2^b$. For $s=3$ this is already a contradiction.

\emph{Levy cycle.} Let $\alpha_{j,n}$ be the class at depth $j\le k'$ of the image of $j_n(\gamma)$. By Lemma~\ref{lem:inessential} all these classes are essential, and the one-step degrees multiply to $d$. In particular the circle about $y$ in the target has at least two marks on each side. Take a round annulus containing it, with fixed outer radius and no other limiting position in the outer disk, and inner radius shrinking so slowly that the hole contains all marks converging to $y$. It misses the marks and its modulus tends to infinity. Its component at depth $j$ containing the image of $j_n(\gamma)$ is a closed lift of degree at most $d$, so $\Ext_{\sigma^jg(t_n)}(\alpha_{j,n})\to0$, and by \eqref{eq:flat} all these classes have $q_n$-length tending to zero. After a further subsequence $q_n$ converges off $\mathcal B$; on a closed disk off $\mathcal B$ where $p\ne0$ the $\mu_n$-mass, and hence by \eqref{eq:omega} the $|q_n|$-area, is bounded below, so the limit is nonzero. A fixed closed round band about $y$ avoiding the other limiting positions and the zeros of this limit has core $\alpha_{0,n}$, and $|q_n|^{1/2}\ge c_0|\dd w|$ on it. A curve meeting $\alpha_{0,n}$ essentially crosses the band, so $i(\alpha_{0,n},\alpha_{j,n})=0$ for $j\le k'$ and large $n$. Fix such an $n$. For $0<i<j\le k'$, $\alpha_{i,n}$ and $\alpha_{j,n}$ are lifts under $f^i$ of $\alpha_{0,n}$ and $\alpha_{j-i,n}$; pulling back disjoint representatives gives $i(\alpha_{i,n},\alpha_{j,n})=0$. Lemma~\ref{lem:chain}, applied to $\alpha_{0,n},\dots,\alpha_{k',n}$ with $k'=rb$ and $d<2^b$, gives a Levy cycle, a contradiction.
\end{proof}

\subsection{Mass and flat cylinders on the annuli between clusters}\label{sec:annuli}
\emph{A differential whose mass lies between scales.}
On $1<|z|<e^L$ consider the local model
\[
       p_L=\frac{1}{2\pi L}\frac{\dd z^2}{z^2}
           =\frac{1}{2\pi L}\,\dd w^2,\qquad w=\log z .
\]
The cylinder has period $2\pi i$, area one and modulus $L/(2\pi)$. An end band of fixed width $b_0$ has mass $b_0/L\to0$, whereas $uL<\Re w<vL$ has mass $v-u$ for $0<u<v<1$. Thus coefficients may vanish in every fixed end chart while the middle retains mass.

In the application $P_n$ determines the limiting mass, whereas $q_n$ defines the flat cylinders. Total variation and the bound by $\omega$ transfer positive mass to positive $q_n$-area. The Laurent estimate then yields a nonzero dominant constant on the middle band, where Point~3 constructs the actual cylinder.

\emph{Edge annuli.} Use one edge $e=(\hat B,B)$ for each nonsingleton child $B$ of a parent $\hat B$. For each parent choose $0<\vartheta_{\hat B}<1/100$ smaller than one hundredth of the minimum separation of its distinct child limits. Denote by $\mathcal A_{e,n}$ the round annulus centered at $c_{B,n}$ with inner radius $\rho^{\rm in}_n=16\rho_{B,n}$ and outer radius $\rho^{\rm out}_n=\vartheta_{\hat B}\rho_{\hat B,n}$. Its logarithmic width $L=L_{e,n}=\log(\rho^{\rm out}_n/\rho^{\rm in}_n)$ tends to infinity. For large $n$ the closed enlarged annulus with radii $\rho^{\rm in}_n/\exp(1)$ and $\exp(1)\rho^{\rm out}_n$ misses all marked points. Sibling outer disks are disjoint by separation in the parent chart. The outer disks for the children of $B$ all lie strictly within the inner disk of the edge entering $B$, by the choice of the factor $16$. These facts give disjoint annuli, even for edges at different depths.

\begin{prop}[Mass carried by flat cylinders]\label{l:cylinder-mass}
Under the assumptions of Section~\ref{sec:mass}, let $t_n\to\infty$. After passing to a subsequence, each edge annulus $\mathcal A_{e,n}$ has limiting $\mu_n$-mass $m_e\ge0$, and $\sum_e m_e=E$. For each fixed $0<\epsilon<1/4$ and all sufficiently large $n$, the annulus for each edge with $m_e>0$ contains an embedded $q_n$-flat cylinder $C_{e,n}$ such that
\[
    \Mod(C_{e,n})\longrightarrow\infty,
    \qquad \mu_n(C_{e,n})\longrightarrow(1-4\epsilon)m_e.
\]
The cylinders belonging to different edges are disjoint.
\end{prop}
\begin{proof}
\textbf{1. Partition into annuli and complementary pieces.}
Use the disjoint edge annuli $\mathcal A_{e,n}$ defined above.

Up to boundary circles, the complementary piece at a nonroot cluster $B$ is its radius-$16\rho_{B,n}$ disk minus the outer disks at its nonsingleton children. At the root use the whole sphere minus those outer disks. We show that the $|P_n|$-mass of each complementary piece tends to zero. In the component chart, each removed outer disk contains a fixed smaller disk about the corresponding nonsingleton child limit. Set aside a small fixed disk around each singleton limit and, at the root, a neighborhood of infinity. The rest of the piece lies in a fixed compact set away from all limiting marks. By Lemma~\ref{l:components} the coefficient of $P_n$ tends uniformly to zero there, so its integral in absolute value tends to zero as well.
On one of the singleton disks $D$, write $P_n=p_n(z)\,\dd z^2$ and let $\xi_n$ be its unique marked point for large $n$. Since $p_n$ has at most a simple pole at $\xi_n$, the function $\chi_n(z)=(z-\xi_n)p_n(z)$ extends holomorphically across $\xi_n$. On the fixed boundary $\partial D$, Lemma~\ref{l:components} gives $p_n\to0$ uniformly, and $|z-\xi_n|$ is uniformly bounded there. Hence $\chi_n\to0$ uniformly on $\partial D$, and the maximum modulus principle gives $\sup_D|\chi_n|\to0$. If $D$ has radius $r_D$, then $D\subset\{|z-\xi_n|<2r_D\}$, and polar integration about $\xi_n$ gives
\[
   \int_D |p_n(z)|\,\dd A(z)
   \le \sup_D |\chi_n| \int_D \frac{\dd A(z)}{|z-\xi_n|}
   \le 4\pi r_D\,\sup_D |\chi_n| \longrightarrow 0 .
\]
Thus the simple-pole factor has a uniformly bounded integral even as $\xi_n$ moves, with $r_D$ fixed. At the root the coordinate $1/z$ gives the same estimate around infinity. There are only finitely many complementary pieces, so their total $|P_n|$-mass tends to zero. Since $\|P_n\|_1\to E$ by \eqref{eq:tv}, the long annuli together carry mass tending to $E$. The decomposition is related to Hubbard--Schleicher--Shishikura \cite[Section~4]{HSS}.

\textbf{2. Identify all the mass on each edge.}
Use $w=x+iy=\log((z-c_{B,n})/\rho^{\rm in}_n)$ with imaginary period $2\pi i$, so $0<x<L$. Write $P_n=\hat P_n(w)\,\dd w^2$ and $q_n=\hat q_n(w)\,\dd w^2$ on this edge. The coefficients are holomorphic on a neighborhood of the closed enlarged annulus. The buffered circles $x=-1,L+1$ lie in compact regular sets of the child and parent charts, respectively. In either chart with coordinate $Z$, the change to $w$ multiplies the differential coefficient by $(Z-Z(c_{B,n}))^2$, uniformly bounded on its buffered end. Hence $|\hat P_n|\le M_n=o(1)$ on both circles, and $|\hat q_n|\le M=O(1)$ there.

For a periodic coefficient $\kappa(w)=\sum_{\ell\in\mathbb Z}a_\ell e^{\ell w}$ bounded by $M'$ on those circles, Cauchy's formula gives $|a_\ell|\le M'e^{-\ell(L+1)}$ and $|a_{-\ell}|\le M'e^{-\ell}$ for $\ell>0$. Thus on $0\le x\le L$,
\begin{equation}\label{eq:laurent}
        |\kappa(w)-a_0|\le C_0 M'\bigl(e^{-x}+e^{-(L-x)}\bigr)
\end{equation}
with an absolute geometric-series constant $C_0$. For example the positive modes have sum of absolute values bounded by $M'e^{-(L+1-x)}/(1-e^{-(L+1-x)})$, since each mode is bounded on the outer buffered circle. The negative modes give the analogous estimate from $x=-1$. Write $a(\kappa)=a_0$ for the constant Laurent coefficient. It is the angular mean of $\kappa$ on every circle of fixed $x$, so $2\pi L|a(\kappa)|\le\int_{\rm edge}|\kappa|\,\dd x\,\dd y$.

Fix an edge $e$ and put $a_{e,n}=a(\hat P_n)$ on this edge. The constant differential $a_{e,n}\,\dd w^2$ has mass $2\pi L|a_{e,n}|$, since a fundamental rectangle has width $L=L_{e,n}$ and height $2\pi$. To estimate the error for $P_n$, integrate \eqref{eq:laurent}. Each end exponential has integral $1-e^{-L}$ in $x$, so
\[
  \int_0^L\!\int_0^{2\pi}|\hat P_n(x+iy)-a_{e,n}|\,\dd y\,\dd x
  \le 4\pi C_0 M_n(1-e^{-L})\longrightarrow 0 .
\]
The bound is uniform in the growing width $L$ because the nonconstant modes decay away from their respective ends. The reverse triangle inequality gives $\bigl||\hat P_n|-|a_{e,n}|\bigr|\le|\hat P_n-a_{e,n}|$. Thus the actual $|P_n|$-mass of the annulus differs from $2\pi L|a_{e,n}|$ by at most this same error.

By angular averaging, $2\pi L|a_{e,n}|\le\|P_n\|_1$, and $\|P_n\|_1\to E$. Since there are finitely many edges, we may take one subsequence on which $2\pi L|a_{e,n}|\to m_e\ge0$ for every edge $e$. The preceding error estimate then gives limiting mass $m_e$ on the whole annulus. For any interval $I\subset[0,L]$, the constant differential has mass $2\pi |I|\,|a_{e,n}|$ on the band $x\in I$. The integrated error on the band is bounded by the error on the whole annulus. In particular, taking $I=(uL,vL)$ gives limiting mass $(v-u)m_e$ for every fixed $0<u<v<1$ on that same subsequence. The total variation estimate \eqref{eq:tv} transfers both the annulus and the band limits to $\mu_n$. Point~1 shows that the complementary pieces have vanishing total mass. Consequently
\begin{equation}\label{eq:masses}
                             \sum_e m_e=E.
\end{equation}
If there are no edges this already contradicts $E>0$.

\textbf{3. Produce a genuine flat cylinder carrying the prescribed mass.}
Fix an edge with $m_e>0$ and write $L=L_{e,n}$. Point~2 gives the limiting $\mu_n$-mass of bands in the logarithmic coordinate $w$. We first construct a coordinate in which $q_n$ has constant coefficient, and then compare the resulting cylinder with those bands.

The middle third $L/3<\Re w<2L/3$ has $\mu_n$-mass tending to $m_e/3>0$. Its $|q_n|$-area is therefore bounded below by some $\delta_e>0$, since \eqref{eq:tv} bounds its mass by a function of its area tending to zero with the area. Put $b_{e,n}=a(\hat q_n)$, the constant Laurent coefficient of $\hat q_n$. By \eqref{eq:laurent}, $|\hat q_n-b_{e,n}|=O(e^{-L/3})$ on the middle third. Integrating over its coordinate area $2\pi L/3$ shows that its $|q_n|$-area differs from $(2\pi L/3)|b_{e,n}|$ by $O(Le^{-L/3})=o(1)$. Thus the constant term must account for a positive amount of area. Angular averaging on the full edge and the unit area of $q_n$ also give $2\pi L|b_{e,n}|\le1$. Together these bounds give, for some $c_e>0$ and all large $n$,
\[
                      c_e/L\le |b_{e,n}|\le 1/(2\pi L) .
\]
Fix $0<\epsilon<1/4$. On the wider band $\epsilon L<\Re w<(1-\epsilon)L$, division of \eqref{eq:laurent} by $|b_{e,n}|$ gives the relative estimate $\hat q_n/b_{e,n}=1+O(L e^{-\epsilon L})$. For large $n$ the ratio takes values in a disk about one missing zero. Its square root $\varpi_n$, chosen near one, is therefore single-valued and periodic. Its mean over one period,
\[
     \bar\varpi_n=(2\pi i)^{-1}\int_w^{w+2\pi i}\varpi_n(s)\,\dd s,
\]
is independent of $w$ because the derivative of the integral is $\varpi_n(w+2\pi i)-\varpi_n(w)=0$. The mean is $1+O(L e^{-\epsilon L})$. On the lifted strip define $\zeta$ by $\zeta'=\varpi_n/\bar\varpi_n$ and fix $\zeta(L/2)=L/2$. Dividing by the mean ensures that one turn around the annulus gives exactly the translation $2\pi i$. Since $\hat q_n=b_{e,n}\varpi_n^2$, we obtain
\[
 \zeta(w+2\pi i)=\zeta(w)+2\pi i,\qquad
 q_n=b_{e,n}\bar\varpi_n^2\,\dd\zeta^2 .
\]
Thus lengths in the $q_n$-metric are Euclidean lengths in the $\zeta$-coordinate multiplied by a single positive factor, even when the argument of $b_{e,n}$ varies with $n$.

Since $\zeta'-1=O(Le^{-\epsilon L})$, the Lipschitz constant of $\zeta-\mathrm{id}$ on the convex strip is less than one for large $n$. Hence $\zeta$ is injective, and the period identity gives injectivity on the quotient. Integrating $\zeta'-1$ from the midpoint in one fundamental rectangle and using periodicity gives $\sup|\zeta(w)-w|=O((L+1)Le^{-\epsilon L})=o(1)$. The image contains the straight strip $2\epsilon L<\Re\zeta<(1-2\epsilon)L$. Indeed each point $z_0$ of this narrower strip is at distance at least $\epsilon L$ from the boundary of the original strip. On $|w-z_0|=1$ we have $|\zeta(w)-w|<1$ for large $n$, so Rouché's theorem gives a zero of $\zeta(w)-z_0$ inside the circle.

Quotient the straight strip by its period $2\pi i$ and take its preimage under $\zeta$. This gives an embedded $q_n$-flat cylinder $C_{e,n}$ in the original edge. The strip retains width $(1-4\epsilon)L$ after trimming $2\epsilon L$ from each end. Width and circumference acquire the same metric factor, so their ratio, the modulus of $C_{e,n}$, is $(1-4\epsilon)L/(2\pi)\to\infty$.

To compute $\mu_n(C_{e,n})$, return to the $w$-coordinate of Point~2. Fix a sufficiently small $\delta'>0$. Since $\sup|\zeta(w)-w|=o(1)$, for all large $n$ the cylinder contains the $w$-band with fractional endpoints $2\epsilon+\delta',1-2\epsilon-\delta'$ and lies inside the band with endpoints $2\epsilon-\delta',1-2\epsilon+\delta'$. Applying Point~2 to the two bands gives
\[
 (1-4\epsilon-2\delta')m_e
 \le \liminf_n\mu_n(C_{e,n})
 \le \limsup_n\mu_n(C_{e,n})
 \le (1-4\epsilon+2\delta')m_e .
\]
Letting $\delta'\downarrow0$ gives the limiting mass $(1-4\epsilon)m_e$. The cylinders lie in their respective disjoint edge annuli. For each fixed $\epsilon$ the construction uses the subsequence already chosen in Point~2.
\end{proof}

\begin{remark}[Scope of Proposition~\ref{l:cylinder-mass}]\label{r:cylinder-mass-scope}
The proof of Proposition~\ref{l:cylinder-mass} uses Lemma~\ref{l:components} only through the vanishing of every component limit of $P_n$ in every cluster chart, and otherwise only \eqref{eq:tv}, the simple poles of $P_n$ at the marks (including $\infty$), and the unit area of $q_n$. So it holds, with the same proof, for meromorphic maps of infinite degree, and for branched coverings with Theorem~\ref{thm:rat-components} in place of Lemma~\ref{l:components}. For branched coverings the point $\infty$ is an ordinary mark; at the root it is treated by the same simple-pole estimate in the coordinate $1/z$.
\end{remark}

\subsection{Components for branched coverings}\label{sec:rational-components}
In this subsection $f$ is a branched covering of the sphere of degree $D\ge2$ with hyperbolic orbifold and no Levy cycle relative to $A^+$, its pullback has no fixed point, $N=|A^+|=s+1\ge4$ and $r=N-3$. Let $N_0$ be as in Lemma~\ref{lem:saturation}. We show that all component limits vanish when the depth satisfies $k\ge N^2+N_0$. The idea differs from Lemma~\ref{l:components}, which uses infinite degree: a rational component map may have any degree, since a $(2,2,2,2)$-orbifold covering pulls a differential with four poles back to one with four poles. Instead, a nonzero component limit is followed through all pullback depths. Node curves acquire degree-one lifts on long stretches, giving a Levy cycle, and nondegenerate stretches are excluded by Lemma~\ref{lem:saturation}.

\paragraph{Component charts.}
Fix $k$ and $t_n\to\infty$. Write $X_{j,n}=\sigma^jg(t_n)$, $F_{j,n}$ for the representatives, related to the markings $M_{j,n}$ by \eqref{eq:exact-rat}, $q_n=q_{t_n}$, and let $\eta_{j,n}=\eta_{j,t_n}$ be as in Lemma~\ref{l:depthj}. Then $\eta_{0,n}=P_{t_n}/E_{t_n}$, pushforward does not increase norms, and $\|\eta_{0,n}\|_1\to1$, so
\begin{equation}\label{eq:neareq}
  0\le\|\eta_{j+1,n}\|_1-\|\eta_{j,n}\|_1\longrightarrow0\qquad(0\le j<k).
\end{equation}

\begin{definition}\label{def:chart}
A \emph{component chart at depth $j$} is a sequence of affine coordinates $\zeta=\lambda_n(z)$ on $X_{j,n}$ such that, after passing to a subsequence, the $\zeta$-positions of the $s$ finite marks converge in $\widehat\CC$ and at least two distinct finite limits occur. Its \emph{special points} $\Spec$ are the finite limits together with $\infty$. For $u\in\Spec$ let $M_u$ be the set of labels whose positions converge to $u$; for $u=\infty$ it contains $\infty$. Call $u$ a \emph{mark point} if $|M_u|=1$ and a \emph{node point} if $|M_u|\ge2$. For $u\notin\Spec$ put $M_u=\varnothing$.
\end{definition}

Every special point carries a label, so $3\le|\Spec|\le N$. In a component chart the coefficients of $(\lambda_n^{-1})^*\eta_{j,n}$ have area at most one and are holomorphic off the marks, so by the mean-value inequality and Montel's theorem, after a subsequence, they converge locally uniformly on $\CC\setminus\Spec$ to a holomorphic $p_w$, the \emph{component limit}. By Fatou's lemma $\int|p_w|\le1$, so $p_w$ is rational with at most simple poles, all in $\Spec$; write $\mathcal P_w$ for its poles. If $p_w\ne0$ its divisor has degree $-4$, so $4\le|\mathcal P_w|\le N$.

\emph{Small circles.} At $u\in\widehat\CC$ use the coordinate $\zeta-u$, or $1/\zeta$ if $u=\infty$. For $\epsilon>0$ such that the closed $\epsilon$-disk about $u$ contains no special point other than $u$, the $\epsilon$-circle about $u$ contains no mark for large $n$ and separates the marks with labels in $M_u$ from the others. Its class $\beta_u$, transported by $M_{j,n}$, does not depend on $\epsilon$; it may depend on $n$.

\begin{lemma}[Node curves]\label{lem:nodecurve}
For large $n$, $\beta_u$ is essential if and only if $u$ is a node point. If $u$ is a node point, then $\Ext_{X_{j,n}}(\beta_u)\to0$ and $\ell_{q_n}(\beta_u)\to0$.
\end{lemma}
\begin{proof}
The side of the circle away from $u$ contains the labels of at least two other special points. If $\delta_n$ is the largest distance from $u$ of the finite marks with labels in $M_u$ (in the coordinate at $u$), then $\delta_n\to0$ and the unmarked annulus $\delta_n<|\cdot|<\epsilon$ has modulus $(2\pi)^{-1}\log(\epsilon/\delta_n)\to\infty$. Estimate \eqref{eq:flat} at the fixed depth $j\le k$ gives $\ell_{q_n}(\beta_u)\to0$.
\end{proof}

\paragraph{Limits of the representatives.}
Fix $0\le j<k$, a component chart $\zeta_v=\mu_n(z)$ at depth $j$ (the \emph{target} chart $v$) and one $\zeta_w=\lambda_n(z)$ at depth $j+1$ (the \emph{source} chart $w$), and put $G_n=\mu_n\circ F_{j+1,n}\circ\lambda_n^{-1}$, rational of degree $D$.

\begin{lemma}[Limits of rational maps]\label{lem:holes}
After passing to a subsequence there are a rational map $R$, possibly constant, and a finite set $\mathcal X\subset\widehat\CC$ of \emph{holes} such that $G_n\to R$ uniformly in the spherical metric on compact subsets of $\widehat\CC\setminus\mathcal X$, and no point of $\mathcal X$ has a neighborhood of uniform convergence.
\end{lemma}
\begin{proof}
Write $G_n=[P_n:Q_n]$ with homogeneous coefficient vectors of norm one and pass to a limit $[P:Q]\ne0$. With $\Phi=\gcd(P,Q)$ and $(P,Q)=\Phi(P',Q')$, on compact sets avoiding the zeros of $\Phi$ the maps converge uniformly to $R=P'/Q'$ \cite[\S4]{DeM}. Let $\mathcal X$ be the zeros of $\Phi$ with no neighborhood of uniform convergence; a compact subset of $\widehat\CC\setminus\mathcal X$ is covered by finitely many neighborhoods of uniform convergence.
\end{proof}

\begin{lemma}[Lifting small circles]\label{lem:lift}
Assume $R$ is nonconstant. Let $z\in\widehat\CC$ (in $\zeta_w$), $e=\deg_zR$, $y=R(z)$. For all large $n$, $\beta_z$ at depth $j+1$ is represented by a component of $F_{j+1,n}^{-1}(\gamma)$ of degree $e$, where $\gamma$ is a small circle about $y$ in $\zeta_v$. Consequently: (i) if $z$ is a node point of $w$, then $y$ is a node point of $v$ and $\beta_z$ is a component of $f^{-1}(\beta_y)$ of degree $e$; (ii) if $y$ is not a node point of $v$, then $z\notin\mathcal X$.
\end{lemma}
\begin{proof}
Use local coordinates with $z=y=0$. Choose $\epsilon>0$ such that $\overline B(0,\epsilon)\setminus\{0\}$ contains no hole, no special point of $w$ and no critical point of $R$, and $R=\omega^e$ for a univalent coordinate $\omega$ on $B(0,\epsilon)$ with $\omega(0)=0$. Fix $\rho>0$ with $\{|\omega|^e\le8\rho\}\subset B(0,\epsilon)$ and such that the closed $\rho$-disk about $y$ contains no special point of $v$ other than $y$. On $K=\{\rho/8\le|\omega|^e\le8\rho\}$, which contains no hole, $G_n=\omega^e(1+h_n)$ with $h_n\to0$ uniformly. For large $n$, $g_n=\omega(1+h_n)^{1/e}$ is holomorphic on $K$, $G_n=g_n^e$, and by the Cauchy estimates $g_n\to\omega$ in $C^1$ on $K'=\{\rho/2\le|\omega|^e\le2\rho\}$. In polar coordinates $\omega=\varsigma e^{i\vartheta}$ this gives on $K'$, for large $n$: $\partial_\varsigma|g_n|>0$, $\partial_\vartheta\arg g_n>0$, and $|g_n|^e\ne\rho$ on $\partial K'$. So $\kappa_n=\{|g_n|=\rho^{1/e}\}\cap K'$ is a Jordan curve meeting each ray once, isotopic in $K'$ to its core, mapped by $g_n$ homeomorphically onto $\{|\omega|=\rho^{1/e}\}$. With $\gamma=\{|\xi|=\rho\}$, $G_n^{-1}(\gamma)\cap K'=\kappa_n$, mapped onto $\gamma$ with degree $e$; since $G_n'\ne0$ on $K'$, $\kappa_n$ is a full component. For large $n$, $K'$ contains no mark, the disk bounded by $\kappa_n$ about $0$ contains exactly the marks with labels in $M_z$, and the disk bounded by $\gamma$ about $y$ those in $M_y$. So $[\kappa_n]=\beta_z$, $[\gamma]=\beta_y$, and by \eqref{eq:exact-rat} $\beta_z$ is a component of $f^{-1}(\beta_y)$ of degree $e$. (i) If $z$ is a node point, $\beta_z$ is essential (Lemma~\ref{lem:nodecurve}); if $y$ were not, every lift of $\gamma$ would be inessential (Lemma~\ref{lem:inessential}). (ii) If $y$ is not a node point, Lemma~\ref{lem:inessential} shows that $\kappa_n$ bounds a disk $W_n$ with $G_n(W_n)\subset\{|\xi|<\rho\}$ on the side that $G_n$ maps into this disk. Near $\kappa_n$ this is the side containing $0$, since $|G_n|=|g_n|^e$ increases along rays. So $W_n\supset\{|\omega|^e<\rho/2\}$, a fixed neighborhood of $z$ on which the $G_n$ are bounded; normality and uniqueness of the limit off $z$ give uniform convergence near $z$.
\end{proof}

\begin{lemma}[Nondegenerate target]\label{lem:nondeg}
Assume $R$ is nonconstant and $v$ has no node point. Then: (a) $w$ has no node point, $\mathcal X=\varnothing$, $G_n\to R$ uniformly on $\widehat\CC$, and $\deg R=D$; (b) for every label $a$ with limit $x_a$ in $v$ and every $z\in R^{-1}(x_a)$, $e=\deg_zR$, for large $n$ there is exactly one $F_{j+1,n}$-preimage of the mark $a$ near $z$, and its local degree is $e$; (c) if $L\subset A^+$ and every unramified $R$-preimage of $\{x_a:a\in L\}$ is a special point of $w$, with labels $L'$, then the unramified $f$-preimages of $L$ are exactly the labels in $L'$; in particular they lie in $A^+$.
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{lem:lift}(i),(ii); uniformly close maps of the sphere are homotopic, so $\deg R=D$. (b) Take $\gamma$ about $x_a$ as in the proof of Lemma~\ref{lem:lift}; the disk $W_n$ bounded by $\kappa_n$ is a component of the preimage of the disk bounded by $\gamma$, of degree $e$ and branched only over $a$, so by Riemann--Hurwitz it contains exactly one preimage of $a$, of local degree $e$; and $W_n$ shrinks to $z$ as $\rho\to0$. (c) Every special point of $w$ is a mark point. Let $z$ be an unramified $R$-preimage of $x_a$, $a\in L$, with label $b$. The position of $f(b)$ in $v$ converges to $R(z)=x_a$, a mark point, so $f(b)=a$; by (b), $b$ is the unique preimage of $a$ near $z$ and is unramified. Conversely, let $u$ be an unramified $f$-preimage of $a$. By \eqref{eq:exact-rat} the points $z_n=\lambda_nM_{j+1,n}(u)$ are unramified $G_n$-preimages of the position of $a$. Along any subsequence with $z_n\to z$ we get $R(z)=x_a$ and, by (b), $\deg_zR=1$; so $z$ is a special point with label $b$, and $z_n$ is the position of $b$ for large $n$. Thus $M_{j+1,n}(u)=M_{j+1,n}(b)$ and $u=b$.
\end{proof}

\paragraph{Descent and the component lemma.}

\begin{lemma}[Descent]\label{lem:descent}
Let $0\le j<k$ and let $v$ be a component chart at depth $j$ with component limit $p_v\ne0$. After passing to a subsequence there is a component chart $w$ at depth $j+1$ such that the limit $R$ of Lemma~\ref{lem:holes} is nonconstant and the component limit of $\eta_{j+1,n}$ in $w$ is $p_w=c\,R^*p_v$ with $c>0$.
\end{lemma}
\begin{proof}
\emph{Branch selection.} Put $\mathcal P_n=(\mu_n^{-1})^*\eta_{j,n}$. Choose disks $U\Subset V\Subset\CC\setminus\Spec(v)$ with $p_v$ zero-free on $\overline V$. For large $n$, $\mu_n\circ F_{j+1,n}$ has $D$ univalent inverse branches $\xi_{i,n}$ on $V$ with disjoint images avoiding the marks, in particular $\infty$. With $b_{i,n}=\xi_{i,n}^*\eta_{j+1,n}$, $A_{i,n}=\int_U|b_{i,n}|$ and $\Delta_{i,n}=\int_U(|b_{i,n}|-\Re(b_{i,n}\overline{\mathcal P_n}/|\mathcal P_n|))\ge0$, we have $\sum_ib_{i,n}=\mathcal P_n$, $0\le\sum_i\Delta_{i,n}\le\|\eta_{j+1,n}\|_1-\|\eta_{j,n}\|_1\to0$ by \eqref{eq:neareq}, and $\sum_iA_{i,n}\ge\int_U|\mathcal P_n|\to m_0=\int_U|p_v|>0$. A branch $\xi_n$ of largest mass has $A_n\in[m_0/(2D),1]$ and $\Delta_n/A_n\to0$.

\emph{Normalization and limit.} Fix $w_0\in U$ and affine $\lambda_n$ with $\Psi_n=\lambda_n\circ\xi_n$ satisfying $\Psi_n(w_0)=0$, $\Psi_n'(w_0)=1$. After a subsequence $\Psi_n\to\Psi$ univalent \cite[Chapter~2]{Dur} and $A_n\to A_\infty>0$. Put $T_n=A_n^{-1}(\lambda_n^{-1})^*\eta_{j+1,n}$, so $\int_U|\Psi_n^*T_n|=1$. Its finite poles are simple, at $m\le s$ finite marks, and it has at most a simple pole at $\infty$. Write $T_n=c_n(N_n/W_n)\,\dd z^2$ in reduced form with $\deg W_n=m$, $\deg N_n\le m-3$, coefficient vectors of norm one; passing first to a subsequence with $m$ constant and then taking coefficient limits, we have $N_n\to N$, $W_n\to W$, both nonzero. Since $\xi_n(V)$ avoids the poles, $W_n\circ\Psi_n$ has no zero on $V$, and by Hurwitz neither has $W\circ\Psi$. So $\Psi_n^*((N_n/W_n)\dd z^2)\to\Psi^*((N/W)\dd z^2)$ uniformly on $\overline U$, with positive finite mass; hence $c_n\to c_0\ne0$ along a subsequence. Let $T=c_0(N/W)\dd z^2$ after cancellation. Then $\Psi_n^*T_n\to\Psi^*T$ uniformly on $\overline U$ with $\int_U|\Psi^*T|=1$, and $T_n\to T$ locally uniformly off the limits of the zeros of $W_n$; every finite pole of $T$ is a limit of finite marks (Rouch\'e). With $\chi_n=\Psi_n^*T_n/\mathcal P_n\to\chi=\Psi^*T/p_v$ uniformly on $\overline U$ and $b_n=A_n\chi_n\mathcal P_n$,
\[
 \frac{\Delta_n}{A_n}=\int_U(|\chi_n|-\Re\chi_n)|\mathcal P_n|\to\int_U(|\chi|-\Re\chi)|p_v|,
\]
so $\chi\ge0$ on $U$, hence a constant $c_1>0$:
\begin{equation}\label{eq:identity-rat}
 \Psi^*T=c_1\,p_v\quad\text{on }U.
\end{equation}

\emph{The source chart.} By Fatou, $\int|T|\le2D/m_0$, so $T\ne0$ is integrable with at least four simple poles, at least three finite. So the finite marks have at least three distinct finite limits in $\lambda_n$, and after a subsequence $w=(\lambda_n)$ is a component chart with $p_w=A_\infty T$.

\emph{The identity.} By construction $G_n\circ\Psi_n=\mathrm{id}$ on $V$. For a disk $U'\subset U$ with $\Psi(\overline{U'})\cap\mathcal X=\varnothing$, the $G_n$ converge uniformly, hence equicontinuously, to $R$ near $\Psi(\overline{U'})$, so $R\circ\Psi=\mathrm{id}$ on $U'$. Thus $R$ is nonconstant, $p_v=\Psi^*R^*p_v$ on $U'$, and $\Psi^*(T-c_1R^*p_v)=0$ there. As $\Psi$ is univalent, $T=c_1R^*p_v$ on $\Psi(U')$, hence everywhere. Put $c=A_\infty c_1$.
\end{proof}

\begin{lemma}[Pole bookkeeping]\label{cor:poles}
In Lemma~\ref{lem:descent} let $d=\deg R$ and $m=|\mathcal P_v|$. Then (i) $\mathcal P_w=\{z:R(z)\in\mathcal P_v,\ \deg_zR=1\}\subset\Spec(w)$; (ii) $4\le m\le|\mathcal P_w|\le N$; (iii) if $|\mathcal P_w|=m$ and $d\ge2$, then $m=4$, every critical value of $R$ lies in $\mathcal P_v$, and every critical point of $R$ is simple.
\end{lemma}
\begin{proof}
(i) By \eqref{eq:order}, ramified points over simple poles have order $e-2\ge0$, and the component limit is holomorphic off $\Spec(w)$. (ii) With $\varrho=\sum_{R^{-1}(\mathcal P_v)}(\deg_zR-1)\le2d-2$, $\#R^{-1}(\mathcal P_v)=dm-\varrho$ and at most $\varrho$ of these points are ramified, so $|\mathcal P_w|\ge dm-2\varrho\ge d(m-4)+4\ge m$; and $|\Spec(w)|\le N$. (iii) Equality forces $(d-1)(m-4)\le0$, $\varrho=2d-2$, and exactly $\varrho$ ramified points.
\end{proof}

\begin{theorem}[Component lemma for branched coverings]\label{thm:rat-components}
Let $f$ be as at the start of this subsection and $k\ge N^2+N_0$. For any $t_n\to\infty$, on every subsequence on which a component chart $w_0$ at depth $0$ and the component limit of $P_n=P_{t_n}$ in it exist, this limit vanishes. In particular the conclusion of Lemma~\ref{l:components} holds.
\end{theorem}
\begin{proof}
Suppose the component limit of $P_n$, hence of $\eta_{0,n}$, is nonzero in $w_0$.

\textbf{Step 0.} Applying Lemma~\ref{lem:descent} $k$ times gives, along one subsequence, component charts $w_0,\dots,w_k$ ($w_j$ at depth $j$) and nonconstant limits $R_j$ with $p_{w_{j+1}}=c_jR_j^*p_{w_j}$, $c_j>0$, all $p_{w_j}\ne0$. Let $\mathcal P_j$ be the poles of $p_{w_j}$; call $j$ \emph{flat} if $|\mathcal P_{j+1}|=|\mathcal P_j|$. By Lemma~\ref{cor:poles}(ii) at most $N-4$ steps are not flat.

\textbf{Step 1: one multicurve.} For all large $n$ the classes $\beta_z$, $z$ a node point of some $w_J$, $0\le J\le k$, have pairwise zero intersection, so they form a multicurve $\Gamma_n$ with at most $r$ classes \cite[Proposition~1.3, Corollary~1.9]{FMar}. (a) If $z$ is a node point of $w_J$, Lemma~\ref{lem:lift}(i) gives node points $z_J=z$, $z_i=R_i(z_{i+1})$ of $w_i$ with $\beta_{z_{i+1}}$ a component of $f^{-1}(\beta_{z_i})$; so $\beta_z$ is a component of $f^{-i}(\beta_{z_{J-i}})$. (b) A disk with closure in $\CC\setminus\Spec(w_0)$ on which $p_{w_0}$ has no zero carries positive limiting $|P_n|$-mass, hence by Proposition~\ref{l:transport} and \eqref{eq:omega} $|q_n|$-area bounded below; after a subsequence $q_n$ has a nonzero component limit $q_{w_0}$ in $w_0$. For each node point $u$ of $w_0$ choose a closed round annulus about $u$ avoiding $\Spec(w_0)\setminus\{u\}$ and the zeros of $q_{w_0}$; for large $n$, $|q_n|\ge c_u>0$ on it, and a curve with positive intersection with $\beta_u$ crosses it, so it has $q_n$-length at least some $\ell_u>0$. (c) By Lemma~\ref{lem:nodecurve}, for large $n$, $i(\beta_z,\beta_u)=0$ for every node point $z$ of any $w_J$ and $u$ of $w_0$. (d) For node points $z$ of $w_J$ and $z'$ of $w_{J'}$, $J\le J'$, (a) writes $\beta_z,\beta_{z'}$ as components of $f^{-J}(\beta_{z_0})$ and $f^{-J}(\beta_{z'_{J'-J}})$; by (c) these targets have disjoint representatives, and isotopy lifting relative to $A^+\subset f^{-J}(A^+)$ gives $i(\beta_z,\beta_{z'})=0$. Fix one such $n$ for the remaining steps.

\textbf{Step 2: no pole at a node point at depth $\ge r$.} If $\mathcal P_J$ contains a node point $z$ with $J\ge r$, Lemma~\ref{cor:poles}(i) makes $z$ an unramified preimage of $y\in\mathcal P_{J-1}$, which is a node point with $\beta_z$ a degree-one lift of $\beta_y$ (Lemma~\ref{lem:lift}(i)). Inductively we get node points $z_i\in\mathcal P_i$, $0\le i\le J$, each $\beta_{z_{i+1}}$ a degree-one lift of $\beta_{z_i}$. These $J+1\ge r+1$ classes lie in $\Gamma_n$, so Lemma~\ref{lem:chain} gives a Levy cycle, contrary to hypothesis.

\textbf{Step 3: flat steps at depth $\ge r$ do not ramify at node points.} Let $j\ge r$ be flat and $z$ a node point of $w_{j+1}$. If $\deg R_j\ge2$, Lemma~\ref{cor:poles}(iii) puts all critical values of $R_j$ in $\mathcal P_j$, which consists of mark points by Step~2, while $R_j(z)$ is a node point; so $\deg_zR_j=1$ in all cases. Hence there is no $a\ge r$ such that $a,\dots,a+r-1$ are flat and $w_{a+r}$ has a node point: its images would give $r+1$ classes in $\Gamma_n$, each a degree-one lift of the next, and Lemma~\ref{lem:chain} would give a Levy cycle.

\textbf{Step 4: few nondegenerate depths.} Let $j_*$ be the least $j$ such that $w_j$ has no node point ($j_*=k+1$ if none); by Lemma~\ref{lem:lift}(i) no $w_j$ with $j\ge j_*$ has one. For $j_*\le j<k$ Lemma~\ref{lem:nondeg} applies to $R_j$. Let $L_j$ be the labels at $\mathcal P_j$, so $|L_j|\ge4$. By Lemma~\ref{cor:poles}(i) and Lemma~\ref{lem:nondeg}(c) the unramified $f$-preimages of $L_j$ are exactly $L_{j+1}\subset A^+$, so the unramified $f^m$-preimages of $L_{j_*}$ form $L_{j_*+m}\subset A^+$ for $m\le k-j_*$. If $k-j_*\ge N_0$, four labels of $L_{j_*}$ form an $N_0$-saturated set, contradicting Lemma~\ref{lem:saturation}. So $k-j_*<N_0$.

\textbf{Step 5: counting.} Among the steps $j$ with $r\le j\le j_*-2$, for which both $w_j$ and $w_{j+1}$ have node points, a run of consecutive flat steps has at most $r-1$ elements by Step~3, and the at most $N-4$ nonflat steps cut them into at most $N-3$ runs. So $j_*-1-r\le(N-4)+(N-3)(r-1)=(N-4)(N-2)$, that is $j_*\le(N-2)(N-3)$, and $k-j_*\ge N^2+N_0-(N-2)(N-3)\ge N_0$, contradicting Step~4. (If $j_*=k+1$, the bound $j_*\le(N-2)(N-3)<k$ is already a contradiction.)
\end{proof}

\section{Why the cylinders cannot keep changing and existence of a fixed point}\label{sec:persistence}
Recall that $\Sigma$ is the initial punctured target representing $o$, with unit-area differential $q$. For $K>1$ define $\mathcal U(t,K)$ on $\Sigma$ to be the inverse image under $\phi_t$ of the union of all \emph{open maximal} $q_t$-flat cylinders of modulus strictly greater than $K$. By Section~\ref{sec:flat} it is a union of at most $r$ pairwise disjoint maximal $q$-cylinders, each a fixed open subset of $\Sigma$ whose modulus at time $t$ is given by \eqref{eq:modulus}.

The measure $\mu$ was fixed before the times or cylinders were chosen. Section~\ref{sec:mass} gives concentration along a subsequence of every sequence tending to infinity. We first turn this into a bound at \emph{all} sufficiently late times, so it applies at the later time when a chosen cylinder's modulus falls to $K$.

\textbf{Mass in cylinders of modulus greater than $K$.} For the measure $\mu$ fixed at the start of Section \ref{sec:mass},
\begin{equation}\label{eq:coverage}
 \mu(\mathcal U(t,K))\longrightarrow E\quad(t\to\infty).
\end{equation}
To verify the quantifiers, if \eqref{eq:coverage} fails there are $\delta_0>0$ and times $t_n\to\infty$ with complement mass at least $\delta_0$ at every $n$. Apply Proposition~\ref{l:cylinder-mass} to this sequence. Choose $0<\epsilon<1/4$ with $4\epsilon E<\delta_0$. On the extracted subsequence, the cylinder constructed in each positive-mass edge has modulus tending to infinity and sits in a maximal cylinder of at least its modulus (enlargement in the same direction preserves circumference). Thus all these cylinders are in the time-$t_n$ union for large $n$. The constructed subcylinders are disjoint, including if some have the same maximal extension. Their total $\mu_n$-mass tends to $(1-4\epsilon)\sum_e m_e=(1-4\epsilon)E$. Consequently the limsup of the complement mass along the extracted sequence is at most $4\epsilon E<\delta_0$. Since $\mu_n=(\phi_{t_n})_*\mu$, this contradicts the lower bound on the mass outside the union. This establishes \eqref{eq:coverage} for the real time parameter and with the same measure at every time.

\begin{figure}[ht]\centering
\begin{tikzpicture}
\begin{axis}[width=12cm,height=5.4cm,xmin=0,xmax=3.6,ymin=0,ymax=8.5,
  xlabel={$t$},ylabel={$m_C(t)$},axis lines=left,tick label style={font=\scriptsize},label style={font=\small},
  restrict y to domain=0:40,unbounded coords=jump,
  legend style={font=\scriptsize,draw=none,fill=none,at={(0.5,-0.32)},anchor=north,legend columns=3,/tikz/every even column/.append style={column sep=4mm}},legend cell align=left]
\addplot[domain=0:3.6,samples=300,pine,very thick] {0.3*exp(2*x)};
\addlegendentry{vertical core ($h=0$): grows like $e^{2t}$}
\addplot[domain=0:3.6,samples=300,rust,thick] {0.5/(0.0049*exp(2*x)+0.25*exp(-2*x))};
\addlegendentry{$C_1$: $(h,v)=(0.07,0.5)$}
\addplot[domain=0:3.6,samples=300,plum,thick,dashed] {0.043/(0.000036*exp(2*x)+0.36*exp(-2*x))};
\addlegendentry{$C_2$: $(h,v)=(0.006,0.6)$}
\addplot[domain=0:3.6,black!55,thin] {3};
\node[font=\scriptsize,anchor=south west] at (axis cs:0.02,3.02) {threshold $K$};
\draw[densely dotted,rust] (axis cs:1.74,0)--(axis cs:1.74,3);
\node[font=\scriptsize,rust,anchor=north] at (axis cs:1.74,0) {$t_*$};
\draw[densely dotted,rust] (axis cs:0.9,0)--(axis cs:0.9,7.1);
\node[font=\scriptsize,rust,anchor=north] at (axis cs:0.9,0) {$t_0$};
\end{axis}
\end{tikzpicture}
\caption{The nonvertical cylinder $C_1$ passes from modulus $>K$ at $t_0$ to $K$ at $t_*$. Its fixed $\mu$-mass then lies outside every maximal cylinder of modulus $>K$. The increasing curve illustrates the vertical case excluded in Section~\ref{sec:closed}; all curves follow \eqref{eq:modulus}.}
\label{fig:moduli}
\end{figure}

\textbf{The cylinder at modulus $K$.} By Proposition~\ref{l:cylinder-levy}, $q$ has no positive-width vertical cylinder under the joint hypotheses of Section~\ref{sec:mass}. Fix $K>1$ and $0<\delta<E/(r+1)$. By \eqref{eq:coverage} there is $t_0$ such that $\mu(\Sigma\setminus\mathcal U(t,K))<\delta$ at every time $t\ge t_0$. At time $t_0$ the at most $r$ cylinders forming $\mathcal U(t_0,K)$ carry $\mu$-mass more than $E-\delta$, so one of them, $C$, has $\mu(C)>(E-\delta)/r$. Since $C$ is not vertical, \eqref{eq:modulus} gives a time $t_*>t_0$ with $m_C(t_*)=K$. At time $t_*$ the cylinder $C$ is not part of $\mathcal U(t_*,K)$, and every cylinder of $\mathcal U(t_*,K)$ is disjoint from the open set $C$, because distinct maximal cylinders of modulus at least $K>1$ are disjoint (Section~\ref{sec:flat}). Hence $\mu(\Sigma\setminus\mathcal U(t_*,K))$ is at least $\mu(C)>(E-\delta)/r>\delta$, contradicting the choice of $t_0$. Therefore a transcendental map without a Levy cycle with $s\ge3$ has a fixed point.

\subsection{Existence for meromorphic maps and branched coverings}\label{sec:existence-merrat}
Let $(f,A)$ be a marked meromorphic Thurston map of infinite degree and stable parabolic type, or a branched covering of the sphere with hyperbolic orbifold, with $s\ge3$ and no Thurston obstruction relative to $A^+$. Suppose its pullback has no fixed point. Every orbit is then unbounded: for infinite degree by strict contraction on compact sets (Section~\ref{sec:merrat-setup}), for branched coverings by Proposition~\ref{prop:reduction}. Theorem~\ref{l:record} gives $G$ and $C$; normalize $\Ext_oG=1$. By Proposition~\ref{p:vertical-gen}, $q$ has no positive-width vertical cylinder, and by Lemma~\ref{lem:levy-obstruction} there is no Levy cycle. Fix $k=rb+1$ in the meromorphic case and $k\ge(s+1)^2+N_0$ for branched coverings, and the measure $\mu$ of Proposition~\ref{l:transport} at this depth (Remark~\ref{r:transport-scope}). For every sequence $t_n\to\infty$, Lemma~\ref{l:components}, respectively Theorem~\ref{thm:rat-components}, shows that every component limit of $P_n$ vanishes in every cluster chart. By Remark~\ref{r:cylinder-mass-scope}, Proposition~\ref{l:cylinder-mass} and \eqref{eq:coverage} hold, and the argument above gives a contradiction. Hence the pullback has a fixed point, which is a realization (Section~\ref{sec:merrat-setup}). For $s\le2$ the Teichm\"uller space is a point.

\section{Necessity, uniqueness and convergence}\label{sec:necessity}
\subsection*{Two uses of contraction}\label{bg:rigidity}
\addcontentsline{toc}{subsection}{Two uses of contraction}
Necessity uses the hyperbolic area of disjoint annuli on a marked sphere, for all three classes of maps. Convergence uses the Teichmüller metric on marked structures: compact balls about a fixed point are forward invariant, and a uniformly contracting iterate forces convergence there. For the general contraction framework, see \cite[\S3]{DH}, \cite[\S3]{HSS}, \cite[\S2.6]{MPR}. For polynomials with extra marks, we establish the required iterate below; its dependence on the marking is explained in Remark~\ref{r:poly}.

\emph{Necessity.} The following area estimate of \cite[\S\S2, 8]{Mer} gives necessity for all three classes of maps.

\begin{lemma}[Hyperbolic area, {\cite[Lemma~2.1]{Mer}}]\label{l:hyparea}
Let $X$ be a marked sphere with $N=s+1\ge4$ marks, with the complete hyperbolic metric of curvature $-1$ on the complement of the marks, and write $\ell_X(\alpha)$ for the length of the geodesic in an essential class $\alpha$. If $D_j$ are disjoint embedded annuli with essential core classes $\alpha_j$, then
\begin{equation}\label{eq:hyparea}
  \sum_j\Mod(D_j)\,\ell_X(\alpha_j)^2\le\area_X\Bigl(\bigcup_jD_j\Bigr)\le2\pi(N-2).
\end{equation}
\end{lemma}
\begin{proof}
Write $D_j$ as $0<x<\Mod(D_j)$, $y\bmod1$, with hyperbolic density $\rho\,|\dd z|$. Each circle $x=\mathrm{const}$ has length at least $\ell_X(\alpha_j)$, so Cauchy--Schwarz gives $\ell_X(\alpha_j)^2\le\bigl(\int_0^1\rho\,\dd y\bigr)^2\le\int_0^1\rho^2\,\dd y$. Integrate in $x$ and add. The total area is $2\pi(N-2)$ by Gauss--Bonnet.
\end{proof}

\begin{prop}[Necessity, {\cite[\S8]{Mer}}]\label{p:necessity-obstruction}
Let $(f,A)$ be entire or meromorphic of infinite degree and stable parabolic type, or a branched covering of the sphere (this includes topological polynomials), with $s\ge3$. Suppose that the pullback has a fixed point $x_*$ and that every orbit converges to it. Then $f$ has no Thurston obstruction relative to $A^+$.
\end{prop}
\begin{proof}
Let $\Gamma$ be an $f$-stable multicurve with matrix $M$ and $\rho=\rho(M)\ge1$. By Perron--Frobenius there is $v\ge0$, $v\ne0$, with $Mv=\rho v$. For $R>0$, cut along disjoint representatives of the classes with $v_\alpha>0$ and insert Euclidean cylinders, to obtain a marked sphere $X$ with disjoint annuli of moduli at least $Rv_\alpha$ in those classes. Zero entries contribute nothing to $M^jv$. Their closed lifts to $\sigma^jX$ through the representative of $f^j$ are disjoint, a degree-$d$ lift having modulus divided by $d$, and by stability and Lemma~\ref{lem:iterate} the lifts in class $\alpha$ have total modulus at least $R(M^jv)_\alpha=R\rho^jv_\alpha$. Lemma~\ref{l:hyparea} on $\sigma^jX$ gives
\[
  R\rho^j\sum_{\alpha\in\Gamma}v_\alpha\,\ell_{\sigma^jX}(\alpha)^2\le2\pi(N-2).
\]
As $j\to\infty$, $\sigma^jX\to x_*$, so $\ell_{\sigma^jX}(\alpha)\to\ell_{x_*}(\alpha)>0$, and $\rho^j\ge1$. Hence $R\sum_\alpha v_\alpha\ell_{x_*}(\alpha)^2\le2\pi(N-2)$ for every $R>0$, which is impossible since the sum is positive. This excludes obstructions of spectral radius one as well.
\end{proof}

\emph{Existence and convergence.} As in Section~\ref{sec:records}, a fixed point is equivalent to a realization relative to $A$ (\mpr, Proposition~2.24). For $s\le2$ the marked Teichmüller space is a point and there are no essential curves. For $s\ge3$, Section~\ref{sec:persistence} gives existence for transcendental maps without a Levy cycle. For topological polynomials the marked polynomial criterion gives existence in the absence of a Levy cycle \cite[\S1.3 (the \"Ubertheorem) and Proposition~B.1]{BMW}.

Let $x_*$ be a fixed point. Every closed metric ball about $x_*$ is compact and forward invariant. Suppose that for some fixed $N\ge1$ the cotangent map of $\sigma^N$ strictly decreases the norm of every nonzero differential at every point. Compactness of the unit cotangent spheres and continuity of the derivative give a uniform operator bound $\lambda<1$ on each such ball. Integrating along a geodesic from $x_*$ to $x$ within the ball gives $d_T(\sigma^Nx,x_*)\le\lambda d_T(x,x_*)$. Iteration, followed by nonexpansion for the remaining fewer than $N$ steps, proves convergence to $x_*$ from every starting point and uniqueness. For transcendental maps, Lemma~\ref{l:pushforward} and the cotangent identification give this strict decrease with $N=1$ (\mpr, Proposition~2.22(2)).

For a polynomial of degree $d\ge2$, assume now $s\ge3$ and choose $N=\lfloor\log_d(s-2)\rfloor+1$. Put $D=d^N>s-2$. At any point of $\T$, compose the $N$ successive polynomial representatives to obtain $H$ of degree $D$. Through the successive markings, $H$ represents the topological iterate $f^N$. The cotangent identity proved after Lemma~\ref{l:pushforward} identifies the cotangent map of $\sigma^N$ with $H_*$ on the full marked spaces; see also \cite[Proposition~3.2]{DH}.

Take a nonzero source cotangent differential $q$, so that all its finite poles lie among the $s$ source marks, and put $p=H_*q$. The lemma gives $p$ integrable and holomorphic off the target marks, hence meromorphic with at most simple marked poles, including at infinity. Suppose now that $\|p\|_1=\|q\|_1$. Then $p\ne0$, and the equality case gives $q=cH^*p$; applying $H_*$ and using $H_*H^*p=Dp$ yields $c=1/D$.

The divisor of the nonzero quadratic differential $p$ on the sphere has degree $-4$. Since its poles are at most simple, it has at least four of them, at least three of them finite. Above three such poles there are at least $3D-2(D-1)=D+2$ distinct unramified preimages, since the total finite ramification of $H$ is $D-1$. The identity $q=H^*p/D$ makes each a finite pole of $q$. Since the finite poles of $q$ lie among the $s$ source marks, this gives the contradiction $D+2>s$.

Thus $H_*$ strictly decreases every nonzero cotangent norm, and the preceding compact-ball argument applies to $\sigma^N$.

\emph{Necessity for entire maps.} For entire maps, suppose that $(f,A)$ is realized. Then the pullback has a fixed point, and every orbit converges to it, as shown above for transcendental maps and for polynomials. Proposition~\ref{p:necessity-obstruction} excludes Thurston obstructions, and hence Levy cycles by Lemma~\ref{lem:levy-obstruction}.

\emph{Affine uniqueness.} For $s\ge2$ let $\phi_i f=h_i\psi_i$ be two realizations, with $\phi_i$ isotopic to $\psi_i$ relative to $A$. Their target markings represent the unique fixed point. After conjugating $h_1$ affinely and postcomposing both its markings by the same affine map, choose an isotopy $\Phi_u$, $0\le u\le1$, relative to $A$ with $\Phi_0=\phi_1$ and $\Phi_1=\phi_2$. The isotopy $\Phi_u\phi_1^{-1}$ starts at the identity and fixes $\phi_1(A)$ pointwise. Lift it through $h_1$ starting at the identity on the source, first on the covering of the complement of the target marks and then across the discrete fibers by isotopy lifting (\mpr, Proposition~2.13). Each point above a marked value stays fixed. The terminal lift composed with $\psi_1$ is a marking $\widetilde\psi_1$ agreeing with $\psi_2$ on $A$ and satisfying $h_1\widetilde\psi_1=\phi_2 f=h_2\psi_2$. Hence the plane homeomorphism $B=\widetilde\psi_1\psi_2^{-1}$ satisfies $h_1B=h_2$. On the complement of the inverse images of the marked values it is holomorphic by local inversion, and continuity removes its isolated singularities. It is an affine automorphism fixing the common images of at least two finite marks, so $B$ is the identity. The normalized functions therefore coincide. For $s=1$, \cite[Proposition~2.17]{MPR} gives the power-map class. Any realization is a polynomial with a finite totally ramified fixed point and hence is affinely conjugate to $z^d$. This proves Theorems~A and~B.

\begin{remark}\label{r:poly}
For the postcritical marking and hyperbolic orbifold, strict contraction of the second iterate is classical \cite[Proposition~3.3(b)]{DH}. The extension in \cite[Proposition~2.22(3)]{MPR} to arbitrary extra marks fails; our proof instead uses an iterate depending on $s$. For example, take $f(z)=z^2+i$, with critical orbit $0\mapsto i\mapsto-1+i\mapsto-i\mapsto-1+i$, and the forward-invariant set
\[
 A=\{0,\ i,\ -i,\ -1+i,\ 1-i,\ \pm\sqrt{1-2i}\},\qquad s=7.
\]
Put $p=\dd z^2/\big((z-i)(z+i)(z+1-i)\big)$, whose poles are $i,-i,-1+i,\infty$. The fibers of $f^2$ over these finite poles are, respectively, $\{\pm\sqrt{-i}\}$, $\{\pm i,\pm\sqrt{1-2i}\}$, and $\{0,\pm(1-i)\}$. The points $\pm\sqrt{-i}$ and $0$ have local degree two; infinity has local degree four. The pullback order rule \eqref{eq:order} therefore makes $(f^2)^*p$ regular at those finite ramified points, with a double zero at infinity and exactly six simple poles $\pm i,\pm\sqrt{1-2i},\pm(1-i)$, all in $A$. Consequently $q=(f^2)^*p/4$ is integrable relative to $A^+$ and
$\|(f^2)_*q\|_1=\|p\|_1=\|q\|_1$.
Thus the cotangent map of $\sigma^2$ has norm one at the fixed point.
\end{remark}

\subsection{Meromorphic maps and branched coverings}\label{sec:necessity-obstruction}
\emph{Proof of Theorems~C and~D.} Existence is Section~\ref{sec:existence-merrat}. Suppose $(f,A)$ is realized. Then the pullback has a fixed point $x_*$ (Section~\ref{sec:merrat-setup}). For meromorphic maps of infinite degree, Lemma~\ref{l:pushforward-gen} gives strict decrease of the cotangent norm of $\sigma$ at every point, and the compact-ball argument above, with $N=1$, shows that every orbit converges to $x_*$ and that $x_*$ is unique. For branched coverings with hyperbolic orbifold this is Proposition~\ref{prop:reduction}. Proposition~\ref{p:necessity-obstruction} then excludes obstructions. For uniqueness, the affine-uniqueness argument above applies verbatim to two meromorphic realizations: the map $B$ constructed there is a homeomorphism of the plane, holomorphic off a discrete set, hence affine, and it fixes the common images of the $s\ge2$ finite marks in Theorem~C. For two rational realizations the same lifting argument gives a M\"obius map fixing the $N\ge3$ marks (the hyperbolic orbifold has at least three postcritical points), hence the identity. For $s\le2$ the Teichm\"uller space is a point and there are no essential curves.

\begin{remark}[Parabolic orbifold]\label{r:parabolic}
Theorem~D assumes that the orbifold of $f$ is hyperbolic, and this is used only through Lemma~\ref{lem:saturation}. For branched coverings with parabolic orbifold the saturation count can be an equality for every iterate (flexible Latt\`es maps, Remark~\ref{rem:DH}), and realizability is decided differently. We do not treat this case; see \cite[\S9]{DH}.
\end{remark}

\clearpage
\section{An obstruction without a Levy cycle}\label{sec:example-noLevy}
We prove Theorem~E with the example of \cite[\S9]{Mer}. It shows that the Matrix Lemma, and with it Theorem~A, uses the plane in an essential way.

Let $\mathcal T=\CC/\Lambda$ be a complex torus, $\wp:\mathcal T\to\widehat\CC$ the quotient by $z\mapsto-z$, and $L$ the flexible Latt\`es map with $L\circ\wp=\wp\circ(2\cdot)$, of degree four. Let $B$ be the image of the four points of order dividing two, and $v=\wp(0)$. Each point of $B$ maps to $v$, and $L(v)=v$. The critical points of $L$ are the images of the points $z$ of order four, where $2z$ is a nonzero point of order two; so the critical values of $L$ are the three points of $B\setminus\{v\}$. Choose the sphere coordinate with $\infty\in B\setminus\{v\}$.

\emph{Lifts under $L$.} An essential simple curve in $\widehat\CC\setminus B$ lifts to two parallel primitive curves on $\mathcal T$ of a common class $\pm c$. Under $z\mapsto2z$ each of them has two parallel preimages of class $c$, mapped with degree two, and the involution exchanges these four curves in pairs. So $L^{-1}(\gamma)$ consists of two curves, both isotopic to $\gamma$ relative to $B$ and both of degree two \cite[\S4]{CFPP}. In particular every closed lift under $L$ of an essential curve has degree two.

\emph{The map.} Fix an essential curve $\gamma$. The two curves of $L^{-1}(\gamma)$ bound nested closed disks in the plane containing the same two finite points of $B$; let $a$ be the third finite point of $B$. Choose a closed Jordan disk $D$ containing both disks in its interior and missing $a$, and a branch of $\log(z-a)$ on a neighborhood of $D$. Extend it to an orientation-preserving homeomorphism $h$ of the plane such that $a+\exp(h(a))$ is one of the two points of $B$ in $D$: choose a logarithm of that point minus $a$ outside the compact image of $D$. First extend the chosen branch by the Schoenflies theorem. Then postcompose with a homeomorphism supported in the exterior of the image disk, moving the image of $a$ to the chosen logarithm. Put
\[
  E(z)=a+\exp(h(z)),\qquad f=L\circ E,\qquad A^+=B.
\]

\emph{Properties.} $E$ is the identity on $D$ and a universal covering of $\CC\setminus\{a\}$. For every complex structure $J$ on $\widehat\CC$, $(\widehat\CC,L^*J)$ is a sphere; removing $a$ and $\infty$ leaves a twice-punctured sphere, whose universal cover is $\CC$. So $f$ has stable parabolic type. The critical points of $L$ lie outside $\{a,\infty\}$ and are attained by $E$, so the critical values of $f$ are $B\setminus\{v\}$. The two omitted values $a,\infty$ of $E$ both map to $v$ under $L$, so $v$ is an asymptotic value. Off $B$ the composition is a covering, so the singular set of $f$ is exactly $B$. The points of $B$ in $D$ map to $v$ since $E$ is the identity there and $f(a)=L(E(a))=v$. Thus $A=B\setminus\{\infty\}$ satisfies $f(A)\subset A^+=B$. Every preimage of $\infty$ under $L$ lies outside $\{a,\infty\}$ and has infinitely many preimages under $E$, so $f$ has infinitely many poles.

\emph{The obstruction.} Each of the two disks bounded by $L^{-1}(\gamma)$ misses $a$, so its preimages under $E$ are disjoint disks mapped homeomorphically. One of them is the disk itself, containing two marks. Any other lies outside $D$, since $E$ is the identity on $D$, and so contains at most the mark $a$. Thus the essential closed lifts of $\gamma$ under $f$ are the two curves of $L^{-1}(\gamma)$, each of degree two and isotopic to $\gamma$, and $\{\gamma\}$ is $f$-stable with Thurston matrix $[\tfrac12+\tfrac12]=[1]$.

\emph{No Levy cycle.} A closed lift of an essential curve under $f$ is mapped by $E$ onto a closed lift under $L$, which has degree two. So every essential closed lift under $f$ has even degree, and there is no Levy cycle of any period. By Theorem~C, or directly by Proposition~\ref{p:necessity-obstruction}, $(f,A)$ is not realized.

\section{Postcritically finite polynomial-like maps}\label{sec:pl}

A proper map between nested disks admits a different reduction to a marked
sphere. The boundary covering supplies a single totally ramified point at
infinity. This gives an intrinsic obstruction test even though the conformal
structure of the exterior is unspecified.

Let $U\Subset V$ be topological open disks in an oriented sphere $S$, choose
$\infty\in S\setminus\overline V$, and let $f:U\to V$ be a proper
orientation-preserving branched covering of degree $d\ge2$. Let $A\subset U$
be finite, contain all critical values, and satisfy $f(A)\subset A$. Thus
every critical orbit stays in $U$ and is finite. Write $B=A^+=A\cup\{\infty\}$ for the sphere marking.
For nested Jordan disks on whose boundaries the covering extends, a
\emph{marked realization} consists of a holomorphic polynomial-like map
$g:U'\to V'$ and orientation-preserving sphere homeomorphisms $h_0,h_1$
fixing the distinguished infinity (in the chosen coordinates), isotopic rel
$B$, with $h_0(V)=V'$, $h_1(U)=U'$ and $g h_1=h_0 f$ on $U$.
For general disk boundaries we use this definition for a restriction about
the filled set, as described below. The conformal shapes of the two disks
are free.

A Levy cycle consists of disjoint, pairwise nonisotopic essential curves
$\gamma_i$ rel $B$, cyclically indexed, represented in $V\setminus A$,
such that some component of $f^{-1}(\gamma_{i+1})$ maps with degree one
and is isotopic to $\gamma_i$ rel $B$.

\begin{theorem}\label{pl}
The disk map has a marked polynomial-like realization if and only if it
has no Levy cycle. In that case it has a realization by an equipotential
restriction of a degree-$d$ polynomial $P$. All holomorphic realizations
have connected filled Julia set and straighten to the same polynomial up to
affine conjugacy.
\end{theorem}

\begin{proof}
First take a Jordan representative with a boundary covering. Identify each
closed exterior disk with $\{|z|\ge1\}\cup\{\infty\}$ by an
orientation-preserving chart taking the distinguished point to infinity.
Choose the chart for the exterior of $V$ first. On $\partial U$ its
composition with $f$ lifts through the circle covering $z\mapsto z^d$
to a degree-one circle homeomorphism. Extend this homeomorphism over the
exterior of $U$ by radial extension in an exterior disk chart. In these
coordinates use $z\mapsto z^d$ on the exterior of $U$. Gluing gives a
sphere branched covering $F$ with $F^{-1}(\infty)=\{\infty\}$ and
$F^{-1}(V)=U$. Its only new critical point is infinity. For any two such
caps we include the inner boundary in each exterior and omit infinity. The resulting half-open annular coverings are isomorphic: both
represent $d\mathbb Z$ in the target fundamental group $\mathbb Z$.
Choose the isomorphism fixing one boundary fibre point. It is then the
identity on the boundary, since the boundary maps agree, and extends over
infinity. Glued to the identity on $U$, it is isotopic to the identity
rel $B$ by the Alexander trick in the exterior disk with fixed center.

Every essential multicurve rel $B$ can be represented in $V\setminus A$:
the exterior of $V$ is a disk with just one mark, infinity, and its
punctured part is an annular end. An ambient isotopy pushing a compact
multicurve off this end gives the assertion. For such representatives
\[
                      F^{-1}(\gamma)=f^{-1}(\gamma).
\]
The inclusion of $V\setminus A$ in $S\setminus B$ identifies their
curve classes, since adding the exterior punctured disk only lengthens
the annular end. Thus the Levy test, and indeed every entry of each
stable multicurve matrix, can be computed from the disk map.

The cap has stable parabolic type: for every target plane structure,
fill in infinity on the target and pull the resulting sphere structure back
through the branched covering. Removing the single preimage of infinity
from the uniformized source sphere gives a conformal plane. Thus the
finite-degree case of Theorem~A applies (see also the classical marked
polynomial criterion in \cite[Theorem~3.2]{Poirier}), and absence of a Levy cycle gives a polynomial
$P$ and a marked equivalence $P h_1=h_0 F$, with infinity normalized.
Every finite critical point of $P$ has finite orbit, so its filled Julia
set is connected. Write $G_P$ for its escape-rate function. Choose $t>0$,
and isotope $h_0$ rel the marked images until it maps $V$ onto
$W_t=\{G_P<t\}$. This is possible because both boundary circles surround
all finite labels and are peripheral about infinity. Lift this isotopy
through $P$ starting at $h_1$; the lift fixes the images of the marked
points since their forward images are marked. At the endpoint
$h_1(U)=P^{-1}(W_t)=W_{t/d}\Subset W_t$. Restriction now gives the
required nested holomorphic disks. This isotopy ensures nesting even
though the initial equivalence uses two different homeomorphisms.

For the converse, a marked equivalence preserves the disk Levy test by
transporting target representatives by $h_0$ and their lifts by $h_1$.
Let $g$ be a holomorphic realization. All its critical points are
nonescaping, so its filled set is connected, and the straightening theorem
\cite{DHpl} gives a hybrid conjugacy near it to a polynomial $Q$.
To compare curve classes under this local conjugacy, choose a sufficiently
small equipotential disk of $Q$ about its filled set and pull it back by
the conjugacy. This gives a Jordan disk about $K(g)$ in the conjugacy
neighborhood; its full preimage is the corresponding smaller disk,
since the local conjugacy already accounts for all $d$ sheets.
Every finite label belongs to $K(g)$. All target curves can therefore be
represented in this disk, with their lifts in the smaller disk. Extending
the conjugacy on the closed target disk to a sphere homeomorphism fixing
infinity transports the complete Levy test to $Q$, which has no Levy
cycle by Theorem~A.

For uniqueness of the straightening, the same conjugacy identifies the
capped class on these smaller disks with the class of $Q$. Shrinking a
representative preserves the capped class: on the smaller source disk the
old and the new extensions agree, and over the exterior of the smaller
target disk they are degree-$d$ coverings off infinity with the same
boundary map. All finite critical points belong to the nonescaping set, so the covering is unbranched in a collar of this boundary as well. Including the boundary circles gives the half-open annuli on which to prescribe the lift. The exterior covering isomorphism used above applies again.
Likewise a marked disk equivalence extends over chosen caps by lifting its
target homeomorphism on the exteriors, with its prescribed boundary lift;
changing the source marking there preserves its isotopy class rel $B$.
Consequently $Q$ represents the same marked topological polynomial as $P$.
The uniqueness assertion of Theorem~B gives affine conjugacy.

Finally, for arbitrary topological disks take a closed Jordan disk
$\overline W\subset V$ with $\overline U\subset W$. Over
$V\setminus W$ and a collar of $\partial W$ the map is unbranched, since all critical values lie in the nonescaping set inside $U$. Each component of its
preimage is a finite annular cover extending to an end of $U$ by
properness. The disk $U$ has one end, so there is one such annulus.
Consequently $f^{-1}(W)$ is a Jordan disk compactly contained in $W$,
and the boundary map is a covering. This restriction has the same
nonescaping set and marked curve test: every curve can be represented
in $W$ and all its original lifts lie in $f^{-1}(W)$. Two choices of
$W$ can be compared inside a larger such disk by the shrinking argument.
Thus the assertion depends only on the germ about the nonescaping set, where representatives are identified if they agree on a neighborhood of that set.
\end{proof}

For example, the restrictions $z^d:D(0,R^{1/d})\to D(0,R)$,
$R>1$, all straighten to $z^d$. Their fundamental annuli have moduli
$(1-1/d)\log R/(2\pi)$, so the marked straightening does not determine
the conformal geometry of the chosen pair of disks.

\section{Finite-type maps on arbitrary sphere domains}\label{sec:epstein}

In Epstein's terminology an analytic map to a compact Riemann surface is
of finite type if it is open, has no removable isolated singularities, and
is a covering off a finite set of target values \cite{CEfinite}. For
iteration its source is an open subset of its target. Thus a polynomial-like
map with target a disk, as in Section~\ref{sec:pl}, has a different target
hypothesis. Here the target is $S=\Chat$ and $W\subset S$ is any nonempty
connected open set. Boundary points need not be isolated.

Consider an orientation-preserving topological branched covering locally
on $W$, written $f:W\to S$. Assume that it is a covering over the
complement of a finite set of singular values and has no continuous
extension across any isolated puncture. A finite set $B\subset S$ contains
the singular values and satisfies $f(B\cap W)\subset B$. A marked
realization consists of sphere homeomorphisms $\phi,\psi$, isotopic rel
$B$, and a holomorphic $h:\psi(W)\to S$ satisfying $h\psi=\phi f$ on
$W$. The domain is allowed to move. A quasiregular model means that in
the given sphere coordinates $f$ is quasiregular on $W$ with a single
finite bound on its maximal dilatation. A marked equivalence to such a
model transfers a marked realization by composition: the two markings agree on $B$, and their common values there stay fixed throughout the isotopy. For the single conjugacy in part~(2) the iterate bound is imposed on the model being conjugated. An equivalence with two different markings need not transport that bound.

\begin{theorem}\label{thm:ep-qr}
Let $f$ have a quasiregular model as above.
\begin{enumerate}
\item If $|B|\le3$, the marked class has a holomorphic finite-type
realization.
\item For arbitrary finite $B$, suppose that a constant $K$ bounds
the maximal dilatation of every iterate $f^n$ on its domain of definition,
independently of $n$. Then a single quasiconformal sphere homeomorphism
conjugates the model on $W$ to a holomorphic finite-type map.
\end{enumerate}
\end{theorem}

\begin{proof}
For the first assertion put the Beltrami coefficient of $f$ on $W$
and zero on its complement. Integrate it on the sphere, normalizing the
solution $\psi$ to fix three points including all the marks (add auxiliary points when necessary). In these coordinates
$h=f\psi^{-1}$ is holomorphic by the Beltrami equation (with its usual
local factorization at branch points). Every orientation-preserving sphere
homeomorphism fixing three labeled points is isotopic to the identity
rel those points. Hence $\phi=\mathrm{id}$ and $\psi$ give the required
equivalence. With four marks the normalization in this argument need
not give the required marked isotopy class.

For the second assertion let $J_0$ be the standard conformal structure.
For an orbit terminating at its first point outside $W$ after $m$ steps,
use $J(z)=(f^m)^*J_0(z)$, where the notation denotes pullback from the
endpoint to $z$; on $S\setminus W$ take $m=0$. On an infinite orbit,
form the sequence $J_n(z)=(f^n)^*J_0(z)$, $n\ge0$, in the hyperbolic
disk of conformal structures on the oriented tangent plane at $z$. These
constructions are made off a null set: quasiregular maps in dimension two
have invertible differential almost everywhere and pull back null sets to
null sets by local factorization. Include the null sets on which the pointwise dilatation of $f^n$ exceeds $K$, for every $n$, and discard their union together with all finite preimages of all exceptional sets. This is still a null set.

The uniform bound places the whole sequence in a fixed-radius closed
hyperbolic ball about $J_0(z)$. Take $J(z)$ to be the circumcenter of its
nonempty compact set of subsequential limits. A bounded compact set in
the hyperbolic disk has a unique circumcenter, by strict convexity of
squared distance, and metric projection onto the closed ball cannot increase any distance to the limit set. Uniqueness therefore puts the center in the ball. For
measurability in a tangent chart, its defining radius function is
$x\mapsto\limsup_n d(x,J_n(z))$. It is measurable in $z$ and
$1$-Lipschitz in $x$. For accuracy $1/m$, take the first point of a fixed enumerated dense subset of the compact ball whose radius is within $1/m$ of the infimum over that subset; this first-index rule is measurable and uniqueness forces
these measurable choices to converge to the center. The finite-exit
strata are measurable as well.

Pullback by $Df(z)$ is a hyperbolic isometry of the two fibers. It sends
the sequence at $f(z)$ to the tail at $z$, so sends the limit set and its
center to their counterparts at $z$. The finite-exit formula has the
same invariance by the chain rule. Thus $f^*J=J$ almost everywhere on
$W$. The uniform ball bound gives a measurable Beltrami coefficient of
essential norm strictly less than one. Its normalized integrating map
$H$ makes $HfH^{-1}$ holomorphic on $H(W)$. The two markings now both
equal $H$. In both assertions the covering property and the lack of
continuous extension at isolated punctures survive the coordinate changes,
so the holomorphic representative is of Epstein finite type.
\end{proof}

For example, the second assertion applies if the complex dilatation is
supported on a measurable set visited at most $m$ times along almost
every orbit before it leaves $W$, including infinite orbits. The chain
rule bounds every iterate's dilatation by $K(f)^m$.

\begin{prop}\label{prop:ep-matrix}
If the marked class admits a holomorphic realization and $|B|\ge4$,
then every stable multicurve has $\rho(M)\le1$, with parallel closed
lifts counted with multiplicity.
\end{prop}
\begin{proof}
Work in a realized sphere. Choose disjoint annuli in $S\setminus B$
about the classes of the multicurve, of positive moduli $m_\beta$.
Every closed degree-$e$ lift gives an annulus of modulus $m_\beta/e$.
Lifting an isotopy of a target core in $S\setminus B$ through the
covering identifies its closed lifts and their degrees. The lifted
isotopy avoids $B$ because $f(B\cap W)\subset B$. Hence at every step
the essential annuli already obtained have at least the contributions
specified by the same matrix. All annuli at any one depth are disjoint.
Give $S\setminus B$ its complete hyperbolic metric, and denote by
$\ell_\alpha>0$ the geodesic length of a core class. An embedded annulus
of modulus $b$ in this class has hyperbolic area at least
$b\ell_\alpha^2$, by integrating Cauchy--Schwarz on its parallel circles
in flat cylinder coordinates. At depth one this bounds every sum defining
a matrix entry, even if infinitely many lifts occur. Iteration and finite
subsum approximation therefore give
\[
 \sum_\alpha \ell_\alpha^2 (M^n m)_\alpha
 \le \area(S\setminus B)=2\pi(|B|-2)\qquad(n\ge1).
\]
Every coordinate of $m$ is positive, so all entries of all powers of $M$
are bounded. This proves the claim.
\end{proof}

\begin{remark}[Failure of marked rigidity]
Take $W=\mathbb D$, $B=\{2,3,\infty\}$ and a holomorphic universal
cover $F:\mathbb D\to S\setminus B$. The omitted values are exactly the
singular values; their marked orbits all terminate. For $R_\theta(z)=
e^{i\theta}z$ set $F_\theta=F\circ R_{-\theta}$. Taper the rotation to
the identity in $1<|z|<3/2$. This gives a source homeomorphism isotopic
to the identity rel $B$ and hence a marked equivalence with target marking
the identity. The maps are distinct for distinct angles modulo $2\pi$:
a deck transformation fixing $0$ is the identity. A M\"obius map fixing
all three labeled values is also the identity. Thus even with the same
round source disk and exactly three marks the realization need not be
unique up to marked M\"obius conjugacy.
\end{remark}

\subsection{Strict necessity and a boundary-extension criterion}

\begin{theorem}\label{thm:ep-strict}
Let $f:W\to S$ be a realized Epstein finite-type map of infinite degree
on a connected sphere domain, with marking $B$ as above. Every stable
multicurve relative to $B$ satisfies $\rho(M)<1$.
\end{theorem}
\begin{proof}
There is nothing to test for $|B|\le3$. Otherwise work in the coordinates
of a holomorphic realization. On $\mathrm{Teich}(S,B)$ use Epstein's
pullback $\sigma$: pull the target Beltrami coefficient back on $W$ and
set it equal to zero on $S\setminus W$. The isotopy-lifting argument
fixes the complement and the preimages of the target marks, so applies also
to labels outside $W$. This defines a holomorphic, nonexpanding self-map
fixing the base structure $o$. Its cotangent derivative there is the
pushforward $f_*$ on the integrable quadratic differentials $Q(B)$
\cite{Eps93}, \cite[Chapter~1, \S3.1, Lemmas~3.1--3.3]{AstEp}.

For nonzero $q\in Q(B)$ one has $\|f_*q\|_1<\|q\|_1$.
Indeed let $p=f_*q$ and suppose equality holds. Then $p\ne0$, and both
inequalities in $\|p\|_1\le\int_W|q|\le\|q\|_1$ are equalities.
On a regular target disk avoiding zeros and poles of $p$, equality in
the triangle inequality makes the contribution of each inverse branch
a nonnegative real multiple of $p$ almost everywhere. The quotient is
holomorphic there and hence constant. By the identity theorem on the
connected domain $W$, $q=c f^*p$ for some $c>0$. The covering has
infinitely many sheets over that disk, so integrating $|f^*p|$ over
those sheets gives infinite mass. This contradicts integrability of $q$.

Finite dimensionality gives $\|D\sigma(o)\|<1$. By continuity there
are $r>0$ and $c<1$ bounding the derivative norm by $c$ on the ball
of radius $r$ about $o$. Integrating along a geodesic from $o$ contracts
radial distance there by the factor $c$. Outside the ball, split the
geodesic at radius $r$ and use nonexpansion on the remainder: radial
distance decreases by at least $(1-c)r$. Thus $\sigma^n X\to o$ for
every $X$.

If a stable matrix $M$ had radius $\lambda\ge1$, choose a nonzero
nonnegative eigenvector $v$. Its entries and those of $M$ are finite
by the one-step area estimate in Proposition~\ref{prop:ep-matrix}.
Given $R>0$, insert disjoint cylinders for the entries $v_\alpha>0$ (the remaining entries contribute zero to all matrix sums) to obtain
a structure $X_R$ with annular moduli at least $Rv_\alpha$. Every
pullback is conformal over those annuli on the pulled-back source domain,
regardless of the coefficient prescribed on its complement. The annulus
count of Proposition~\ref{prop:ep-matrix}, now with the hyperbolic metric
of $\sigma^n X_R$ on the source, gives
\[
 R\lambda^n\sum_\alpha v_\alpha\ell_{\sigma^n X_R}(\alpha)^2
 \le 2\pi(|B|-2).
\]
Replace $\lambda^n$ on the left by one and let $n\to\infty$. The
resulting sum of squared lengths at $o$ is positive and independent of
$R$. Letting $R\to\infty$ proves the assertion.
\end{proof}

\begin{theorem}\label{thm:ep-boundary}
Let $B\subset S\setminus\overline{\mathbb D}$ be finite with $|B|\ge3$.
Fix a holomorphic universal covering $\pi:\mathbb D\to S\setminus B$.
For an orientation-preserving homeomorphism $H$ of the open disk set
$f_H=\pi\circ H$. Then $f_H$ has a marked holomorphic realization by
ambient sphere markings if and only if $H$ extends to a homeomorphism of
the closed disk. For every $H$, all Thurston matrices relative to $B$
are zero.
\end{theorem}
\begin{proof}
The omitted values are exactly $B$, all marked orbits terminate, and
there are no isolated punctures of the disk. If $H$ extends, choose $r>1$
with $\{|z|\le r\}\cap B=\varnothing$. Interpolate on the intervening
annulus between the boundary values of $H$ and the identity on
$|z|=r$, using an isotopy of orientation-preserving circle
homeomorphisms. Extending by the identity outside gives a sphere marking
$\psi$ isotopic to the identity rel $B$ by the Alexander trick. Thus
$f_H=\pi\psi$ on the disk realizes the class using the identity target
marking.

Conversely suppose $g\psi=\phi\pi H$ for ambient sphere homeomorphisms
$\phi,\psi$ and holomorphic $g$ on $V=\psi(\mathbb D)$. This Jordan
disk is covered by a Riemann coordinate $b:V\to\mathbb D$ extending
homeomorphically to the boundary by Carath\'eodory's theorem. Put
$C=b\psi|_{\mathbb D}$ and $\pi'=g b^{-1}$. Then $\pi'$ is a
holomorphic universal cover of $S\setminus\phi(B)$, and $L=C H^{-1}$
satisfies $\pi'L=\phi\pi$. Equip both punctured spheres with their
complete finite-area hyperbolic metrics. Their groups are of the first
kind; the boundary-extension theorem for lifts of homeomorphisms gives a
homeomorphic extension of $L$ to the closed disk
\cite[Proposition~4.1(1)--(2)]{Tappu}. Since $C$ extends, so does $H=L^{-1}C$.

Finally an essential curve represents an element of infinite order in
the fundamental group of $S\setminus B$. A closed lift of degree $e$
to a universal cover would make its $e$th power trivial. Thus no
essential curve has any closed lift, as asserted.
\end{proof}

\begin{remark}[A four-marked counterexample]\label{rem:ep-twist}
Take $B=\{2,3,4,\infty\}$ and
$H(re^{it})=r\exp(i[t+r/(1-r)])$. This is a homeomorphism of the open
disk, with inverse given by the opposite radial twist. Along the positive
radius take $r_n=2\pi n/(1+2\pi n)$ and
$s_n=(2n+1)\pi/(1+(2n+1)\pi)$. Both tend to $1$, whereas $H(r_n)\to1$
and $H(s_n)\to-1$. Theorem~\ref{thm:ep-boundary} therefore gives an
unrealizable marked topological model. It has the same omitted values,
marked orbit data and curve pullbacks as the realized map $\pi$. Thus
even vanishing of every matrix is insufficient in the unrestricted
topological category. Theorem~\ref{thm:ep-final} identifies the additional hypothesis that restores sufficiency.
\end{remark}

\subsection{The obstruction criterion for quasiregular models}

\begin{theorem}\label{thm:ep-final}
Let $f:W\to S$ have infinite degree, with $W$ a connected sphere domain
and $B$ a finite marking as in Section~\ref{sec:epstein}. Suppose there
exist independent orientation-preserving sphere homeomorphisms $a,b$
such that $b f a^{-1}:a(W)\to S$ is holomorphic. Then $f$ admits a
holomorphic realization by ambient markings isotopic relative to $B$
if and only if every stable multicurve $\Gamma$ relative to $B$ satisfies
$\rho(M_\Gamma)<1$. The domain of the realization may move.
\end{theorem}

\emph{Equivalence of the preliminary hypothesis with a quasiregular model.}
Write $h=b f a^{-1}$. Choose a quasiconformal homeomorphism $K$ in the
isotopy class of $a b^{-1}$ relative to $b(B)$, including its prescribed
values there: throughout the isotopy $H_t(b(x))=a(x)$ for each $x\in B$. Such a representative exists by smoothing in the marked
mapping class of the finitely marked sphere (equivalently, use a smooth
triangulation with the labels among its vertices and a piecewise smooth
bi-Lipschitz representative). Then $K h$ is quasiregular and
$(K h)a=(K b)f$. Composing the isotopy on the right by $b$ shows that
$K b$ and $a$ are isotopic relative to $B$. Thus $K h$ is a quasiregular
representative of the marked class, with marking $a(B)=Kb(B)$.

Conversely, let $g$ be a quasiregular representative, with $g\psi=\phi f$.
Extend the Beltrami coefficient of $g$ by zero off its domain and solve
the sphere Beltrami equation for $u$. The map $g u^{-1}$ is holomorphic,
and equals $\phi f(u\psi)^{-1}$. This gives the independent markings
$a=u\psi$ and $b=\phi$. Both arguments concern one step only.

For a topological input this leaves the question of recognizing the
preliminary hypothesis from the covering and its embedding $W\subset S$.
For the disk family of Theorem~\ref{thm:ep-boundary} the exact test is
extension of $H$ to a homeomorphism of the closed disk. Indeed all its
matrices vanish, so Theorem~\ref{thm:ep-final} identifies independent
and isotopic realizability there.

Necessity of the matrix inequality follows from Theorem~\ref{thm:ep-strict}.
For $|B|\le3$ sufficiency follows directly from Theorem~\ref{thm:ep-qr}(1). Otherwise normalize one mark to $\infty$ throughout, as in the component argument of Section~\ref{sec:mass}. For sufficiency, use the quasiregular
representative and fix a reference complex structure $J_0$ (the model
sphere). The pullback on actual structures is $J\mapsto f^*J$ on $W$,
extended by $J_0$ on its complement. To see that it descends, integrate
the structure obtained from $J_0$ to a sphere marking $u$. Then
$h=f u^{-1}$ is holomorphic on $u(W)$. In this factorization the operator
is the holomorphic finite-type pullback for $h$, followed by change of
marking by $u$ from labels $u(B)$ to $B$. Outside $W$ the latter
pullback of the base structure is $J_0$, since $u$ is conformal there
almost everywhere. The labels needed for the holomorphic pullback are
valid even when $u(B)$ is not contained in $B$. Normalize target markings at three labels of $B$ and source markings independently at three labels of $u(B)$. To compare equivalent target markings $\phi_1,\phi_2$, first integrate the pullback for $\phi_1$, obtaining $\psi_1$, and work with $h_1=\phi_1h\psi_1^{-1}$. In these coordinates $\phi_2\phi_1^{-1}$ is isotopic to the identity fixing $\phi_1(B)$. The lifting argument of \cite[Chapter~1, \S3.1, Lemma~3.2]{AstEp} takes the quasiconformal isotopy of bounded hyperbolic displacement on the punctured target and lifts it from the identity on the regular covering. Hyperbolic displacement stays bounded on the cover by lifting the isotopy in the universal disk. Indeed the identity lift on the universal disk fixes its ideal boundary and has uniformly bounded quasiconformal dilatation along the isotopy. Conjugating by disk automorphisms and using compactness for normalized quasiconformal maps bounds its displacement uniformly over the disk. At a point $b$ of the complement of the regular source domain, compare its hyperbolic metric with that of the sphere punctured at $b$ and two other complementary points. In the latter metric a ball of bounded radius about a point tending to $b$ shrinks spherically to $b$. The lifted isotopy thus extends continuously by the identity at every complementary point, uniformly in time. Rickman's quasiconformal gluing lemma, as used in the cited proof, applies to each time slice with the identity on the complement. Every source label belongs either to the exterior or to a fiber over a target mark. Thus its image under $\psi_1$ is fixed throughout. The regular covering domain is hyperbolic because it covers the punctured target, so its complement indeed contains at least three points. The terminal lift composed with $\psi_1$ integrates the second pullback and has the prescribed normalization. This proves descent with the two independent label sets.

For holomorphy, compose a local holomorphic section of the target Beltrami projection with pullback by $h$, extension by zero, and the source projection. The middle operation is bounded and complex linear. The Beltrami pairing of \cite[Chapter~1, \S3.1, Lemma~3.1]{AstEp} identifies the cotangent map with restricted pushforward, whose norm is at most one by change of variables. Integration in the Teichm\"uller metric proves nonexpansion. In coordinates at any pair $X,\sigma X$ its
cotangent derivative is the holomorphic representative's pushforward:
after rebasing both markings, the variation of the source structure
is zero off the one-step domain. On it the infinitesimal variation is
the ordinary Beltrami pullback under the rebased holomorphic map. Pairing
against a source differential and changing variables branch by branch
there gives its pushforward on the target.
The strict norm argument of Theorem~\ref{thm:ep-strict} applies there.
In finite dimension the operator norm is strictly less than one. Hence
distance strictly decreases between distinct points, by integration on
a Teichm\"uller geodesic. A bounded orbit has compact closure, on which
the displacement attains its minimum; strict decrease forces that minimum
to be zero. A fixed point gives the two isotopic markings of a realization
by integrating the target and extended source structures. For at most
three marks Teichm\"uller space is a point.

Suppose henceforth that $|B|\ge4$ and that there is no fixed point.
Apply Theorem~\ref{l:record} to obtain the ray $g(t)$, foliation $G$,
unit-area differential $q$ and constant $C$ used in \eqref{eq:ray}.
Fix a pullback depth $k$. Write $X_t=\sigma^kg(t)$ and
$\psi_t:X_0\to X_t$ for the relative marking, obtained using the
actual structures above. Let $D$ be the open regular part of the
$k$-step domain on $X_0$: remove preimages of target marks and zeros
of $q$, and the source marks. On $D$ the composition $H$ is a covering
over the regular target (source marks surviving $k$ steps already map
to target marks). Indeed each inverse sheet over a simply connected
regular disk avoids all intermediate marks, and so lifts at the next
step. In $Q=H^*q$ coordinates $x+iy$, $\psi_t$ has linear part
$\pm\operatorname{diag}(e^t,e^{-t})$.

Put $L=X_0\setminus D$. Almost everywhere on $L$, $\psi_t$ is conformal
in the differential sense. To see this, split the set according to the
first exit time $0\le j<k$. On that set the two source structures in
reference coordinates are both $(f^j)^*J_0$: after $j$ pullbacks the
recursion encounters the same prescribed exterior structure. This
calculation is valid almost everywhere by the chain rule and the
inverse null-set property of nonconstant quasiregular maps. The
additional deleted regular-domain points are countable. This argument
does not require a collar of the boundary or zero area for $L$.

\begin{lemma}[Transverse length across the exit set]\label{lem:ep-mixed}
Let $r_s$ be the Hubbard--Masur differential for $G$ on $X_s$.
On $D$ take the absolute coefficients $a_s,b_s$ of
$\psi_s^*\Re\sqrt{r_s}$ in $\dd x,\dd y$. Choose a smooth conformal
metric $\dd l_0$ on $X_0$, with area $\dd A_0$. On $L$ set
$c_s^2\dd A_0=\psi_s^*|r_s|$. For every finite convex combination
$(a,b,c)$ of these triples and every $t\ge0$,
\[
 E_t=e^{2t}\|r_t\|_1\le
 J_t(a,b,c)=\|a\|_D^2+e^{4t}\|b\|_D^2+e^{2t}\|c\|_L^2 ,
\]
with equality for the triple at $t$. The squared norms use $|Q|$ on
$D$ and $\dd A_0$ on $L$.
\end{lemma}
\begin{proof}
On $D$ the conformal test length at time $t$ is
$e^{-t}(a^2+e^{4t}b^2)^{1/2}|\dd\zeta_t|$,
where $\zeta_t=e^tx+ie^{-t}y$. It dominates
$a|\dd x|+b|\dd y|$. On $L$ transport $c\,\dd l_0$ by the
almost everywhere conformal differential of $\psi_t$. More explicitly,
for a smooth metric $\dd l_t$ use density $(c/\lambda_t)\circ\psi_t^{-1}$
there, where $\lambda_t$ is the positive conformal stretch from
$\dd l_0$ to $\dd l_t$. The resulting measurable metric has area
$e^{-2t}J_t$ by change of variables. On $L$ the absolute transverse
covector for time $s$ has operator norm $c_s$, by conformality almost
everywhere. The claimed equality follows from \eqref{eq:Es} on $D$
and the definition of $c_t$ on $L$.

Take any conformally parametrized embedded annulus of modulus $M$
and core class $\beta$ on $X_t$. On almost every horizontal circle
in this parametrization the maps $\psi_t^{-1}$ and
$\psi_{s_j}\psi_t^{-1}$ for the finitely many comparison times are
absolutely continuous in local charts. Their tangents agree almost
everywhere with their differentials applied to the circle tangent.
Indeed these maps are quasiconformal, so absolute continuity on lines
applies in cylinder rectangles; the area-null exceptional sets in
the differential identities transport to area-null sets and meet almost
every circle in length zero by Fubini. The circles may also be taken
to avoid the finitely many zeros and poles of all the comparison
differentials in their respective markings. Thus each comparison curve
is rectifiable and has transverse length at least $i(G,\beta)$:
subdivide the circle into finitely many subarcs lying in regular convex natural-coordinate rectangles. Replace each subarc by its chord. This preserves the homotopy class, and the absolute transverse displacement of the chord is at most the integral of the absolute transverse derivative of the original absolutely continuous arc.
On such a circle the two pointwise bounds above dominate the convex
combination of these transverse lengths after integration, including
on any measurable set of times spent in $L$. Cauchy--Schwarz on each
circle and integration over the height give
$M i(G,\beta)^2\le e^{-2t}J_t$. Taking the supremum over annuli
and then using extremal-length duality exactly as in
\eqref{eq:Jt} proves the estimate.
\end{proof}

\begin{proof}[Completion of the sufficiency proof]
By \eqref{eq:energy}, $E_t\uparrow E\in(0,C]$. Testing the triple at
$s$ at time $s-1$ in Lemma~\ref{lem:ep-mixed} gives
\[
 (1-e^{-4})e^{4s}\|b_s\|_D^2+
 (1-e^{-2})e^{2s}\|c_s\|_L^2\le E_s-E_{s-1}\longrightarrow0 .
\]
Testing the midpoint of the triples at $s,u\ge T$, the parallelogram
identity gives $\|a_s-a_u\|_D^2\le4(E-E_T)$ as in Lemma~\ref{l:hilbert}.
Hence $a_s\to v$ in $L^2(D,|Q|)$ and $\int_Dv^2|Q|=E$.
In regular coordinates the real part of the coefficient of
$e^{2t}r_t/Q_t$ pulled back by $\psi_t$ is $a_t^2-e^{4t}b_t^2$;
the absolute imaginary part is $2e^{2t}a_tb_t$. Thus
$e^{2t}r_t$ differs in $L^1$ by $o(1)$ from
$(v^2\circ\psi_t^{-1})Q_t$, extended by zero on $\psi_t(L)$.
In particular no rescaled mass is lost through the boundary.

Let $m_{j,t}$ mark the model sphere at $\sigma^jg(t)$, and put $F_{j,t}=m_{j-1,t} f m_{j,t}^{-1}$ on $m_{j,t}(W)$ and $\chi_{j,t}=m_{j,t}m_{j,0}^{-1}$. Then $F_{j,t}\chi_{j,t}=\chi_{j-1,t}F_{j,0}$ on the one-step domain. For $i<j$ the composition $F_{i+1,t}\circ\cdots\circ F_{j,t}$ is defined precisely where all those steps survive. Its branch sum is the successive one-step sum with restriction at each step: the summands are indexed by exactly the surviving chains of inverse images, and the area formula applied to the absolute values gives absolute convergence almost everywhere. Values assigned at the finite target marks do not affect the integrals.

Push this comparison through the successive factors, restricting to
each factor's domain when taking its pushforward. Each restriction
and pushforward has norm at most one; the comparison differential is
supported on points surviving all remaining steps. Its phase agrees
on all inverse branches. Thus the intermediate probability measures
are precisely the images of $v^2|Q|/E$ under the corresponding partial
compositions at time zero, and the marked absolute differentials
converge to them in total variation, as in Lemma~\ref{l:depthj}.
Each analytic pushforward is holomorphic off the target marks by
local normal convergence of the integrable branch sum, and extends
meromorphically across the finite marking by integrability. A compact
set carrying mass $1-\epsilon$ of an intermediate probability lies
in its regular surviving domain and is covered by finitely many
injectivity charts, giving \eqref{eq:boundedfiber}. In particular the
target has the fixed measure $\mu$ and the estimates
\eqref{eq:pushforward}, \eqref{eq:omega} and \eqref{eq:flat}.

For curve pullbacks use the one-step proof of Lemma~\ref{lem:inessential}
in holomorphic pullback coordinates: a finite cover of a punctured
once-marked disk fills at one point by univalence of its inclusion.
If this point were outside the domain it would be an isolated removable
puncture, excluded by hypothesis. Apply the one-step conclusion
successively. At any fixed depth there are at most $r=|B|-3$ distinct
disjoint essential classes. Parallel lifts can be countably infinite;
their reciprocal degrees are summable by applying the annular area
bound of Proposition~\ref{prop:ep-matrix} in the holomorphic pullback
source for that single depth. Hence Lemma~\ref{lem:iterate} follows
by summing nonnegative terms, and the increasing multicurve argument
of Lemma~\ref{lem:levy-obstruction} excludes Levy cycles.

If $q$ has a vertical cylinder of width $w$, the disjointness and
stability argument of Lemma~\ref{l:Lambda} gives a finite multicurve
$\Lambda$. Denote the four selected branch labels by $B_4\subset B$. On the torus cover branched over $B_4$ in
Proposition~\ref{p:vertical-gen}, write $D,L$ also for their inverse
images. Conformal invariance of the Dirichlet integral on $L$ gives
the rescaled test-form bound
\[
 \|P_x\theta_t\|_D^2+e^{4t}\|P_y\theta_t\|_D^2+
 e^{2t}\|\theta_t\|_L^2\le 2C/w^2 .
\]
It is the energy calculation of Lemma~\ref{l:transport-forms} on $D$
plus the ordinary Dirichlet energy on $L$. The weak limit is closed
on the whole torus, has the prescribed periods, vanishes on $L$ and
is horizontal on $D$. The potential in Lemma~\ref{l:horizontal}
is continuous on regular rectangles in $D$. Recurrence in Step~4
of Proposition~\ref{p:vertical-gen} applies there: all complete
regular target trajectories lift by the covering property and the
exceptional separatrices have area zero. All the limiting energy is
therefore counted by the closed cylinders in Step~5. Its
Cauchy--Schwarz sum also applies to countably many cylinders by
monotone exhaustion and the finite total energy. We obtain
$\sum_\lambda(M_\Lambda^k m)_\lambda\ge w^2/(4C)$ for every $k$,
contrary to $\rho(M_\Lambda)<1$.

Finally choose $k'=rb$, $k=k'+1$, with $2^b>|B|$. In the component
argument of Lemma~\ref{l:components}, apply Lemma~\ref{l:finitecover}
first on the regular $k'$-step domain over the complement of the marks,
then on the regular one-step domain over the complement of the marks. In the depth-$k$ sphere at time zero the regular surviving domain $D_k=D$ is contained in the regular first-factor domain $Y_0^{(2)}$ of $F_{k,0}$: a point of $D_k$ survives that step, and if its image were marked, forward invariance along the remaining steps would make its final image marked. The same argument holds after transporting the markings to time $t$.
Normalize each source differential after restriction: the restricted
norm tends to one because the limiting intermediate probability is
carried by the surviving domain. The first application selects one
sheet and its monodromy orbit, so allows a disconnected domain. The
second domain is connected (a connected sphere domain minus a relatively
discrete set), and its fiber is infinite. Thus a nonzero component
limit would give a complementary disk containing $m'\ge2$ marks.
The winding calculation \eqref{eq:winding} is on the whole intermediate
sphere, where the pushed differential has only simple marked poles.
It gives at least $d+2$ marked poles outside this disk and hence boundary
degree $d\le |B|-m'-2<2^b$. The shrinking-annulus and flat-length
argument of Lemma~\ref{l:components} now gives $k'$ successive,
pairwise compatible essential lifts of total degree $d$.
Lemma~\ref{lem:chain} forces a Levy cycle. This rules out every
nonzero component limit.

Proposition~\ref{l:cylinder-mass} and Section~\ref{sec:persistence}
now take place entirely on the target ray: \eqref{eq:coverage} puts
all but $\delta$ of the fixed mass $E$ in at most $r$ cylinders of
modulus greater than $K>1$ at every sufficiently late time.
A cylinder carrying more than $(E-\delta)/r$ eventually falls to
modulus $K$, since it is nonvertical. At that time it is disjoint
from the cylinders of modulus greater than $K$, contradicting
\eqref{eq:coverage} when $\delta<E/(r+1)$. Hence $\sigma$ has a
fixed point, as required.
\end{proof}

\section{Relation to the real proof and to Hubbard--Schleicher--Shishikura}\label{sec:comparison}
Table~\ref{tab:comparison} compares the real proof \cite{vS}, the present argument and the exponential-map proof \cite{HSS}. Result numbers in the outer columns refer to the respective papers.

\begin{table}[!ht]\centering\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{1.75cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
& \textbf{Real entire maps} \cite{vS} & \textbf{This paper} & \textbf{Exponential maps} \cite{HSS}\\
\midrule
Space & open simplex $W$ of ordered real configurations & $\T=\mathrm{Teich}(\widehat\CC,A^+)$ & Teichmüller space of the marked topological exponential map\\
Nearness to the boundary & smallest gap $m(x)\asymp\operatorname{dist}(x,\partial W)$ (Lemma~4.9) & $\frac12\log\Ext_xG$ for one foliation $G$, a horofunction up to a bounded error (Theorem~\ref{l:record}, Remark~\ref{r:wolff}) & not used\\
No fixed point gives & $x$ near $\partial W$ with $\|T(x)-x\|_\infty\le Km(x)$ (Theorem~5.1) & $\Ext_{\sigma^kx}G\le C\Ext_xG$ for all $x$ and all $k$ (Theorem~\ref{l:record}) & no analogue; only $d(\tau,\sigma\tau)\le d_0$ along the images of a path, by nonexpansion\\
Route to existence & Brouwer-type criterion; no contraction estimate & Wolff--Denjoy-type theorem, then contradiction; no uniform contraction & $\|d\sigma^k\|\le r<1$ where $d(\tau,\sigma\tau)<d_0$ (Proposition~3.3); Cauchy orbit\\
Short object & a shortest edge and its images under the combinatorial map & cores of vertical cylinders (\S\ref{sec:closed}); cores of annuli about clusters and their lifts (Lemma~\ref{l:components}) & cores of fat annuli on which the composition is injective (Proposition~3.2)\\
Use of no Levy cycle & every edge meets a critical label within $N$ steps (Definition~3.6, Lemma~3.7) & $\rho(M_\Lambda)<1$; in a chain of compatible essential classes, each block of $r$ lifts includes a degree $\ge2$ & a chain of short injective annuli would repeat a class (Proposition~3.3)\\
Effect of local degree & an edge of length $\ell$ at a critical endpoint has image of length $\le\frac12\|F''\|_\infty\ell^2$ (Proposition~12.2) & a closed lift of degree $d$ of an annulus of modulus $M$ has modulus $M/d$ & no critical points\\
Analytic estimate & the double-logarithmic bound on the hyperbolic diameter of the preimage interval gives polylogarithmic bounds on $\|F'\|_\infty$ and $\|F''\|_\infty$ after rescaling (Theorem~10.1, Proposition~11.1) & a closed form on the torus double cover, dual to a cylinder core, is supported on closed leaves, so its energy is controlled by the moduli $M/d$ of the closed cylinder lifts (Proposition~\ref{p:vertical-gen}) & near equality for the pushforward gives a disk on which the composition is injective (Proposition~3.2)\\
Final step & $1\le C_K\,m(1+\log(1/m))^B$ excludes small $m=m(x)$ at bounded relative displacement (Theorem~12.3) & for a cylinder core $\gamma$, $\sum_\lambda(M_\Lambda^k m)_\lambda\ge w_\gamma^2/(4C)$ for all $k$, whereas $M_\Lambda^k\to0$ without a Levy cycle (Propositions~\ref{p:vertical-gen} and~\ref{l:cylinder-levy}) & the contraction gives a Cauchy orbit\\
Mass of quadratic differentials & --- & if $G$ has no cylinder, one inverse branch and the cluster estimates locate the mass of a fixed measure. The same cylinder retains its mass as its modulus falls (\S\S\ref{sec:transport}--\ref{sec:persistence}) & thick--thin decomposition, limit models and exp-efficient pushforwards (Sections~4--6)\\
Uniqueness and convergence & strict decrease; for polynomials $D^{n_0}+2>s$ (Proposition~14.3) & compact balls and \mpr; for polynomials $d^N+2>s$, the same count (\S\ref{sec:necessity}) & a contraction has at most one fixed point\\
Necessity & interval argument and subhyperbolicity; Schwarz--Pick form (Proposition~3.3, Remark~3.4) & hyperbolic area of disjoint annuli (Proposition~\ref{p:necessity-obstruction}) & annulus moduli; a hyperbolic-length argument (remark in \S3.4)\\
\bottomrule
\end{tabularx}
\caption{Comparison of the three proofs. The real derivative bounds keep distortion along a short interval from offsetting the quadratic gain at a critical point. In the cylinder case, the dual closed form is supported on closed leaves, so only closed lifts of vertical cylinders contribute.}
\label{tab:comparison}
\end{table}

\subsection{What the proof takes from the real case}\label{sec:fromreal}
In the real proof, absence of a fixed point gives configurations near the boundary with $\|T(x)-x\|_\infty\le K m(x)$, where $m(x)$ is the smallest marked gap \cite[Lemma~4.9 and Theorem~5.1]{vS}. This is the \mbox{de Melo--van Strien} displacement criterion \cite[Section~II.4]{dMvS}, \cite[Proposition~8.1]{Sma}. With the enlarged marking, absence of Levy cycles forces a short interval eventually to meet a critical label. Taylor's theorem then gives a quadratic gain, while logarithmic derivative bounds control the intervening distortion and yield a contradiction \cite[Lemma~3.7, Theorem~10.1, Proposition~11.1 and Theorem~12.3]{vS}.

Here Theorem~\ref{l:record} gives one foliation $G$ whose extremal length is bounded by $Ce^{-2t}$ at every pullback depth. For a cylinder core $\gamma$, Proposition~\ref{p:vertical-gen} converts this into the matrix bound $\sum_\lambda(M_\Lambda^k m)_\lambda\ge w_\gamma^2/(4C)$. Without a Levy cycle, matrix decay contradicts this bound. Thus control uniform under iteration replaces the real proof's logarithmic derivative estimates.

For a real-symmetric map with $A\subset\RR$, this cylinder case suffices. Let $\rho$ be reflection and choose a reflection-fixed base point. Commutation $\rho\sigma=\sigma\rho$ makes the limiting set $K_0$ in Theorem~\ref{l:record} reflection invariant. If $G_0$ is the basis sum constructed there, then $G_0$ and $\rho G_0$ are compatible, since their summands belong to $K_0$, and both satisfy \eqref{eq:displacement} with the original constant $C_0$. For $G=G_0+\rho G_0$, additivity of intersection and duality give
\[
 \sqrt{\Ext_{\sigma^k x}G}
 \le\sqrt{C_0}\bigl(\sqrt{\Ext_xG_0}+\sqrt{\Ext_x\rho G_0}\bigr)
 \le2\sqrt{C_0}\sqrt{\Ext_xG}.
\]
Thus $G$ satisfies \eqref{eq:displacement} with $C=4C_0$ and may be normalized at $o$. A nonzero reflection-invariant measured foliation on a sphere with all marks real is a weighted multicurve, so it has a positive-width cylinder.

In the complex case, markings can diverge by twisting while the unmarked configuration stays fixed. Theorem~\ref{l:record} supplies $G$ without relying on real order; Sections~\ref{sec:transport}--\ref{sec:persistence} handle the case where it has no cylinder.

\subsection{Relation to Hubbard--Schleicher--Shishikura}\label{sec:toHSS}
Both proofs use pushforward as the cotangent map, strict norm decrease, and near-equality to locate the mass of quadratic differentials \cite[\S3.2]{HSS}. The integrable component limits and annular models $\dd z^2/z^2$ of \cite[Theorem~5.2; cf.\ Proposition~4.2]{HSS} correspond to our cluster charts and Laurent estimate \eqref{eq:laurent}.

HSS obtain a uniform contraction factor for an iterate on the region of bounded displacement, making the pullback orbit Cauchy \cite[Proposition~3.3]{HSS}. Here Theorem~\ref{l:record} supplies a fixed foliation and an auxiliary ray. Proposition~\ref{l:transport} yields near-equality and a single limiting measure on the initial surface. This additional conclusion lets us follow the same cylinder at two times: its mass stays fixed while its modulus falls, giving the contradiction in Section~\ref{sec:persistence}.

For exponential maps, the disk supplied by \cite[Proposition~3.2]{HSS} is mapped injectively by the relevant composition, so every boundary lift has degree one. Lemma~\ref{l:components} instead obtains a finite covering over a fixed subsurface whose boundary winding gives degree $1\le d\le s-3$, and Lemma~\ref{lem:chain} uses this bound to force a Levy cycle.

\subsection{Relation to Douady--Hubbard}\label{sec:toDH}
For branched coverings with hyperbolic orbifold, Theorem~D is the theorem of Douady and Hubbard \cite[Theorem~1]{DH}, for an arbitrary forward-invariant marking. Table~\ref{tab:DH} compares the two proofs; result numbers in the middle column refer to \cite{DH}. Both start from the same facts \cite[\S\S2--3]{DH}: the pullback is holomorphic and nonexpanding, its fixed points are the realizations, and its cotangent map is pushforward, with equality only for pullbacks. After that they diverge. Douady and Hubbard show that the orbit converges as soon as its projection to moduli space stays in a compact set, and otherwise that the curves below a gap in the hyperbolic length spectrum form an obstruction. Here compactness in moduli space is not used: Theorem~\ref{l:record} replaces the analysis of short curves, an obstruction arises only from a cylinder of the foliation, and the rest of the argument needs only the absence of Levy cycles.

\begin{table}[!ht]\centering\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.0cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
& \textbf{Douady--Hubbard} \cite{DH} & \textbf{This paper (Theorem~D)}\\
\midrule
Marking & the postcritical set $P_f$ & any finite forward-invariant $A^+\supseteq P_f$\\
Contraction & $\|\dd\sigma\|\le1$, and $\|\dd\sigma^2\|<1$ at every point when the orbifold is hyperbolic (Proposition~3.3), from the equality case of pushforward (\S3, Lemmas~1--2) & $\|\dd\sigma^{N_0}\|<1$ at every point, $N_0=N_0(f,A^+)$, from a saturation count (Lemma~\ref{lem:saturation}); $N_0=2$ for $A^+=P_f$ (Remark~\ref{rem:DH})\\
Bounded case & the contraction at a point depends only on its projection to a finite cover of moduli space (Lemma~5.2), so an orbit whose projection has compact closure in moduli space converges to the unique fixed point (Proposition~5.1) & continuity of the cotangent norm (Proposition~\ref{prop:continuity}): an orbit bounded in $\T$ converges to the unique fixed point (Proposition~\ref{prop:reduction}); moduli space is not used\\
No fixed point gives & the projections leave every compact set of moduli space, so some curve becomes arbitrarily short (proof of Theorem~1, \S8) & every orbit is unbounded in $\T$, and one foliation $G$ satisfies $\Ext_{\sigma^kx}G\le C\Ext_xG$ for all $x$ and $k$ (Theorem~\ref{l:record})\\
Short objects & closed geodesics shorter than a gap of length $J$ in the length spectrum (\S8), with their collars (Theorem~6.3) & cores of vertical cylinders of $q$ (Section~\ref{sec:excluding}); node curves of component charts (Section~\ref{sec:rational-components})\\
Key estimate & reciprocal lengths of short geodesics change by bounded amounts under coverings and deletion of points (Theorem~7.1); with $\|f_\Gamma^m\|\le\frac12$ this lengthens the short curves when $\lambda(\Gamma,f)<1$ (Proposition~8.2) & a fixed measure on the initial surface (Proposition~\ref{l:transport}), vanishing component limits (Theorem~\ref{thm:rat-components}), concentration on flat cylinders (Proposition~\ref{l:cylinder-mass}) and persistence (Section~\ref{sec:persistence})\\
Source of the obstruction & the short curves form an $f$-stable multicurve (Proposition~8.1) with $\lambda(\Gamma,f)\ge1$ (end of \S8) & cylinder cores and their lifts, with $\rho(M_\Lambda)\ge1$ (Proposition~\ref{p:vertical-gen}); otherwise only Levy cycles are used (Theorem~\ref{thm:rat-components})\\
Necessity & a Jenkins--Strebel differential whose vector of moduli is a Perron eigenvector, a Gr\"otzsch-type inequality, and Proposition~3.3 for the equality case (Theorem~4.1, Propositions~4.2--4.3) & hyperbolic area of disjoint annuli and convergence of the pullback (Lemma~\ref{l:hyparea}, Proposition~\ref{p:necessity-obstruction})\\
Uniqueness & the unique fixed point (Proposition~5.1) & the unique fixed point (Proposition~\ref{prop:reduction})\\
Parabolic orbifold & treated separately (\S9) & not treated (Remark~\ref{r:parabolic})\\
\bottomrule
\end{tabularx}
\caption{The proof of Douady and Hubbard and the proof of Theorem~D. Both use the pullback on Teichm\"uller space and its cotangent map; they differ in how absence of a fixed point produces an obstruction.}
\label{tab:DH}
\end{table}

\emph{What is simpler.} Given Theorem~\ref{l:record} and the measure of Section~\ref{sec:transport}, the rational case needs only a Riemann--Hurwitz count (Lemma~\ref{lem:saturation}) and a combinatorial analysis of component limits (Section~\ref{sec:rational-components}). The existence proof uses no quantitative estimates for short curves: its only estimates are the energy identity of Lemma~\ref{l:transport-forms}, Cauchy--Schwarz in Proposition~\ref{p:vertical-gen} and the Laurent estimate in Proposition~\ref{l:cylinder-mass}, whereas \cite[\S\S6--8]{DH} track the constants in the collar theorem, in their Theorem~7.1 and in the choice of a gap in the length spectrum. The obstruction arises directly from a cylinder of the foliation of Theorem~\ref{l:record} (Proposition~\ref{p:vertical-gen}), and elsewhere only the absence of Levy cycles is used. Necessity follows from an area inequality for disjoint annuli (Lemma~\ref{l:hyparea}), without Jenkins--Strebel differentials, and Lemma~\ref{lem:saturation} also covers enlarged markings. On the other hand, Theorem~\ref{l:record} and Sections~\ref{sec:transport}--\ref{sec:persistence} use more Teichm\"uller theory and flat geometry than \cite{DH}, so the proof is not shorter overall; its advantage is that one argument covers entire, meromorphic and rational maps.

\subsection{Relation to the meromorphic manuscript}\label{sec:toMer}
After the first version of this paper appeared on ArXiv, Drach produced a manuscript generalising the result to meromorphic maps and introducing some simplifications. His manuscript \cite[Theorem~1 and \S\S8--9]{Mer} gives the meromorphic realization theorem (Theorem~C) and the example of an obstruction without a Levy cycle (Theorem~E). His area estimate for disjoint annuli also gives the necessity direction for entire maps (Lemma~\ref{l:hyparea} and Proposition~\ref{p:necessity-obstruction}). The proof of Proposition~\ref{p:vertical-gen} uses Drach's test form and Poincaré recurrence to count parallel cylinder lifts, together with his description of closed lifts \cite[\S3]{Mer}.

For the component argument, Drach's finite covering over a fixed subsurface and his winding identity \cite[Lemma~5.1 and Proposition~6.1]{Mer} give the degree bound in Lemma~\ref{l:components} for both entire and meromorphic maps. His column-sum argument \cite[Corollary~8.1]{Mer} gives the Matrix Lemma via Lemma~\ref{lem:chain}. The present proof retains the pushforward argument for strict contraction, the uniform estimate of Theorem~\ref{l:record}, and the transport and concentration arguments of Propositions~\ref{l:transport} and~\ref{l:cylinder-mass}.

I exchanged papers with Bogdanov, Drach, Prochorov and Rempe, the authors of \href{https://hexagonmath.org/2612.00110v1}{Hexagon preprint 2612.00110v1}~\cite{Hex}. I sent them version~20 of the present paper. Their paper relies on Theorem~\ref{l:record} of the present paper.   I have not yet read their paper properly nor asked an AI system to examine it. In v21 and v22 of this paper a few typos were fixed. 

\section*{Use of artificial intelligence}
\addcontentsline{toc}{section}{Use of artificial intelligence}
I obtained the proof in the real case without using AI. After completing the real-case manuscript \cite{vS}, I used OpenAI's ChatGPT to explore a complex analogue of its displacement condition $\|T(x)-x\|_\infty\le Km(x)$, where the smallest marked gap $m(x)$ is comparable to the distance to the boundary. This led, through several iterations, to Theorem~\ref{l:record}. I next investigated whether it would allow a different strategy for the real case, replacing analytic results about real entire maps by geometric methods, leading to Section~\ref{sec:closed}. I then explored whether it would improve the near-equality of the pushforward used by Hubbard, Schleicher and Shishikura~\cite{HSS}, building on Douady--Hubbard's exact equality case~\cite{DH}. ChatGPT assisted in developing these arguments.

I also used Anthropic's Claude (Claude Opus~5.5, through Claude Code) to check an earlier draft line by line, identify gaps and errors, and develop corrections. It helped simplify proofs, reorganize the exposition, prepare figures and LaTeX, check cited results against accessible sources, draft the comparison section and background notes, and review rewritten arguments in separate passes.

I take full responsibility for the mathematical statements, proofs, references and any remaining errors. The arguments are presented in the paper, with external results attributed to the cited literature.

\emph{This version.} Version~12 was posted on arXiv~\cite{vS2}; subsequent versions incorporated the meromorphic simplifications from Drach's AI-assisted explorations~\cite{Mer} and the extensions to branched coverings and Epstein finite-type maps. Daniel van Strien, working with AI coding and proving agents (including Claude, Gemini, and Codex), developed the Lean~4 formalizations, the multi-model AI refereeing and citation-checking workflow, and the accompanying interactive proof map~\cite{DvS} ( \href{https://huggingface.co/spaces/van-strien/thurston-proof-map}{Hugging Face Space}, see also \href{https://github.com/van-strien/thurston-lean}{GitHub}, \href{https://huggingface.co/datasets/van-strien/thurston-lean}{Hugging Face Dataset}). Specifically, 18 standalone combinatorial, algebraic, analytic, and counterexample cores were machine-checked in Lean~4 + Mathlib (zero extra axioms), and two structural arguments (Theorem~\ref{l:record} and the Matrix Lemma) were machine-checked in Lean~4 relative to explicitly stated Teichm\"uller and covering interfaces; while AI agents drafted the Lean proofs, every audited theorem is independently verified by the Lean~4 kernel, and the full manuscript is not formalized end to end.

\emph{Open-weights verification experiment.} Part of this verification work was conducted as a first step toward testing whether structured, mathematics-focused harnesses---breaking a manuscript into dependency-linked results, targeted referee prompts, citation checks, and standalone Lean tasks---allow lower-cost, more controllable open-weights models (\href{https://huggingface.co/moonshotai/Kimi-K3.1-Pro}{Kimi-K3.1-Pro}, \href{https://huggingface.co/deepseek-ai/DeepSeek-V4.1-Flash}{DeepSeek-V4.1-Flash}, and \href{https://huggingface.co/zai-org/GLM-5.3}{GLM-5.3}, run via \href{https://huggingface.co/docs/inference-providers}{Hugging Face Inference Providers}) to take on substantial parts of proof verification alongside proprietary models (such as Gemini), rather than relying solely on closed frontier systems. A natural next step is reproducing the full formalization and verification workflow with fully open models---and exploring whether harness optimizations and coordinated multi-agent workflows make it practical to run smaller open models locally on a researcher's own hardware or university compute. All AI referee passes serve as an audit aid, not a proof certificate or substitute for human mathematical verification.

\section*{Acknowledgements and sources}
\addcontentsline{toc}{section}{Acknowledgements and sources}
The meromorphic case (Theorem~C), Theorem~E and the simplifications listed in Section~\ref{sec:toMer} are taken from the unpublished manuscript of K.~Drach \cite{Mer}, ``A Thurston theorem for meromorphic maps''.

I am grateful to Daniel van Strien (Machine Learning Librarian, Hugging Face) for designing and running the Lean~4 formalization, multi-model AI refereeing, and citation-checking workflows, and for building the accompanying interactive proof verification map~\cite{DvS}.

\end{document}